\documentclass[11pt,a4paper]{article}
\usepackage[margin=25mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,tikz}
\usepackage[titles]{tocloft}
\usepackage{hyperref}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\hypersetup{colorlinks=true,citecolor=citeblue,linkcolor=linkred,urlcolor=urlgreen}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}

\newtheorem{definition}[theorem]{Definition}
\newtheorem{main}{Theorem}

\theoremstyle{definition}
\newtheorem{question}[theorem]{Question}

\title{Commuting families of Hadamard matrices\\9: quantum symmetries}
\author{T. Banica and S. Pineda Montoya}
\date{}

\begin{document}

\maketitle

\begin{abstract}
Associated to any complex Hadamard matrix $H\in M_N(\mathbb C)$ is a quantum permutation group $G\subset S_N^+$, describing its symmetries. We construct Hadamard matrices $H,H'$ of order $16$, arbitrarily close to each other, and conjugate by a real orthogonal matrix, such that $G$ is coamenable, and $G'$ is not. These matrices belong to $2$ commuting families of maximal dimension $10$. More generally, we study the quantum groups of the Fourier matrices deformed along a chain of subgroups. Such a quantum group is realized by a single explicit matrix, and it remembers the successive quotients of the chain, in order. It is coamenable precisely when there are at most $2$ quotients, and otherwise the law of the main character is supported on $[0,27N/32]$, which is optimal. We also compute the finite quantum groups which appear when the parameters are roots of unity.
\end{abstract}

\begingroup
\color{linkred}
\tableofcontents
\endgroup

\begin{figure}[b]
\end{figure}

\section*{Introduction}
\phantomsection\addcontentsline{toc}{section}{Introduction}

A complex Hadamard matrix is a square matrix $H\in M_N(\mathbb C)$ whose entries are on the unit circle, and whose rows are pairwise orthogonal. The basic examples are the Fourier matrices of the finite abelian groups, including the Walsh matrices, and we refer to \cite{dit,dit2,tz} for the general theory. We are interested here in the quantum symmetries of such matrices. Let $H_1,\ldots,H_N\in\mathbb T^N$ be the rows of $H$, and consider the following rank $1$ projections, with the quotients of rows being taken entrywise:
$$P_{ij}=Proj\left(\frac{H_i}{H_j}\right)$$

Since the rows of $H$ are orthogonal, these projections sum up to $1$ on each row and each column of $P=(P_{ij})$. In other words, $P$ is a magic unitary, and so we have a representation $C(S_N^+)\to M_N(\mathbb C)$, given by $u_{ij}\to P_{ij}$, where $S_N^+$ is the quantum permutation group of Wang \cite{wang}. The quantum group of $H$ is the smallest closed subgroup $G\subset S_N^+$ such that this representation factorizes as $C(S_N^+)\to C(G)\to M_N(\mathbb C)$, see \cite{hopf,bbfour}. As a basic example, for the Fourier matrix of a finite abelian group $X$ we obtain the group $X$ itself, acting on itself by translations. We can talk as well about the quantum group of a family of matrices, by requiring the factorization to hold for all the matrices in the family \cite{families}. The main invariants of $G$ are the moments of the main character $\chi=\sum_iu_{ii}$, and their growth rate, the top of the support of the law of $\chi$:
$$c_k=\int_G\chi^k\quad,\quad\rho=\lim_{k\to\infty}c_k^{1/k}$$

For a usual permutation group, $c_k$ is the number of orbits of $G$ on $\{1,\ldots,N\}^k$. In general, $c_k$ is the dimension of the space of fixed points of $u^{\otimes k}$, and we have $\rho\leq N$, with equality precisely when $G$ is coamenable, which is the Kesten criterion \cite{intro}.

This paper is the last one in a series dedicated to the commuting families of Hadamard matrices, and can be read independently of the others, which deal with the dimension of such families \cite{comm1,comm2,comm3}, the Fourier deformations and the defect \cite{comm4,comm5}, the families of maximal dimension \cite{comm6}, the noncommutative entries \cite{comm7}, and the unbiased bases \cite{comm8}. Commuting matrices can be diagonalized together, and by changing the eigenbasis, while keeping the eigenvalues, we can sometimes obtain another family of commuting Hadamard matrices. What happens then to the quantum group? Our first result, which shows that the coamenability of $G$ cannot be seen on the spectrum of $H$, is as follows:

\begin{main}
Let $N=m^2$ with $m=2^r\geq4$. There are $2$ families $H_z,H'_z\in M_N(\mathbb C)$ of commuting symmetric Hadamard matrices, called ordinary and switched Walsh tori, both of maximal affine dimension $m(m+1)/2$, with parameters $z_{ij}\in\mathbb T$, such that $H'_z=RH_zR^t$ for any $z$, with $R\in O_N$ being fixed. Their quantum groups $G,G'$ satisfy $c_2=2m-1$, $c'_2=m+1$ and $\rho=m^2$, $\rho'\leq16m^2/27$, with equality at $m=4$. Thus $G$ is coamenable, and $G'$ is not.
\end{main}

Moreover, the same happens for suitable individual matrices $H=H_z$ and $H'=H'_z$, which can be chosen arbitrarily close to each other. At $N=16$, each of the $2$ families has $10$ parameters, and the first moments and the numbers $\rho$ are as follows:

\begin{center}
\begin{tabular}{|c|c|c|c|c|c|c|c|}
\hline
$N=16$&$c_1$&$c_2$&$c_3$&$c_4$&$c_5$&$c_6$&$\rho$\\
\hline
ordinary&1&7&58&523&4966&48874&16\\
\hline
switched&1&5&31&213&1556&11843&256/27\\
\hline
\end{tabular}
\end{center}

The switch only affects $2$ of the $10$ parameters. In the ordinary case, $z_{ij}=z_{ji}$ multiplies the $(i,j)$ block, of size $4\times4$. In the switched case, $z_{01}$ and $z_{02}$ multiply rows or columns of $2$ consecutive blocks. Here are the positions of $z_{01}$, in red, and of $z_{02}$, in blue, in the $2$ cases:

\begin{center}
\begin{tikzpicture}[scale=0.18]
\foreach \x in {0,24}{
\fill[urlgreen!12] (\x,0) rectangle (\x+16,16);}
\fill[linkred!65] (4,12) rectangle (8,16) (0,8) rectangle (4,12);
\fill[citeblue!55] (8,12) rectangle (12,16) (0,4) rectangle (4,8);
\foreach \y in {12,15}{\fill[linkred!65] (28,\y) rectangle (36,\y+1);\fill[linkred!65] (24+15-\y,4) rectangle (24+16-\y,12);}
\fill[citeblue!55] (28,13) rectangle (36,15) (25,4) rectangle (27,12);
\foreach \x in {0,24}{
\draw[white] (\x,0) grid (\x+16,16);
\foreach \t in {0,4,8,12,16}{\draw[thick] (\x+\t,0)--(\x+\t,16) (\x,\t)--(\x+16,\t);}}
\node at (20,8) {$\to$};
\end{tikzpicture}
\end{center}

In order to understand the numbers $7$ and $5$, label the points by pairs of elements of $\mathbb Z_2^2$, in the ordinary case, and by strings of $4$ bits, in the switched case. Given $2$ distinct points, look at the outermost position where their labels differ, and at the difference there. This is what the quantum group sees, at the level of pairs of points. Thus $c_2$ is $1+2(4-1)=7$ in the first case, and $1+4(2-1)=5$ in the second case. This suggests looking, more generally, at a finite abelian group $X$ with a chain of subgroups:
$$0=K_0<K_1<\ldots<K_b=X\quad,\quad A_j=K_j/K_{j-1}\quad,\quad r_j=|A_j|$$

We call $b$ the depth of the chain. Associated to such a chain are the following deformations of the Fourier matrix of $X$, depending on parameters in $\mathbb T$, one for each $j\in\{1,\ldots,b-1\}$, each coset of $K_j$, and each character of $K_j$:
$$H_{x\lambda}=\lambda(x)\prod_{j=1}^{b-1}z^j_{x+K_j,\lambda|K_j}\quad,\quad x\in X\ ,\ \lambda\in\widehat X$$

At $b=2$ these are the Di\c t\u a deformations \cite{dit}, whose quantum groups were studied in \cite{formal,bbfour}. In general these matrices do not commute, but for suitable chains of depth $2$ and $4$, with quotients of orders $(m,m)$ and $(m/2,2,2,m/2)$, their quantum groups are exactly those of the $2$ Walsh tori. Our main result about them is as follows:

\begin{main}
Let $G$ be the quantum group of the above family, associated to a chain of depth $b$, in a group of order $N$. If $b\leq2$ then $\rho=N$, and $G$ is coamenable. If $b\geq3$ then
$$\rho\leq\frac{27}{32}\,N$$
and $G$ is not coamenable. This estimate is optimal, with equality for $3$ quotients of order $2$.
\end{main}

We have as well a classification result for these quantum groups, along with the fact that a single well-chosen matrix is enough for producing $G$:

\begin{main}
The above quantum group $G$, regarded as an abstract quantum group, determines the depth $b$ and the groups $A_1,\ldots,A_b$, in this order, and is determined by them. Also, $G$ is the quantum group of the single matrix $H_{x\lambda}=\lambda(x)z^{n(x,\lambda)}$, with
$$n(x,\lambda)=\#\left\{1\leq j<b\,\Big|\,x\in K_j,\lambda|K_j=1\right\}$$
for any transcendental number $z\in\mathbb T$.
\end{main}

By taking $z\to1$ we conclude that when $|X|$ has at least $3$ prime factors, counted with multiplicities, there are Hadamard matrices as close as we want to the Fourier matrix of $X$, whose quantum groups are not coamenable. As an example, in $\mathbb Z_{12}$ we can use the subgroups of order $2$ and $6$, with quotients of orders $2,3,2$.

Another natural question is whether $G$ is determined by its action on pairs of points. Let $U\subset S_N^+$ be the largest quantum group having the same orbits as $G$ on the pairs of points. This is an iterated free wreath product of the groups $A_1,\ldots,A_b$, whose moments can be computed by using \cite{freebinary,tarragowahl}, and we have:

\begin{main}
We have $G\subset U$, the first $5$ moments of the main character are the same, and
$$c_6(G)-c_6(U)=\sum_{j=1}^{b-1}(r_j-1)(r_{j+1}-1)(r_j+r_{j+1}-4)$$
with $r_1,\ldots,r_b$ being the orders of the successive quotients. If this number vanishes, then $G=U$.
\end{main}

For the ordinary Walsh torus at $N=16$ the difference is $36$, while for the switched one it is $0$. In this latter case $G=U$ is the quantum automorphism group of the rooted binary tree with $16$ leaves \cite{trees}. Finally, by restricting the parameters to the $q$-th roots of unity we obtain at $b=2$ finite quantum groups, which can be fully computed:

\begin{main}
Let $A,B$ be finite abelian groups of orders $M,L\geq2$, and consider the matrices
$$H_{ia,jb}=a(j)b(i)z_{ij}\quad,\quad i\in A\ ,\ a\in\widehat B\ ,\ j\in B\ ,\ b\in\widehat A$$
with $z_{ij}^q=1$. The corresponding quantum group $G_q$ is finite, of order
$$|G_q|=ML\cdot\frac{q^{(M-1)(L-1)}}{(M,q)^{L-1}}$$
and the first moment where it differs from the quantum group $G_\infty$ obtained with $z_{ij}\in\mathbb T$ is the moment of order $k=2q$ when $M\nmid q$, and of order $k=2q(M-1)/M$ when $M|q$.
\end{main}

Here the order is by definition the dimension of the algebra of functions, and $(M,q)$ is the greatest common divisor. We will also see how many matrices are needed for generating $G_q$. In the case of the ordinary Walsh torus, one matrix is enough when $q$ is odd, and $2$ matrices are needed when $q$ is even.

The paper is organized as follows. In Sections 1-2 we discuss the Walsh tori, at the level of the pairs of points, and the chains of subgroups. In Sections 3-5 we discuss the deformed Fourier matrices, and the moments of their quantum groups. In Sections 6-8 we discuss the classification and the coamenability, with the proof of the $27/32$ estimate. In Sections 9-11 we discuss the parameters which are roots of unity, and Section 12 contains the computational checks.

\medskip

\noindent\textit{Acknowledgments.} OpenAI ChatGPT and Codex assisted with the mathematical exploration, the proofs, the computer programs and the preparation of the manuscript. Anthropic Claude helped with the reports, sometimes leading to new theorems. We are very grateful to both.

\section{Quantum groups, Walsh tori}

We first recall the construction of the quantum permutation groups, and of the quantum groups associated to the Hadamard matrices, and then we construct the $2$ Walsh tori. We use the formalism of Woronowicz \cite{worcompact,wor}, and we refer to \cite{intro} for the general theory. Following Wang \cite{wang}, we have:

\begin{definition}
A magic unitary is a square matrix $u=(u_{ij})$ whose entries are projections in a $C^*$-algebra, summing up to $1$ on each row and each column. The quantum group $S_N^+$ is given by
$$C(S_N^+)=C^*\left((u_{ij})_{i,j=1,\ldots,N}\Big|u={\rm magic}\right)$$
with comultiplication, counit and antipode $\Delta(u_{ij})=\sum_lu_{il}\otimes u_{lj}$, $\varepsilon(u_{ij})=\delta_{ij}$, $S(u_{ij})=u_{ji}$.
\end{definition}

As a basic example, given a permutation group $G\subset S_N$, the functions $u_{ij}(\sigma)=\delta_{i\sigma(j)}$ form a magic unitary, which generates $C(G)$. Thus we have $S_N\subset S_N^+$. In general, the closed quantum subgroups $G\subset S_N^+$ correspond to the quotients $C(S_N^+)\to C(G)$ which are compatible with the comultiplication, and we call them quantum permutation groups. We denote by $\int_G$ the Haar integration over such a quantum group, and by $\mathcal O(G)\subset C(G)$ the dense Hopf $*$-algebra generated by the variables $u_{ij}$.

The fixed points of $u^{\otimes k}$ are by definition the functions $f:\{1,\ldots,N\}^k\to\mathbb C$ satisfying the following equations, for any $i_1,\ldots,i_k$:
$$\sum_{j_1\ldots j_k}f(j_1,\ldots,j_k)u_{i_1j_1}\ldots u_{i_kj_k}=f(i_1,\ldots,i_k)1$$

We denote by $Fix(u^{\otimes k})$ the space formed by these functions. We have the following result, collecting the basic facts about these spaces, that we will need in what follows:

\begin{proposition}\label{tannaka}
Let $G\subset S_N^+$ be a quantum permutation group, and set $\chi=\sum_iu_{ii}$.
\begin{enumerate}
\item The numbers $c_k=\int_G\chi^k$ are given by $c_k=\dim Fix(u^{\otimes k})$.

\item For a usual permutation group, $c_k$ is the number of orbits of $G$ on $\{1,\ldots,N\}^k$.

\item We have $G\subset G'$ precisely when $Fix(u'^{\otimes k})\subset Fix(u^{\otimes k})$, for any $k$.

\item For the quantum group $\langle G,G'\rangle$ generated by $G,G'$, the fixed points are those which are common to $G,G'$.
\end{enumerate}
\end{proposition}

\begin{proof}
All this is well-known, the idea being as follows:

(1) The matrix formed by the integrals of the products $u_{i_1j_1}\ldots u_{i_kj_k}$ is the orthogonal projection onto $Fix(u^{\otimes k})$, and its trace is $\int_G\chi^k$.

(2) In the classical case, the equations of $Fix(u^{\otimes k})$ state that $f$ must be constant on the orbits.

(3) Since $u$ is self-conjugate, by Frobenius duality we have $Hom(u^{\otimes k},u^{\otimes l})\simeq Fix(u^{\otimes k+l})$, and by the duality theorem of Woronowicz \cite{wor}, these spaces determine $G$.

(4) The quantum permutations fixing a given function form a quantum group, whose algebra is obtained by adding the above relations. Thus the functions fixed by both $G,G'$ are fixed by the quantum group that they generate, and the converse is clear.
\end{proof}

Since the elements $u_{ii}$ are projections, we have $0\leq\chi\leq N$. Thus, the law of $\chi$ with respect to $\int_G$ is a probability measure on $[0,N]$, whose moments are the numbers $c_k$, and the limit $\rho=\lim_{k\to\infty}c_k^{1/k}$ exists, and is the maximum of the support. The Kesten criterion is as follows:

\begin{proposition}\label{kesten}
A quantum permutation group $G\subset S_N^+$ is coamenable precisely when $\rho=N$. In particular, any quantum subgroup of a coamenable quantum permutation group is coamenable.
\end{proposition}

\begin{proof}
Let $C(G)_{red}$ be the reduced algebra, where the Haar functional is faithful. Coamenability means that the counit $\varepsilon$ is defined on this algebra. If this is the case, $\varepsilon(\chi)=N$ shows that $N$ is in the spectrum of $\chi$, and so $\rho=N$. Conversely, if $\rho=N$ there is a state $\varphi$ of $C(G)_{red}$ satisfying $\varphi(\chi)=N$. We must have $\varphi(u_{ii})=1$ for any $i$, and so $\varphi(u_{ij})=0$ for any $i\neq j$. By Cauchy-Schwarz we obtain $\varphi=\varepsilon$ on the products of variables $u_{ij}$, and so $\varepsilon$ is defined on $C(G)_{red}$. As for the last assertion, this follows from the first one, because the moments $c_k$ can only increase when passing to a subgroup.
\end{proof}

Let us discuss now the Hadamard matrices. We recall that $H\in M_N(\mathbb T)$ is called Hadamard when its rows $H_1,\ldots,H_N$ are pairwise orthogonal, with respect to the usual scalar product, $\langle\xi,\eta\rangle=\sum_i\xi_i\bar{\eta}_i$. The quotients of rows satisfy the following formulae:
$$\left\langle\frac{H_i}{H_j},\frac{H_i}{H_l}\right\rangle=\langle H_l,H_j\rangle=N\delta_{jl}\quad,\quad\left\langle\frac{H_i}{H_j},\frac{H_l}{H_j}\right\rangle=\langle H_i,H_l\rangle=N\delta_{il}$$

Thus the rank $1$ projections $P_{ij}=Proj(H_i/H_j)$ form a magic unitary, and following \cite{families,bbfour} we have the following notion:

\begin{definition}
The quantum group $G\subset S_N^+$ of a Hadamard matrix $H\in M_N(\mathbb T)$ is the smallest closed subgroup producing a factorization of the representation
$$C(S_N^+)\to M_N(\mathbb C)\quad,\quad u_{ij}\to Proj\left(\frac{H_i}{H_j}\right)$$
through $C(G)$. For a family of matrices $(H_z)$, depending continuously on a parameter $z$ in a compact space $Z$, we use in the same way the representation $C(S_N^+)\to C(Z,M_N(\mathbb C))$.
\end{definition}

The quantum group $G$ is called the Hopf image of the representation, and its existence is proved in \cite{hopf}. Observe that $G$ is generated by the quantum groups of the individual matrices $H_z$. The above projections are related to the spin models of Jones \cite{jones}. Observe also that multiplying the rows of $H$ by scalars does not change the projections $P_{ij}$, that multiplying the columns by scalars, or permuting them, conjugates all these projections by the same unitary, and that permuting the rows relabels the points where $G$ acts. Thus $G$ only depends on the equivalence class of $H$, as a permutation group. When replacing $H$ by $H^t$ we obtain in general a different quantum group, that we call column quantum group of $H$.

In practice, we have the following result, which reduces everything to linear algebra:

\begin{proposition}\label{fixed}
The space $Fix(u^{\otimes k})$ for the quantum group of a family $(H_z)$ consists of the functions $f$ satisfying the equations
$$\sum_{j_1\ldots j_k}f(j_1,\ldots,j_k)P_{i_1j_1}(z)\ldots P_{i_kj_k}(z)=f(i_1,\ldots,i_k)1$$
for any $i_1,\ldots,i_k$ and any $z$, with $P_{ij}(z)$ being the projections associated to $H_z$. Also, $c_1=1$.
\end{proposition}

\begin{proof}
If $f$ is fixed then it satisfies the above equations. Conversely, assume that these equations hold. The quantum permutations fixing $f$ form a closed subgroup $G_f\subset S_N^+$, and our representation factorizes through $C(G_f)$, so $G\subset G_f$, and $f$ is fixed by $G$. Finally, at $k=1$, multiplying the equation at $i$ by $P_{ij}(z)\neq0$ gives $f(j)=f(i)$ for any $i,j$, and so $c_1=1$.
\end{proof}

As an illustration, let $X$ be a finite abelian group, with dual $\widehat X$, and consider its Fourier matrix $F_X=(\lambda(x))$, with rows indexed by $x\in X$, and columns indexed by $\lambda\in\widehat X$. The quotient of the rows $x,y$ is the row $x-y$, so we have $P_{xy}=e_{x-y}$, with $e_c$ being the projection onto the row $c$. We obtain:

\begin{proposition}\label{fourier}
The quantum group of the Fourier matrix $F_X$ is $X$ itself, acting on itself by translations. Its fixed points are the functions on $X^k$ which are invariant under the joint translations,
$$f(x_1+c,\ldots,x_k+c)=f(x_1,\ldots,x_k)$$
and we have $c_k=N^{k-1}$ and $\rho=N$, with $N=|X|$.
\end{proposition}

\begin{proof}
Since the projections $e_c$ are pairwise orthogonal, and sum up to $1$, the equations in Proposition \ref{fixed} read $\sum_cf(x_1-c,\ldots,x_k-c)e_c=f(x_1,\ldots,x_k)1$, which gives the formula in the statement. But these are the fixed points of $X\subset S_X$, and we conclude by using Proposition \ref{tannaka}.
\end{proof}

In what follows we will deform the Fourier matrices. When enlarging a family of matrices, the quantum group increases, and the spaces of fixed points decrease, so for any family containing $F_X$ the fixed points are among the above functions, and the question is that of finding the equations which are to be added.

Let us construct now the $2$ families of commuting Hadamard matrices from Theorem A. We first explain where the number of parameters comes from. We are interested in families of commuting Hadamard matrices of the following type, with $|a_{ij}|=1$, and with the vectors $b_{ij}\in\mathbb R^d$, called frequencies, spanning $\mathbb R^d$:
$$H_t=\left(a_{ij}e^{i\langle b_{ij},t\rangle}\right)_{ij}\quad,\quad t\in\mathbb R^d$$

These families are called affine, of dimension $d$. The following result is from \cite{comm1}:

\begin{proposition}\label{ceiling}
Let $(H_t)$ be a commuting affine family of Hadamard matrices of order $N=m^2$. If the frequencies $b_{ij}$ take $s$ distinct values, we have $d\leq s\leq m(m+1)/2$.
\end{proposition}

\begin{proof}
The first inequality is clear. For the second one, let us group the entries of our matrices according to their frequencies. We obtain a decomposition as follows, with the matrices $T_b$ being nonzero, and having disjoint supports:
$$\frac{H_t}{m}=\sum_be^{i\langle b,t\rangle}T_b$$

(1) The matrices $H_t/m$ are unitary, and commute, so they are diagonal in a common orthonormal basis. By linear independence of the exponentials, each $T_b$ is a linear combination of these matrices, so it is diagonal too. Consider a diagonal entry of $H_t/m$ in this basis, which is of the form $\sum_be^{i\langle b,t\rangle}\tau_b$, and has modulus $1$ for any $t$. If $2$ of the numbers $\tau_b$ were nonzero then, by restricting to a line in $\mathbb R^d$ where the frequencies are distinct, the squared modulus would contain a nonzero term of highest frequency, contradiction. Thus, exactly one of these numbers is nonzero. We conclude that the matrices $T_b$ have orthogonal ranges, and so $\sum_brank(T_b)=m^2$.

(2) Assume that $T_b$ has rank $1$. Then $T_b=\lambda vv^*$, with $|\lambda|=1$ and $||v||=1$, and the diagonal entries of $T_b$ have modulus $|v_i|^2$. But the nonzero entries of $T_b$ have modulus $1/m$, so $v$ has exactly $m$ nonzero entries, and $T_b$ uses $m$ of the $m^2$ positions on the diagonal of $H_t$. Since the supports are disjoint, there are at most $m$ such matrices $T_b$. Thus we have $m^2\geq m+2(s-m)=2s-m$, which gives the result.
\end{proof}

As a consequence, the bound can only be attained with $m$ frequencies acting on lines, and $m(m-1)/2$ frequencies acting on planes. This is what we will do next. We use the group $V=\mathbb Z_2^r$, of order $m=2^r\geq4$, and its Walsh matrix, whose entries and columns are as follows:
$$w(a,b)=(-1)^{\langle a,b\rangle}\quad,\quad w_c=(w(a,c))_{a\in V}\quad,\quad\langle w_c,w_{c'}\rangle=m\delta_{cc'}$$

The rows and columns of our matrices, of order $N=m^2$, will be indexed by $V\times V$, with the first index specifying the block, and the second one the position inside the block.

\begin{definition}
The ordinary Walsh torus is formed by the matrices
$$(H_z)_{ia,jb}=w(a+b,i+j)z_{ij}$$
depending on parameters $z_{ij}=z_{ji}\in\mathbb T$, with $i,j\in V$.
\end{definition}

In other words, the $(i,j)$ block is the rank $1$ matrix $w_{i+j}w_{i+j}^t$, multiplied by $z_{ij}$. For $z=1$ this is a version of the Walsh matrix of order $m^2$, as shown by the following formula, where the first $2$ factors are signs multiplying the rows and columns:
$$w(a+b,i+j)=w(a,i)w(b,j)\cdot w(a,j)w(b,i)$$

Now observe that $H_z$ is easy to diagonalize. Indeed, consider the following vectors, which form an orthonormal basis of $\mathbb C^N=\mathbb C^V\otimes\mathbb C^V$:
$$g_{ij}=\frac{1}{\sqrt m}\,e_i\otimes w_{i+j}\quad,\quad i,j\in V$$

Since the vectors $w_c$ are pairwise orthogonal, we have the following formula:
$$\frac{H_z}{m}\,:\,g_{ij}\to z_{ij}g_{ji}$$

Thus our matrices are formed by the scalars $z_{ii}$ on $m$ lines, and by multiples $z_{ij}$ of the same flip on the $m(m-1)/2$ planes $span(g_{ij},g_{ji})$. In particular they commute. Here is a picture for $m=4$, with each loop representing a line, and each edge representing a plane where the $2$ basis vectors are interchanged. There are $4$ loops and $6$ edges, so $10$ parameters, and the switch will only affect the $2$ edges in red and blue:

\begin{center}
\begin{tikzpicture}[scale=0.9]
\coordinate (a0) at (0,2);\coordinate (a1) at (3,2);\coordinate (a2) at (0,0);\coordinate (a3) at (3,0);
\draw[thick,gray] (a0)--(a3) (a1)--(a2) (a1)--(a3) (a2)--(a3);
\draw[line width=2pt,linkred] (a0)--(a1);
\draw[line width=2pt,citeblue] (a0)--(a2);
\foreach \x/\y in {-0.27/2.27,3.27/2.27,-0.27/-0.27,3.27/-0.27}{\draw[thick,urlgreen] (\x,\y) circle (0.38);}
\foreach \p/\n in {a0/0,a1/s,a2/t,a3/h}{\fill[white] (\p) circle (0.25);\draw[thick] (\p) circle (0.25);\node at (\p) {$\n$};}
\node[linkred] at (1.5,2.35) {$z_{0s}$};
\node[citeblue] at (-0.45,1) {$z_{0t}$};
\end{tikzpicture}
\end{center}

To be more precise, we can change $4$ vectors of the basis, as follows:

\begin{definition}
Fix $2$ distinct elements $s,t\in V-\{0\}$, and set $h=s+t$. We let $R\in O_N$ be the matrix acting on both planes $span(g_{0s},g_{0t})$ and $span(g_{s0},g_{t0})$, with respect to these bases, as
$$\frac{1}{\sqrt2}\begin{pmatrix}1&1\\1&-1\end{pmatrix}$$
and leaving fixed the other vectors $g_{ij}$. The switched Walsh torus is formed by the matrices $H'_z=RH_zR^t$.
\end{definition}

The matrix $R$ is real symmetric, with $R^2=1$, and the interest in this construction comes from the fact that the entries of $H'_z$ remain of modulus $1$:

\begin{theorem}\label{commute}
The $2$ Walsh tori are commuting families of symmetric Hadamard matrices, of maximal affine dimension $m(m+1)/2$. The entries of the switched matrices are
$$(H'_z)_{ia,jb}=w(a+b,i+j)\cdot\begin{cases}
z_{0,p(a)}&{\rm if}\ i=0,j\in\{s,t\}\\
z_{0,p(b)}&{\rm if}\ j=0,i\in\{s,t\}\\
z_{ij}&{\rm otherwise}
\end{cases}$$
where $p(a)=s$ if $w(a,h)=1$, and $p(a)=t$ if $w(a,h)=-1$. Also, we have the formula $||H'_z-H_z||=m|z_{0s}-z_{0t}|/\sqrt2$, with respect to the operator norm.
\end{theorem}

\begin{proof}
We already know that the matrices $H_z$ commute, that they are symmetric, and that $H_z/m$ is unitary. The same holds for $H'_z=RH_zR^t$, and it remains to compute the entries of $H'_z$, and the norm.

(1) The matrix $H'_z$ is obtained from $H_z$ by changing the blocks $(0,s),(0,t)$, and their transposes. With $g'_{ij}=Rg_{ij}$, the part of $H'_z/m$ which is supported on the blocks $(0,s),(0,t)$ is
$$z_{0s}g'_{0s}g'^t_{s0}+z_{0t}g'_{0t}g'^t_{t0}$$
and we have $g'_{0s}=(g_{0s}+g_{0t})/\sqrt2$, $g'_{0t}=(g_{0s}-g_{0t})/\sqrt2$, and similarly for $g'_{s0},g'_{t0}$. Thus, on the block $(0,s)$, the entry of $H'_z$ at the position $(a,b)$ is
$$\frac{w(b,s)}{2}\left[z_{0s}(w(a,s)+w(a,t))+z_{0t}(w(a,s)-w(a,t))\right]$$

Since $w(a,t)=w(a,s)w(a,h)$, one of the $2$ sums on the right vanishes, and we are left with $w(a,s)w(b,s)z_{0,p(a)}$, as claimed. On the block $(0,t)$ the computation is similar, with $w(b,s)$ replaced by $w(b,t)$, and with the opposite sign for the second term, and we obtain $w(a,t)w(b,t)z_{0,p(a)}$. By transposing we obtain the entries on the blocks $(s,0),(t,0)$ too.

(2) With $D=diag(z_{0s},z_{0t})$, and with $K$ being the above $2\times2$ matrix, the matrix $(H_z-H'_z)/m$ interchanges our $2$ planes, acting in both directions as
$$D-KDK=\frac{z_{0s}-z_{0t}}{2}\begin{pmatrix}1&-1\\-1&-1\end{pmatrix}$$
and vanishes on the other vectors $g_{ij}$. But this matrix has norm $|z_{0s}-z_{0t}|/\sqrt2$, as claimed.

(3) Finally, since both matrices depend on the $m(m+1)/2$ parameters $z_{ij}$ with $i\leq j$, for some order on $V$, with each parameter appearing alone on some entry, the affine dimension is $m(m+1)/2$, which is the maximum possible, by Proposition \ref{ceiling}.
\end{proof}

Summarizing, the switch keeps the eigenvalues of $H_z$, and moves the parameters $z_{0s},z_{0t}$ from the column blocks to the rows inside the blocks. At $m=4$, with $s=(1,0)$, $t=(0,1)$, and with $0,s,t,h$ numbered $0,1,2,3$, this is the picture from the introduction. Observe that we have $H'_z=H_z$ when $z_{0s}=z_{0t}$, so the $2$ tori intersect, along a torus of codimension $1$. For more on such constructions, we refer to \cite{comm6}.

\section{Profile graphs and colors}

We compute here the fixed points of $u^{\otimes2}$, for the $2$ Walsh tori, and then we describe them in terms of chains of subgroups. In order to do so, we use a graph going back to the work of Jones \cite{jones}, called profile graph, and used in \cite{families} for the families of matrices:

\begin{definition}
The profile graph of a family of Hadamard matrices $(H_z)$ of order $N$ has as vertices the pairs $(i,j)$ with $i,j\in\{1,\ldots,N\}$, with an edge between $(i,j)$ and $(k,l)$ when we have
$$\left\langle\frac{H_i}{H_j},\frac{H_k}{H_l}\right\rangle\neq0$$
for at least one value of the parameter $z$, with $H_1,\ldots,H_N$ being the rows of $H_z$.
\end{definition}

For the Fourier matrix $F_X$ the quotient of the rows $x,y$ is the row $x-y$, so the connected components are the sets $\{(x,y)|x-y=c\}$. When enlarging the family these components can only merge. In general, we have the following result:

\begin{proposition}\label{graph}
The space $Fix(u^{\otimes2})$ consists of the functions which are constant on the connected components of the profile graph. In particular, $c_2$ is the number of these components.
\end{proposition}

\begin{proof}
According to Proposition \ref{fixed}, the functions $f\in Fix(u^{\otimes2})$ are those satisfying the following equations, for any $i,k$, and any value of the parameter:
$$\sum_{jl}f(j,l)P_{ij}P_{kl}=f(i,k)$$

By multiplying by $P_{ij}$ at left and by $P_{kl}$ at right we obtain $(f(j,l)-f(i,k))P_{ij}P_{kl}=0$, for any $i,j,k,l$, and by summing over $j,l$ we can go back to the original equation. Thus, $f$ is fixed precisely when we have $f(i,k)=f(j,l)$, whenever $P_{ij}P_{kl}\neq0$. But this latter condition means that we have
$$\left\langle\frac{H_i}{H_j},\frac{H_k}{H_l}\right\rangle=\sum_pH_{ip}\bar{H}_{jp}\bar{H}_{kp}H_{lp}=\left\langle\frac{H_i}{H_k},\frac{H_j}{H_l}\right\rangle\neq0$$
so $f$ must be constant along the edges of the profile graph, as claimed.
\end{proof}

Let us go back now to the Walsh tori. We define the difference of the rows $(i,a)$ and $(k,c)$ to be the pair $(\delta,e)=(i+k,a+c)\in V\times V$, and we denote by $C_{\delta e}$ the set of the $m^2$ pairs of rows having a given difference $(\delta,e)$. Since for $z=1$ our matrices are equal, up to signs, to a Fourier matrix, these are the connected components for $z=1$. We also set $E_\delta=\bigcup_eC_{\delta e}$.

As already mentioned, we are interested as well in the case where the parameters $z_{ij}$ are roots of unity, $z_{ij}^q=1$, and we call the corresponding finite family grid of level $q$. We first have:

\begin{theorem}\label{ordinary}
For the ordinary Walsh torus, and for its grids of level $q\geq2$, the connected components of the profile graph are the sets
$$C_{0e}\ ,\ e\in V\quad,\quad E_\delta\ ,\ \delta\in V-\{0\}$$
and so we have $c_2=2m-1$.
\end{theorem}

\begin{proof}
Up to a sign depending only on the rows, the quotient of the rows $(i,a)$ and $(k,c)$, having difference $(\delta,e)$, has the following entry on the column $(j,b)$:
$$w(e,j)w(\delta,b)\cdot\frac{z_{ij}}{z_{kj}}$$

(1) We first show that the above sets are not connected to each other. The restriction of the quotient to the column block $j$ is a multiple of $w_\delta$, so the quotients having different $\delta$ are orthogonal. Also, for $\delta=0$ we have $i=k$, and we are left with the function $w(e,j)$, so in this case the quotients having different $e$ are orthogonal too.

(2) It remains to show that each $E_\delta$ with $\delta\neq0$ is connected. Given $e,e'\in V$, choose rows with difference $(\delta,e)$ in the blocks $0,\delta$, and rows with difference $(\delta,e')$ in the blocks $l,l+\delta$, with $l\notin\{0,\delta\}$. Up to a global sign, the scalar product of the quotients is
$$m\sum_jw(e+e',j)\cdot\frac{z_{0j}}{z_{\delta j}}\cdot\frac{z_{l+\delta,j}}{z_{lj}}$$
and the parameter $z_{00}$ appears only in the term $j=0$. Thus our scalar product is of the form $\alpha z_{00}+\beta$, with $|\alpha|=m$, and with $\beta$ not depending on $z_{00}$, so it is nonzero for some value of $z_{00}$.
\end{proof}

In the switched case, the same method applies, with more care for the exceptional blocks:

\begin{theorem}\label{switched}
For the switched Walsh torus, and for its grids of level $q\geq3$, the connected components of the profile graph are the sets
$$C_{0e}\ ,\ w(e,h)=1\quad,\quad\bigcup_{w(e,h)=-1}C_{0e}\quad,\quad E_h\quad,\quad E_\delta\cup E_{\delta+h}\ ,\ \delta\notin\{0,h\}$$
and so we have $c_2=m+1$. The same holds for the grid of level $q=2$ when $m>4$. For $q=2$ and $m=4$ the sets $E_s,E_t$ are not connected to each other, and we have $c_2=6$.
\end{theorem}

\begin{proof}
We use the formula in Theorem \ref{commute}. The quotient of $2$ rows having difference $(\delta,e)$ is as in the previous proof, with the parameters $z_{0,p(a)}$ and $z_{0,p(b)}$ appearing in the exceptional blocks.

(1) We first show that the above sets are not connected to each other. The parameters depend on $b$ only on the column block $j=0$, via the sign $w(h,b)$. Thus, the restriction of a quotient to any column block is a linear combination of $w_\delta$ and $w_{\delta+h}$, and the quotients having different $\delta$, modulo $h$, are orthogonal. For $\delta\in\{0,h\}$ the rows belong to blocks $i,k$ which are either both in $\{s,t\}$, or both outside, so the ratio of parameters on the column block $0$ does not depend on $b$, and we obtain a multiple of $w_\delta$. Thus $E_0,E_h$ are not connected to each other.

(2) Consider now the case $\delta=0$, where $i=k$. The ratio of parameters is $1$, except for the row block $0$, on the column blocks $s,t$, in the case where $w(e,h)=-1$, where it is a number $\varphi$, equal to $z_{0s}/z_{0t}$ or to its inverse. Thus, the scalar product of the quotients for $(0,e)$ and $(0,e')$, with $e\neq e'$, can only be nonzero due to the following quantity:
$$w(e+e',s)+w(e+e',t)=w(e+e',s)(1+w(e+e',h))$$

If $w(e,h)=-w(e',h)$ this quantity vanishes. If $w(e,h)=w(e',h)=1$ there is no exceptional term. Finally, if $w(e,h)=w(e',h)=-1$, by choosing the first pair of rows in the block $0$ and the second one in another block, the scalar product is $\pm2m(\varphi-1)$, which is nonzero for a suitable choice of the parameters. This gives the result for $\delta=0$.

(3) For $\delta\neq0$ the set $E_\delta$ is connected, because the proof of Theorem \ref{ordinary} only uses the parameter $z_{00}$, and for $z_{0s}=z_{0t}$ the matrices of the $2$ tori coincide. It remains to see when $E_\delta,E_{\delta+h}$ are connected, for $\delta\notin\{0,h\}$. As explained in (1), on the column blocks $j\neq0$ there is no contribution to the scalar product, and on the column block $0$ we have $2$ cases:

-- For $\delta\notin\{s,t\}$ we use the row blocks $s,s+\delta$ for the first pair, and $0,\delta+h$ for the second one. The parameters $z_{0,p(b)}$ appear only once, in the block $s$, and the scalar product is, up to a scalar in $\mathbb T$:
$$\sum_bw(h,b)z_{0,p(b)}=\frac{m}{2}(z_{0s}-z_{0t})$$

-- For $\delta\in\{s,t\}$ we use the row blocks $s,0$ for the first pair, and $0,t$ for the second one. The parameters appear now twice, and the scalar product is, up to a scalar in $\mathbb T$:
$$\sum_bw(h,b)z_{0,p(b)}^2=\frac{m}{2}(z_{0s}^2-z_{0t}^2)$$

These quantities can be both chosen to be nonzero for $q\geq3$, which gives the result here.

(4) Let now $q=2$. The first quantity in (3) is nonzero for $z_{0s}\neq z_{0t}$, and the only question is whether $E_s,E_t$ are connected. For $m>4$ choose $l\notin\{0,s,t,h\}$, and use the row blocks $s,0$ and $l,l+t$. Then the parameters $z_{0,p(b)}$ appear only once, and we obtain the first quantity in (3). For $m=4$, any $2$ row blocks which differ by $s$ or by $t$ contain exactly one of the blocks $s,t$. Thus the parameters $z_{0,p(b)}=\pm1$ always appear twice, and cancel, and the scalar products vanish.
\end{proof}

Here is a picture for $m=4$, with $s=(1,0)$ and $t=(0,1)$. Each small square is one of the sets $C_{\delta e}$, with $\delta$ indexing the columns, and $e$ indexing the rows, both in the order $0,h,s,t$, and with the connected sets being glued together. At left we have the ordinary torus, or its grids of level $q\geq2$, then the switched grid of level $2$, and then the switched torus, or its grids of level $q\geq3$:

\begin{center}
\begin{tikzpicture}[scale=0.62]
\foreach \x/\n in {0/7,7/6,14/5}{
\fill[linkred!30] (\x,0) rectangle (\x+1,4);
\fill[citeblue!20] (\x+1,0) rectangle (\x+2,4);
\fill[urlgreen!30] (\x+2,0) rectangle (\x+4,4);
\draw[gray,dotted] (\x,0) grid (\x+4,4);
\draw[thick] (\x,0) rectangle (\x+4,4) (\x+1,0)--(\x+1,4) (\x+2,0)--(\x+2,4) (\x,3)--(\x+1,3) (\x,2)--(\x+1,2);
\foreach \c/\t in {0.5/0,1.5/h,2.5/s,3.5/t}{\node at (\x+\c,4.35) {$\t$};\node at (\x-0.35,4-\c) {$\t$};}
\node at (\x+2,-0.6) {$c_2=\n$};}
\draw[thick] (0,1)--(1,1) (3,0)--(3,4) (10,0)--(10,4);
\end{tikzpicture}
\end{center}

Since each small square has $16$ elements, the sizes of the components are $16^4,64^3$ in the first case, $16^2,32,64^3$ in the second case, and $16^2,32,64,128$ in the third case, with the exponents denoting multiplicities. The program \texttt{profiles.py} checks this, by a direct computation of the profile graphs, on all the $256$ pairs of rows. As a first consequence of the above results, we have:

\begin{proposition}
The $2$ Walsh tori are not equivalent, and the same holds for their grids of level $2$, even when allowing reparametrizations, permutations of the rows and columns, and multiplications of the rows and columns by scalars depending on the parameters.
\end{proposition}

\begin{proof}
All these operations preserve the number of components of the profile graph, which is $2m-1$ in the ordinary case, and $m+1$ or $6$ in the switched case. But for $m\geq4$ we have $2m-1>m+1$, and at $m=4$ we have $7\neq6$.
\end{proof}

We will see later that the corresponding quantum groups are not isomorphic either, as abstract quantum groups. As another consequence, we can replace the tori by one of their points:

\begin{proposition}\label{almost}
For almost all the matrices $H_z$ and $H'_z$, with respect to the Haar measure on the torus of parameters, we have $c_2=2m-1$ and $c_2=m+1$, respectively.
\end{proposition}

\begin{proof}
Each edge of the profile graph corresponds to a scalar product which is a nonzero Laurent polynomial in the parameters, and so is nonzero almost everywhere. Since there are finitely many edges, almost all the points produce the whole profile graph.
\end{proof}

In what follows we will compute the spaces $Fix(u^{\otimes k})$ at any $k\in\mathbb N$, and in particular we will find explicit parameters $z$ having the property in Proposition \ref{almost}, at any $k$.

The components that we found have a common description, in terms of chains of subgroups. In what follows, $X$ will be a finite abelian group, of order $N$, with a chain of subgroups
$$0=K_0<K_1<\ldots<K_b=X\quad,\quad A_j=K_j/K_{j-1}\quad,\quad r_j=|A_j|$$
with strict inclusions, so that we have $r_j\geq2$, and $N=r_1\ldots r_b$. We call $b$ the depth of the chain. Any pair of points of $X$ has a color, defined as follows:

\begin{definition}
The color of a pair $(x,y)\in X\times X$ with $x\neq y$ is the pair
$$c(x,y)=\left(j,x-y+K_{j-1}\right)$$
with $j$ being the smallest index such that $x-y\in K_j$. We also set $c(x,x)=0$.
\end{definition}

In other words, we look at the smallest subgroup containing $x-y$, and we record the nonzero element of $A_j$ produced by $x-y$. Thus, the total number of colors is $1+\sum_j(r_j-1)$. For the Walsh tori, where $X=V\times V$, consider the subgroup $h^\perp=\{a\in V|w(a,h)=1\}$, which has index $2$. We have:

\begin{proposition}\label{chains}
The connected components of the profile graph, for the $2$ Walsh tori, are the sets of pairs of points having the same color, with respect to the following chains:
\begin{enumerate}
\item In the ordinary case, $0<\{0\}\times V<V\times V$, with quotients of orders $(m,m)$.

\item In the switched case, $0<\{0\}\times h^\perp<\{0\}\times V<\{0,h\}\times V<V\times V$, with quotients of orders $(m/2,2,2,m/2)$.
\end{enumerate}
\end{proposition}

\begin{proof}
This is a reformulation of Theorem \ref{ordinary} and Theorem \ref{switched}. For instance in the switched case, the nonzero differences $(0,e)$ with $e\in h^\perp$ have different colors, the differences $(0,e)$ with $e\notin h^\perp$ have the same color, and so do the differences $(h,e)$. Finally, the color of a difference $(\delta,e)$ with $\delta\notin\{0,h\}$ is given by $\delta$ modulo $h$. As for the ordinary case, this is similar.
\end{proof}

Here is the picture for the switched torus at $m=4$, where the $4$ quotients have order $2$. The points of $X$ are the leaves of a binary tree, and the color of $2$ distinct leaves is the height of their first common ancestor. Thus we have $4$ colors, plus the color $0$ of the pairs $(x,x)$. The leaf at left is in red, along with its path to the root, and there are $1,2,4,8$ leaves having color $1,2,3,4$ with respect to it:

\begin{center}
\begin{tikzpicture}[xscale=0.78,yscale=0.62]
\foreach \l/\n in {1/8,2/4,3/2,4/1}{
\foreach \i in {1,...,\n}{
\pgfmathsetmacro{\x}{(2*\i-1)*2^(\l-1)-0.5}
\pgfmathsetmacro{\d}{2^(\l-2)}
\pgfmathsetmacro{\y}{\l-1}
\draw[citeblue!60] (\x-\d,\y)--(\x,\l)--(\x+\d,\y);
\fill[citeblue] (\x,\l) circle(1.4pt);}}
\draw[very thick,linkred] (0,0)--(0.5,1)--(1.5,2)--(3.5,3)--(7.5,4);
\foreach \i in {0,...,15}{\fill (\i,0) circle(1.6pt);}
\fill[linkred] (0,0) circle(2.6pt);
\foreach \a/\b/\t in {1/1/1,2/3/2,4/7/3,8/15/4}{\draw[thick,urlgreen] (\a-0.25,-0.35)--(\b+0.25,-0.35);\node[urlgreen] at (0.5*\a+0.5*\b,-0.8) {$\t$};}
\foreach \y in {1,2,3,4}{\node at (16.3,\y) {$\y$};}
\end{tikzpicture}
\end{center}

For the ordinary torus at $m=4$ we have instead a tree of height $2$, with $4$ branches at each vertex, and with the pairs of leaves having the same first ancestor being further distinguished by the difference of their branches, which is an element of $\mathbb Z_2^2-\{0\}$.

We are now interested in the quantum permutations preserving the colors:

\begin{definition}
We let $U\subset S_N^+$ be the quantum group acting on the points of $X$, whose algebra $C(U)$ is the quotient of $C(S_N^+)$ by the relations
$$c(x,y)\neq c(x',y')\implies u_{xx'}u_{yy'}=0$$
and we denote by $F_k$ the space of fixed points of $u^{\otimes k}$, for this quantum group.
\end{definition}

It is routine to check that $U$ is indeed a quantum group. By the proof of Proposition \ref{graph}, this is the biggest quantum subgroup of $S_N^+$ whose fixed points at $k=2$ include the functions of the color. In order to describe $U$, let us recall the notion of free wreath product. Let $W$ be a quantum group acting on $n$ points, with magic unitary $w$, and let $A$ be a finite group of order $r$, acting on itself by translations. The free wreath product $W\wr_*A$ acts on $r$ disjoint copies of our set of $n$ points, by moving these copies according to $A$, and then by acting independently on each copy. The corresponding algebra, and the magic unitary, with $a,s\in A$, are given by:
$$C(W\wr_*A)=C(A)\otimes C(W)^{*r}\quad,\quad u_{ax,(a+s)y}=\delta_s\otimes w^{(a)}_{xy}$$

Here $w^{(a)}$ is the copy of $w$ in the factor of the free product indexed by $a\in A$. Such products appear in \cite{freebinary}, in the context of graphs, and we refer to \cite{fima,tarragowahl} for the general theory. We have:

\begin{proposition}\label{wreath}
The quantum group $U=U_b$ associated to a chain of depth $b$ is given by
$$U_1=A_1\quad,\quad U_j=U_{j-1}\wr_*A_j$$
where $U_j$ is the quantum group associated to the chain $0<K_1<\ldots<K_j$.
\end{proposition}

\begin{proof}
Set $K=K_{b-1}$ and $A=X/K$, and write the points of $X$ as pairs $(a,x)$, with $a\in A$, $x\in K$, by using a system of representatives for the cosets of $K$. Let $u$ be the magic unitary of $U_b$, and set:
$$p_s=\sum_{y\in K}u_{ax,(a+s)y}\quad,\quad s\in A$$

(1) We first show that $p_s$ does not depend on the point $(a,x)$. The colors determine the differences in $A$, so the product of an entry of $u$ corresponding to a shift by $s$ and of an entry corresponding to a shift by $t\neq s$ is always $0$. Thus, if we denote by $p_s,p'_s$ the above sums, taken for $2$ points, we have $p_sp'_t=0$ for $s\neq t$. Since $\sum_sp_s=\sum_sp'_s=1$, this gives $p_s=p_sp'_s=p'_s$. The same argument shows that the projections $p_s$ commute with the entries of $u$.

(2) Now set $w^{(a)}_{xy}=\sum_su_{ax,(a+s)y}$. For any $a\in A$ this is a magic unitary over $K$, which preserves the colors of the chain $0<K_1<\ldots<K_{b-1}$, and we have $u_{ax,(a+s)y}=p_sw^{(a)}_{xy}$. Conversely, given central projections $p_s$ which sum up to $1$, and magic unitaries $w^{(a)}$ preserving the colors of $K$, with no relation between them, this formula gives a magic unitary preserving the colors of $X$. Thus the algebra $C(U_b)$ is as claimed.
\end{proof}

As an application, we can compute all the moments of the main character of $U$. This can be done as well by using the results in \cite{freebinary,tarragowahl}, which state that the law of the main character of a free wreath product is the free multiplicative convolution of the laws of the main characters. We have:

\begin{theorem}\label{moments}
The moments $c_k=\dim F_k$ of the main character of $U$ are given by
$$c_k=\frac{1}{k}\,[y^{k-1}]\,\frac{(1+r_1y)^k\ldots(1+r_by)^k}{(1+y)^{(b-1)k}}$$
with $[y^{k-1}]$ standing for the coefficient of $y^{k-1}$. In particular, these moments do not depend on the order of the numbers $r_1,\ldots,r_b$.
\end{theorem}

\begin{proof}
We use the notations from Proposition \ref{wreath} and its proof, with $r=r_b$.

(1) Let $h_*$ be the free product of the Haar functionals of the $r$ copies of $C(U_{b-1})$. This is the Haar functional of the free product quantum group \cite{wangfree}, and it is invariant under the permutations of the copies. Since the comultiplication of $C(U_b)$ is given by
$$\Delta(p_s)=\sum_tp_t\otimes p_{s-t}\quad,\quad\Delta(w^{(a)}_{xy})=\sum_{tz}p_tw^{(a)}_{xz}\otimes w^{(a+t)}_{zy}$$
it follows that the Haar functional of $U_b$ is $\int p_sw=h_*(w)/r$, for any product $w$ of entries of the matrices $w^{(a)}$. Now observe that only the shift $s=0$ contributes to the main character, which is $\chi=p_0\sum_a\chi_a$, with $\chi_a$ being the main characters of the copies of $U_{b-1}$. Thus, we have:
$$\int\chi^k=\frac{1}{r}\,h_*\left(\left(\sum_a\chi_a\right)^k\right)$$

(2) Let $\psi_b(z)=\sum_{k\geq1}c_kz^k$ be the generating series of the moments of $U_b$. By (1) the moment series of the sum of the $r$ free variables $\chi_a$ is $1+r\psi_b(z)$. Consider also the series $C(z)=1+\sum_{k\geq1}\kappa_kz^k$ formed by the free cumulants of $\chi_a$. The free cumulants of $\sum_a\chi_a$ are then the numbers $r\kappa_k$, and by the moment-cumulant formula of Speicher \cite{freeprob}, for $\chi_a$ and for the sum, we have:
$$C\left(w(1+\psi_{b-1}(w))\right)=1+\psi_{b-1}(w)\quad,\quad C\left(z(1+r\psi_b(z))\right)=1+\psi_b(z)$$

Since $\kappa_1=c_1=1$, the series $C-1$ is invertible with respect to composition. Thus $\psi_b(z)=\psi_{b-1}(w)=y$ implies $z(1+ry)=w(1+y)$. In other words, the inverse series satisfy:
$$\psi_b^{-1}(y)=\psi_{b-1}^{-1}(y)\cdot\frac{1+y}{1+r_by}$$

(3) For the trivial group acting on one point we have $\psi_0(z)=z/(1-z)$, and so $\psi_0^{-1}(y)=y/(1+y)$. By recurrence we obtain the formula
$$\psi_b^{-1}(y)=\frac{y(1+y)^{b-1}}{(1+r_1y)\ldots(1+r_by)}$$
and the Lagrange inversion formula gives the result.
\end{proof}

As an example, with $p=\sum_j(r_j-1)$ and $q=\sum_j(r_j-1)^2$ we obtain $c_2=1+p$, which is the number of colors, and then $c_3=1+2p+(3p^2-q)/2$. Here are the values up to $k=6$, for the $2$ chains corresponding to the Walsh tori at $m=4$, which are computed by \texttt{binary.py} in the second case:

\begin{center}
\begin{tabular}{|c|c|c|c|c|c|c|}
\hline
$(r_1,\ldots,r_b)$&$c_1$&$c_2$&$c_3$&$c_4$&$c_5$&$c_6$\\
\hline
$(4,4)$&1&7&58&523&4966&48838\\
\hline
$(2,2,2,2)$&1&5&31&213&1556&11843\\
\hline
\end{tabular}
\end{center}

We can deduce as well from the above formula the growth rate of the moments:

\begin{proposition}\label{endpoint}
The number $\rho$ for the quantum group $U$ is given by
$$\rho=\inf_{y>0}\frac{(1+r_1y)\ldots(1+r_by)}{y(1+y)^{b-1}}$$
and $U$ is coamenable precisely when $b=1$, or $b=2$ and $r_1=r_2=2$. For a chain with $b\geq3$ quotients, all of order $2$, we have $\rho=b^b/(b-1)^{b-1}$.
\end{proposition}

\begin{proof}
The number $1/\rho$ is the radius of convergence of $\psi_b$. Since $\psi_b$ has positive coefficients, it increases on $[0,1/\rho)$, and is singular at $1/\rho$, by the Pringsheim theorem. Consider now the inverse function $z(y)=\psi_b^{-1}(y)$, with $y>0$. We have the following formula:
$$\frac{(1+y)yz'(y)}{z(y)}=\sum_j\frac{1+y}{1+r_jy}-(b-1)$$

(1) The function on the right decreases, from $1$ at $y=0$ to $\sum_j1/r_j-(b-1)$ at $y=\infty$. Thus $z(y)$ first increases, and then possibly decreases, after a unique critical point. As long as $z(y)$ increases its inverse $\psi_b$ is analytic, and at the critical point, or at $y=\infty$ if there is no critical point, $\psi_b$ is singular. Thus $1/\rho$ is the supremum of $z(y)$, as claimed.

(2) When $y\to\infty$ the quantity in the statement converges to $r_1\ldots r_b=N$. Thus $\rho=N$ precisely when there is no critical point, that is, when $\sum_j1/r_j\geq b-1$. Since we have $r_j\geq2$, this happens precisely when $b=1$, or $b=2$ and $r_1=r_2=2$.

(3) If all the orders are $2$, the critical point is given by $b(1+y)=(b-1)(1+2y)$, so $y=1/(b-2)$, and by replacing we obtain the formula in the statement.
\end{proof}

The last assertion gives $\rho=27/4$ at $b=3$, and $\rho=256/27$ at $b=4$. Regarding the coamenability, at $b=2$ our result agrees with the one of Fima and Troupel in \cite{fima}. Finally, when all the orders are $2$, the quantum group $U$ is an iterated free wreath product by $S_2^+=\mathbb Z_2$, and by \cite{trees} this is the quantum automorphism group of the rooted binary tree of depth $b$, acting on its $2^b$ leaves.

\section{Deformed Fourier matrices}

We construct now the matrices associated to the chains of subgroups. As before, let $X$ be a finite abelian group of order $N$, with a chain $0=K_0<K_1<\ldots<K_b=X$. We denote by $\lambda|K_j$ the restriction of a character $\lambda\in\widehat X$ to the subgroup $K_j$, and we set $K_j^\perp=\{\lambda\in\widehat X\,|\,\lambda|K_j=1\}$.

\begin{definition}
The full family associated to the chain $0=K_0<K_1<\ldots<K_b=X$ is formed by the matrices
$$H_{x\lambda}=\lambda(x)\prod_{j=1}^{b-1}z^j_{x+K_j,\lambda|K_j}$$
with $x\in X$, $\lambda\in\widehat X$, depending on independent parameters $z^j_{x+K_j,\lambda|K_j}\in\mathbb T$.
\end{definition}

Thus at each step $1\leq j<b$ we cut the matrix into rectangles, consisting of the rows in a given coset of $K_j$, and of the columns having a given restriction to $K_j$, and we multiply each rectangle by its own parameter. We call this the $j$-th layer of the construction. As an example, here are the $2$ layers for a group of order $8$, with $3$ quotients of order $2$, and with one of the rectangles being colored, in each case:

\begin{center}
\begin{tikzpicture}[scale=0.38]
\fill[linkred!50] (0,6) rectangle (4,8);
\fill[citeblue!45] (12,4) rectangle (14,8);
\foreach \x in {0,12}{\draw[gray!60] (\x,0) grid (\x+8,8);}
\foreach \y in {0,2,4,6,8}{\draw[very thick] (0,\y)--(8,\y);}
\foreach \x in {0,4,8}{\draw[very thick] (\x,0)--(\x,8);}
\foreach \y in {0,4,8}{\draw[very thick] (12,\y)--(20,\y);}
\foreach \x in {12,14,16,18,20}{\draw[very thick] (\x,0)--(\x,8);}
\node at (4,-0.9) {$j=1$};
\node at (16,-0.9) {$j=2$};
\end{tikzpicture}
\end{center}

In order to check that our matrices are Hadamard, consider $2$ distinct rows $x,y$, and choose $j$ such that $x-y\in K_j-K_{j-1}$. In the quotient of these rows the parameters of the layers $j,\ldots,b-1$ cancel, and the remaining ones only depend on $\lambda|K_{j-1}$. But the sum of the numbers $\lambda(x-y)$ over the characters $\lambda$ having a given restriction to $K_{j-1}$ vanishes, because $x-y\notin K_{j-1}$. Thus, the rows are orthogonal.

At $b=2$ these are the usual deformed Fourier matrices, appearing in Theorem E with $X=A\times\widehat B$ and $K_1=\widehat B$, whose quantum groups were studied in \cite{formal,bbfour}. Observe also that when transposing $H$ we obtain a matrix of the same type, over the group $\widehat X$, and with respect to the chain $0<K_{b-1}^\perp<\ldots<K_1^\perp<\widehat X$, whose successive quotients are $\widehat A_b,\ldots,\widehat A_1$.

We will compute now the fixed points of the quantum group of the full family. For this purpose, we use the following notation, where the translation by $l\in X$ only affects the last $k-j$ variables:
$$x^{j,l}=(x_1,\ldots,x_j,x_{j+1}+l,\ldots,x_k+l)$$

\begin{definition}
Given a function $g:X\to\mathbb C$ and an element $l\in X$, we consider the operator
$$(\partial_{g,l}f)(x)=\sum_{j=1}^kg(x_j)\left[f(x^{j-1,l})-f(x^{j,l})\right]$$
on the functions $f:X^k\to\mathbb C$. We denote by $D_k$ the space of functions $f:X^k\to\mathbb C$ which are invariant under the joint translations, and satisfy $\partial_{g,l}f=0$, for any $1\leq j<b$, any $l\in K_j$, and any function $g$ which is constant on the cosets of $K_j$.
\end{definition}

As an example, at $k=3$ the above operators are given by
$$\begin{aligned}
(\partial_{g,l}f)(x,y,z)&=g(x)[f(x+l,y+l,z+l)-f(x,y+l,z+l)]\\
&+g(y)[f(x,y+l,z+l)-f(x,y,z+l)]\\
&+g(z)[f(x,y,z+l)-f(x,y,z)]
\end{aligned}$$
and when $g$ is constant, and $f$ is invariant under the joint translations, the sum telescopes, and vanishes. The interest in these operators comes from the following result:

\begin{theorem}\label{layers}
For the quantum group $G$ of the full family associated to a chain of subgroups we have $Fix(u^{\otimes k})=D_k$, for any $k\in\mathbb N$.
\end{theorem}

\begin{proof}
Given $f:X^k\to\mathbb C$, consider the following matrices, depending on the parameters of the family:
$$M_f(x)=\sum_yf(y)P_{x_1y_1}\ldots P_{x_ky_k}$$

According to Proposition \ref{fixed}, we have $f\in Fix(u^{\otimes k})$ precisely when $M_f(x)=f(x)1$, for any $x\in X^k$, and for any choice of the parameters.

(1) At the Fourier matrix, where all the parameters are $1$, we know from Proposition \ref{fourier} that this condition means that $f$ is invariant under the joint translations.

(2) Let us start with a matrix $H$ having the layers $1,\ldots,j-1$ trivial, and let us multiply its entries by $e^{itg(x)d(\lambda)}$, with $t\in[0,1]$, with $g$ being the characteristic function of a coset of $K_j$, and with $d(\lambda)$ being a real function of $\lambda|K_j$. We can write $d(\lambda)=\sum_{l\in K_j}d_l\lambda(l)$, and with $T_l=diag(\lambda(l))$ we have $diag(d)=\sum_ld_lT_l$. Now observe that for $l\in K_j$ the rows $x$ and $x+l$ of our matrices have the same parameters. Thus, multiplying the quotient of the rows $x,y$ by the vector $(\lambda(l))$ gives the quotient of the rows $x+l,y$, which is the same as the quotient of the rows $x,y-l$, up to a scalar, and so:
$$T_lP_{xy}T_l^*=P_{x+l,y}=P_{x,y-l}$$

On the other hand, the quotient of the rows $x,y$ gets multiplied by $e^{it(g(x)-g(y))d}$, so with respect to $t$ we have the following formula, with the brackets being commutators:
$$\dot{P}_{xy}=i(g(x)-g(y))\sum_ld_l[T_l,P_{xy}]\quad,\quad[T_l,P_{xy}]=(P_{x+l,y}-P_{xy})T_l=(P_{x,y-l}-P_{xy})T_l$$

(3) By using these formulae, let us compute the derivative of $M_f(x)$. When differentiating the $j$-th factor of a product $P_{x_1y_1}\ldots P_{x_ky_k}$, we can move $T_l$ to the right, which translates by $l$ the indices $x_{j+1},\ldots,x_k$, or by $-l$ the indices $y_{j+1},\ldots,y_k$. We use the first possibility for the terms with $g(x_j)$, and the second one for the terms with $g(y_j)$, followed by a change of variables which moves the translations to $f$. We obtain:
$$\dot{M}_f(x)=i\sum_{l\in K_j}d_l\left[(\partial_{g,l}M_f)(x)-M_{\partial_{g,l}f}(x)\right]T_l$$

(4) Assume now $f\in D_k$. Any matrix in our family can be reached from the Fourier matrix by a sequence of deformations as in (2), by first inserting the layer $b-1$, one coset at a time, then the layer $b-2$, and so on. At each step we have $\partial_{g,l}f=0$, so the above formula is a linear differential equation for the matrices $M_f(x)$, and the constant function $f(x)1$ is a solution of it. Thus, if $M_f(x)=f(x)1$ holds at $t=0$ then this holds at any $t$, and we conclude that $f$ is fixed.

(5) Conversely, assume that $f$ is fixed. By (1) it is invariant under the joint translations. Let us use now (3), at the Fourier matrix. Since $M_f(x)=f(x)1$ at any $t$, the derivative vanishes, for any choice of $d$. By linearity, this shows that for any $l\in K_j$ we have:
$$M_{\partial_{g,l}f}(x)=(\partial_{g,l}f)(x)1$$

By (1) the function $\partial_{g,l}f$ is therefore invariant under the joint translations. But its average over the joint translations is $0$, because by averaging we can replace $g$ by a constant, and then the sum telescopes. Thus $\partial_{g,l}f=0$, and so $f\in D_k$, as desired.
\end{proof}

Before going further, let us mention that the above result shows that $D_k$ is stable under the cyclic permutations of the variables, because so are the spaces $Fix(u^{\otimes k})$, by Frobenius duality.

In the above proof we have only used, for the converse, the derivatives at the Fourier matrix. This suggests that a single matrix might be enough, provided that its derivatives see everything. The specialization of the parameters, for more general families, is discussed in \cite{random}. In our case we will be more explicit. Consider the matrices of the form
$$H_{x\lambda}=\lambda(x)z^{n(x,\lambda)}\quad,\quad n=n_1+\ldots+n_{b-1}$$
with $z\in\mathbb T$, and with $n_j(x,\lambda)\in\mathbb Z$ depending only on $x+K_j$ and $\lambda|K_j$. We have:

\begin{theorem}\label{onematrix}
Assume that the Fourier coefficient
$$\widehat n(\alpha,l)=\sum_{x\lambda}n(x,\lambda)\overline{\alpha(x)\lambda(l)}$$
is nonzero whenever $\alpha\in K_j^\perp$ and $l\in K_j$, for some $1\leq j<b$. Then for any transcendental number $z\in\mathbb T$, the above matrix has the same quantum group as the full family. The same holds for the column quantum groups.
\end{theorem}

\begin{proof}
Let us write $n(x,\lambda)=\sum_lg_l(x)\lambda(l)$. Then each $g_l$ is a linear combination of functions which are constant on the cosets of the subgroups $K_j$ containing $l$, and its Fourier coefficients are the numbers $\widehat n(\alpha,l)/N$.

(1) Consider the matrices $M_f(x)$ as in the previous proof, for our matrix with $z=e^{it}$, and let $f$ be invariant under the joint translations. By adding the contributions of the various layers, the formula (3) there, at $t=0$, where $M_f(x)=\sum_cf(x-c)e_c$, with $x-c=(x_1-c,\ldots,x_k-c)$, becomes:
$$\dot{M}_f(x)=i\sum_{cl}\left[(\partial_{g_l,l}f)(x)-(\partial_{g_l,l}f)(x-c)\right]e_cT_l$$

Here $e_cT_l$ is, up to a scalar, the matrix unit mapping the row $c-l$ of the Fourier matrix to the row $c$. Thus, if $\dot{M}_f(x)=0$ for any $x$, the functions $\partial_{g_l,l}f$ are invariant under the joint translations, and as in the previous proof, we obtain $\partial_{g_l,l}f=0$.

(2) Since $f$ is invariant under the joint translations, we can replace here $g_l$ by any of its translates. Now by Fourier analysis on $X$, the span of the translates of $g_l$ contains all the characters $\alpha$ such that $\widehat n(\alpha,l)\neq0$. By our assumption, for any $j$ such that $l\in K_j$, this span contains the characters $\alpha\in K_j^\perp$, and so all the functions which are constant on the cosets of $K_j$. We conclude that $f\in D_k$.

(3) Let us go back now to our matrix, for an arbitrary $z\in\mathbb T$. The equations $M_f(x)=f(x)1$ form a linear system for $f$, with the coefficients being Laurent polynomials in $z$, having algebraic coefficients. With respect to the basis formed by the rows of the Fourier matrix, the off-diagonal equations are trivial at $z=1$, so we can divide them by $z-1$. At $z=1$ the system becomes the one formed by the invariance under the joint translations, and by the equations $\dot{M}_f(x)=0$, and by (1) and (2) its space of solutions is contained in $D_k$. Thus, some minor of size $N^k-\dim D_k$ is nonzero at $z=1$. Such a minor is a nonzero Laurent polynomial with algebraic coefficients, so it is nonzero at any transcendental number $z$. We conclude that the space of fixed points for our matrix has dimension at most $\dim D_k$. But this space contains $D_k$, because our matrix belongs to the full family, so we have equality, for any $k$, and Proposition \ref{tannaka} gives the result.

(4) Finally, the assumption in the statement is symmetric in the rows and columns, and the transpose of the full family is the full family associated to the chain formed by the subgroups $K_j^\perp$. Thus, the result holds as well for the column quantum groups.
\end{proof}

We can now prove the second assertion in Theorem C, and also go back to the Walsh tori. We denote by $1_E$ the characteristic function of a set $E$. We have:

\begin{theorem}\label{points}
Let $z\in\mathbb T$ be a transcendental number.
\begin{enumerate}
\item The matrix $H_{x\lambda}=\lambda(x)z^{n(x,\lambda)}$ with $n(x,\lambda)=\#\{1\leq j<b|x\in K_j,\lambda\in K_j^\perp\}$ has the same row and column quantum groups as the full family.

\item The ordinary and switched Walsh tori have the same row and column quantum groups as the full families associated to the chains in Proposition \ref{chains}.

\item These latter quantum groups are those of the individual matrices $H_z,H'_z$ obtained by setting $z_{00}=z^3$, $z_{0s}=z_{s0}=z$, and $z_{ij}=1$ otherwise.
\end{enumerate}
\end{theorem}

\begin{proof}
We use the previous theorem, by computing each time the Fourier coefficients:

(1) Here $n$ is the sum of the functions $1_{K_j}(x)1_{K_j^\perp}(\lambda)$, whose Fourier coefficient at $(\alpha,l)$ is $|K_j|\cdot|K_j^\perp|=N$ if $\alpha\in K_j^\perp$ and $l\in K_j$, and is $0$ otherwise. Thus $\widehat n(\alpha,l)$ is $N$ times the number of indices $1\leq j<b$ having this latter property, and the assumption in the theorem is satisfied.

(2) Let us multiply the rows and columns of our matrices by signs, as in Section 1, so that the matrix with $z=1$ has the entries $w(a,j)w(b,i)$. This is the Fourier matrix of $X=V\times V$, with the column $(j,b)$ corresponding to the character $(i,a)\to w(a,j)w(b,i)$. For the subgroup $\{0\}\times V$, the cosets are given by $i$, and the restrictions of the characters are given by $j$. Thus, in the ordinary case, our torus is contained in the full family associated to the chain $0<\{0\}\times V<V\times V$. In the switched case, we have in addition the exceptional parameters $z_{0,p(a)}$, on the rows $(0,a)$ and columns $(j,b)$ with $j\in\{s,t\}$, and the transposed ones. But $p(a)$ is given by the coset of $(0,a)$ with respect to $\{0\}\times h^\perp$, and the condition $j\in\{s,t\}$ specifies the restriction to this subgroup, so these parameters are part of the layer of $\{0\}\times h^\perp$. Similarly, the transposed ones are part of the layer of $\{0,h\}\times V$. Thus, the switched torus is contained in the full family associated to the second chain in Proposition \ref{chains}.

(3) It remains to prove that for the matrices in (3), the assumption in the previous theorem is satisfied. In the switched case, the function $n$ is a sum of $3$ terms, corresponding to the subgroups $K_1,K_2,K_3$ in Proposition \ref{chains}, each of them being the characteristic function of a rectangle, that is, of a coset of $K_j$ times a coset of $K_j^\perp$, multiplied respectively by $1,3,1$. The Fourier coefficient of such a characteristic function, at $(\alpha,l)$ with $\alpha\in K_j^\perp$ and $l\in K_j$, is $\pm N$, and is $0$ otherwise. But the set of indices $j\in\{1,2,3\}$ satisfying $\alpha\in K_j^\perp$ and $l\in K_j$ is an interval, because $l\in K_j$ holds for $j$ big, and $\alpha\in K_j^\perp$ holds for $j$ small. Thus $\widehat n(\alpha,l)/N$ is one of the numbers $\pm1$, $\pm3$, $\pm1\pm3$, $\pm3\pm1$, $\pm1\pm3\pm1$, when this interval is nonempty, and these numbers are all nonzero. In the ordinary case the $3$ rectangles, which are blocks, all correspond to $K_1=\{0\}\times V$, and we obtain numbers of type $\pm1\pm3\pm1$, which are nonzero as well.
\end{proof}

Summarizing, the $2$ Walsh tori, and some explicit points of them, have as fixed points the spaces $D_k$ for the corresponding chains. For the ordinary torus, the same proof shows that we can use as well the matrices having $z_{00}=z$ as only nontrivial parameter. Since for $z_{0s}=z_{0t}$ the $2$ tori coincide, we conclude that $G\subset G'$, with $G,G'$ being the quantum groups of the ordinary and switched tori. This inclusion is strict, because the numbers $c_2$ are different.

\section{Words, runs, binary chains}

We have now $2$ quantum groups associated to a chain of subgroups, namely the quantum group $G$ of the full family, with $Fix(u^{\otimes k})=D_k$, and the quantum group $U$ preserving the colors, with $Fix(u^{\otimes k})=F_k$. In this section and in the next one we compare them. We will see in particular that we have $F_k\subset D_k$, and so $G\subset U$.

The idea is to use Fourier analysis over the subgroups in the chain. Let $K=K_j$ with $1\leq j<b$. A function $f:X^k\to\mathbb C$ can be studied separately on each product of cosets $C_1\times\ldots\times C_k$, with $C_i\in X/K$. By choosing a point in each coset we can identify $C_i=K$, and we can expand $f$ as a combination of functions of the following type, that we call Fourier terms of $f$, with $\alpha_i\in\widehat K$:
$$\alpha(x)=\alpha_1(x_1)\ldots\alpha_k(x_k)\quad,\quad x_i\in C_i$$

If $f$ is invariant under the joint translations by $K$, we have $\alpha_1\ldots\alpha_k=1$ for all the Fourier terms. In this case, consider the partial products $p_i=(\alpha_1\ldots\alpha_i)^{-1}$. These satisfy
$$p_0=p_k=1\quad,\quad\alpha_i=p_{i-1}p_i^{-1}$$
and we regard them as a closed path in $\widehat K$, with the $i$-th step, from $p_{i-1}$ to $p_i$, being labeled by the letter $C_i$. We will use as well the free product of $|X/K|$ copies of $\widehat K$, indexed by the cosets $C\in X/K$. We denote by $g^C_\alpha$ the element $\alpha\in\widehat K$ in the copy indexed by $C$. We have:

\begin{proposition}\label{words}
Let $f:X^k\to\mathbb C$ be a function which is invariant under the joint translations.
\begin{enumerate}
\item We have $f\in D_k$ precisely when for any $K=K_j$ with $1\leq j<b$, any Fourier term of $f$, and any coset $C\in X/K$, we have the following equality of multisets:
$$\{p_{i-1}|C_i=C\}=\{p_i|C_i=C\}$$

\item If $f\in F_k$, then for any Fourier term of $f$ as above we have $g^{C_1}_{\alpha_1}\ldots g^{C_k}_{\alpha_k}=1$, inside the free product of the copies of $\widehat K$.
\end{enumerate}
In particular we have $F_k\subset D_k$, and so $G\subset U$.
\end{proposition}

\begin{proof}
We use the definition of the operators $\partial_{g,l}$, and Proposition \ref{tannaka}.

(1) When translating by $l\in K$ the variables $x_{i+1},\ldots,x_k$, the above Fourier term gets multiplied by $\alpha_{i+1}(l)\ldots\alpha_k(l)=p_i(l)$. Thus, with $g$ being the characteristic function of $C$, the operator $\partial_{g,l}$ multiplies our Fourier term by the following quantity:
$$\sum_{C_i=C}(p_{i-1}(l)-p_i(l))$$

By linear independence of the characters of $K$, this vanishes for any $l\in K$ precisely when we have the equality of multisets in the statement.

(2) Consider the group algebra of the free product, and the following elements, with $C\in X/K$, $l\in K$, and $x\in X$, all the other entries of $u$ being by definition $0$:
$$e^C_l=\frac{1}{|K|}\sum_{\alpha\in\widehat K}\overline{\alpha(l)}g^C_\alpha\quad,\quad u_{x,x+l}=e^{x+K}_l$$

Since $\alpha\to g^C_\alpha$ is a representation of $\widehat K$, for any $C$ the elements $e^C_l$ are projections, summing up to $1$, so $u$ is a magic unitary. Now observe that $u$ preserves the colors. Indeed, for $2$ points in the same coset of $K$, a product $u_{x,x+l}u_{y,y+l'}$ is $0$ unless $l=l'$, and for $2$ points in different cosets, the translations by elements of $K$ do not change the color. We conclude that $f$ is fixed by $u$. But $\sum_l\alpha(l)e^C_l=g^C_\alpha$, so the action of $u$ multiplies each Fourier term by the word $g^{C_1}_{\alpha_1}\ldots g^{C_k}_{\alpha_k}$, which must be therefore equal to $1$.

(3) Finally, assume that a word as in (2) is trivial. Then it can be reduced to the empty word, by grouping neighboring letters belonging to the same copy, and by deleting the letters equal to $1$. For any coset $C$, these operations do not change the formal sum $\sum_{C_i=C}([p_{i-1}]-[p_i])$, because the contributions of $2$ neighboring letters telescope, and because for a trivial letter we have $p_{i-1}=p_i$. Thus this sum is $0$, and we obtain the condition in (1). Since the functions in $F_k$ are invariant under the joint translations, which preserve the colors, we conclude that $F_k\subset D_k$.
\end{proof}

As an illustration, let $K=\mathbb Z_3$, and assume that $X/K$ has $2$ elements $A,B$. The path $1,a,b,1,a,b,1$ in $\widehat K=\{1,a,b\}$, with letters $ABABAB$, satisfies the condition in (1), because both $A$ and $B$ have $1,a,b$ as starting points, and as ending points. However, the corresponding word has all its letters nontrivial, so it is reduced, and nontrivial. Thus for $k\geq6$ the inclusion $F_k\subset D_k$ can be strict, and we will see later that this example is typical.

In order to construct functions in $F_k$, we use the following fact:

\begin{proposition}\label{operations}
The spaces $F_k$ have the following properties:
\begin{enumerate}
\item If $f\in F_k$ and $f'\in F_l$ then $f\otimes f'\in F_{k+l}$, and $F_k$ is stable under the cyclic permutations of the variables.

\item If $f\in F_k$ then $f$ multiplied by the characteristic function of the set where $x_i,x_{i+1}$ have a given color belongs to $F_k$, for any $i$, taken cyclically.

\item If $f$ belongs to the analogous space for the chain $0<K_1<\ldots<K_{b-1}$, and we extend it by joint translations to the points of $X^k$ having all the components in the same coset of $K_{b-1}$, and by $0$ elsewhere, then the function that we obtain belongs to $F_k$.
\end{enumerate}
\end{proposition}

\begin{proof}
This follows from the definition of $U$, as follows:

(1) This holds for any quantum permutation group.

(2) If $u_{x_iy_i}u_{x_{i+1}y_{i+1}}\neq0$ then the pairs $(x_i,x_{i+1})$ and $(y_i,y_{i+1})$ have the same color. Thus, in the equation for the fixed points we can multiply $f(y)$ by a function of the color of $(y_i,y_{i+1})$, and $f(x)$ by the same function of the color of $(x_i,x_{i+1})$. For the pair $(x_k,x_1)$ we use (1).

(3) With the notations from the proof of Proposition \ref{wreath}, the entries of $u$ are $p_sw^{(a)}_{xy}$. If all the points $x_i$ are in the coset indexed by $a$, the equation to be verified is the one for $w^{(a)}$, multiplied by $p_s$, and summed over $s$. If the points $x_i$ are not in the same coset, both sides are $0$.
\end{proof}

Now let $K=K_{b-1}$ be the biggest proper subgroup in our chain. We consider the functions $f\in D_k$ which are supported on the points $x$ whose sequence of cosets $C_1,\ldots,C_k\in X/K$ is a given word, up to the joint translations. Any element of $D_k$ is a sum of such functions, which are also in $D_k$, because the operators $\partial_{g,l}$ with $l\in K$ preserve the sequence of cosets. We cut the word $C_1\ldots C_k$, written on a circle, into runs, which are the maximal strings of equal letters. For instance the word $0011101$ has $4$ runs, as follows:

\begin{center}
\begin{tikzpicture}[scale=1.25]
\draw[thick,gray] (0,0) circle (1);
\foreach \i/\t/\c in {0/0/linkred,1/0/linkred,2/1/citeblue,3/1/citeblue,4/1/citeblue,5/0/linkred,6/1/citeblue}{
\fill[\c] ({90-51.43*\i}:1) circle (0.07);\node at ({90-51.43*\i}:1.25) {$\t$};}
\foreach \a/\b/\c in {90/38.57/linkred,-12.86/-115.71/citeblue}{\draw[line width=2.5pt,\c] (\a:1) arc (\a:\b:1);}
\end{tikzpicture}
\end{center}

For each run $R$, consisting of $|R|$ variables, we let $E_R$ be the orthogonal projection onto the functions which, as functions of the variables in $R$, belong to the space $D_{|R|}$ of the chain $0<K_1<\ldots<K_{b-1}=K$. We have the following result:

\begin{proposition}\label{runs}
Assume that the word $C_1\ldots C_k$ has at least $2$ runs, and let $f\in D_k$ be a function supported on this word, up to the joint translations.
\begin{enumerate}
\item The projections $E_R$ commute, and $E_Rf\in D_k$ for any run $R$.

\item If $F_l=D_l$ holds for $l=|R|$, for the chain in $K$, and for $l=k-|R|$, for the chain in $X$, then $E_Rf\in F_k$.
\end{enumerate}
\end{proposition}

\begin{proof}
By cyclicity we can assume that the runs are intervals of $\{1,\ldots,k\}$, in order. We denote by $T_l^R$ the translation by $l\in K$ of all the variables in $R$, and by $\partial^R_{g,l}$ the operator $\partial_{g,l}$ over the variables in $R$.

(1) The projections $E_R$ commute, because they act on different variables. Let us look now at the equations defining $D_k$, on our word. By grouping the terms according to the runs, we have
$$\partial_{g,l}=\sum_R\partial^R_{g,l}\prod_{R'>R}T_l^{R'}$$
for $l\in K$. For real $g$, a change of variables shows that the adjoint of $\partial_{g,l}^R$ is $\partial_{g,-l}^R$. Since the image of $E_R$ is the common kernel of the operators $\partial_{g,l}^R$ and $T_l^R-1$, we obtain $\partial_{g,l}^RE_R=E_R\partial^R_{g,l}=0$ and $T_l^RE_R=E_RT_l^R=E_R$. Thus $E_R$ commutes with $\partial_{g,l}$. Also, it commutes with the joint translations, and so $E_Rf\in D_k$.

(2) On the set $C_1\times\ldots\times C_k$ let us write $E_Rf=\sum_ie_i\otimes f_i$, with $(e_i)$ being a basis of the space $D_{|R|}$ of $K$, and with $f_i$ being functions of the remaining variables. These functions are invariant under the joint translations by $K$, so we can extend them by joint translations by $X$, and by $0$ elsewhere. Now in the above formula of $\partial_{g,l}$ the run $R$ does not contribute, and does not affect the other runs, so we obtain $f_i\in D_{k-|R|}$. By assumption, and by using Proposition \ref{operations} (3) for the functions $e_i$, all these functions are fixed by $U$. Thus $e_i\otimes f_i\in F_k$, up to a cyclic permutation of the variables, and by multiplying by the characteristic function of a suitable color for the pair of points where the $2$ words meet, as in Proposition \ref{operations} (2), we obtain $E_Rf\in F_k$.
\end{proof}

We can now prove our first main result regarding the inclusion $G\subset U$. We say that a chain is binary when all its quotients have order $2$. We have:

\begin{theorem}\label{binary}
For a binary chain we have $D_k=F_k$ for any $k\in\mathbb N$, and so $G=U$.
\end{theorem}

\begin{proof}
We use a recurrence on $b$, and then on $k$. Let $K=K_{b-1}$, and let $f\in D_k$ be supported on a given word $C_1\ldots C_k$, up to the joint translations. If the word is constant, then $f$ comes as in Proposition \ref{operations} (3) from an element of the space $D_k$ for $K$, and we are done by recurrence. Otherwise, the runs $R_1,\ldots,R_n$ alternate between the $2$ cosets of $K$, and so $n$ is even. Consider the decomposition
$$f=\prod_i(1-E_{R_i})f+\left(f-\prod_i(1-E_{R_i})f\right)$$
where the second term is a sum of functions of type $E_Rf'$ with $f'\in D_k$, which belong to $F_k$ by recurrence, and by Proposition \ref{runs}. Thus, we can assume that $E_Rf=0$ for any run $R$, and we have to prove that $f=0$. Assume by contradiction that we have $f\neq0$.

(1) We decompose $f$ according to the characters $\gamma_i\in\widehat K$ produced by the translations of the runs. We obtain a formula as follows, with $T_l^{R_i}f_\gamma=\gamma_i(l)f_\gamma$ for any $l\in K$:
$$f=\sum_\gamma f_\gamma\quad,\quad\gamma=(\gamma_1,\ldots,\gamma_n)\quad,\quad\gamma_1\ldots\gamma_n=1$$

We still have $E_Rf_\gamma=0$, for any $R$. We set $q_i=(\gamma_1\ldots\gamma_i)^{-1}$, so that $q_0=q_n=1$. By using $\partial_{g,l}$ with $g$ being the characteristic function of the coset of the runs $R_1,R_3,\ldots,R_{n-1}$, as in the proof of Proposition \ref{words}, we obtain that when $f_\gamma\neq0$ we have:
$$\sum_{i=0}^{n-1}(-1)^iq_i(l)=0\quad,\quad\forall l\in K$$

(2) Let $H=K_{b-2}$, let $\eta$ be the nontrivial character of $K$ which is trivial on $H$, and choose $v\in K-H$, so that $\eta(v)=-1$. We choose as well a number $\zeta\in\mathbb T$ with $Re(\zeta)>0$, and with $Re(\zeta\alpha(v))\neq0$ for any $\alpha\in\widehat K$. To any $\gamma$ with $f_\gamma\neq0$ we associate the following numbers:
$$a_i=Re\left(\zeta(-1)^iq_i(v)\right)\quad,\quad i=0,1,\ldots,n-1$$

These numbers are nonzero, we have $a_0>0$, and their sum is $0$ by (1). Thus, there is an index $1\leq s\leq n-1$ such that $a_0,\ldots,a_{s-1}>0$ and $a_s<0$. We choose $\gamma$ such that this index $s$ is maximal.

(3) Let $L\subset H$ be a subgroup in our chain, let $\tau$ be a nontrivial character of $K$ which is trivial on $L$, and consider $\partial_{g,l}$ with $l\in L$, and with $g$ being equal to $\tau$ on the coset of the run $R_s$, and to $0$ on the other coset. The multiplication by $\tau$ of any variable of $R_i$ changes $\gamma_i$ into $\gamma_i\tau$. Thus, by looking in the formula $\partial_{g,l}f=0$ at the component where $\gamma_s$ is replaced by $\gamma_s\tau$, we obtain
$$\sum_i\partial_{g,l}^{R_i}\prod_{j>i}T_l^{R_j}f_{\gamma^{(i)}}=0$$
with the sum over the runs $R_i$ having the same coset as $R_s$, where $\gamma^{(s)}=\gamma$, and where for $i\neq s$ the sequence $\gamma^{(i)}$ is obtained from $\gamma$ by replacing $\gamma_s\to\gamma_s\tau$ and $\gamma_i\to\gamma_i\tau^{-1}$. In terms of the numbers $q_j$, this replacement is as follows:
$$q_j\to q_j\tau^{-1}\ {\rm for}\ s\leq j<i\ ,\ {\rm if}\ i>s\quad,\quad q_j\to q_j\tau\ {\rm for}\ i\leq j<s\ ,\ {\rm if}\ i<s$$

(4) We first use this with $L=H$ and $\tau=\eta$, where $\eta(v)=-1$. If $i>s$ then $a_0,\ldots,a_{s-1}$ do not change, and $a_s$ becomes positive, so $f_{\gamma^{(i)}}=0$, by maximality of $s$. If $i<s$ then the sum of the numbers $a_j$ changes by $-2(a_i+\ldots+a_{s-1})\neq0$, so it is no longer $0$, and again $f_{\gamma^{(i)}}=0$. Thus only the term $i=s$ remains, and we obtain $\partial_{g,l}^{R_s}f_\gamma=0$, for any $l\in H$.

(5) We show now that this implies $\gamma_s|H=1$. Let us fix the cosets modulo $H$ of the variables in $R_s$, and look at a Fourier term over $H$. Let $\rho_0,\ldots,\rho_d\in\widehat H$ be the corresponding partial products, with $\rho_0=\gamma_s|H$ and $\rho_d=1$, where $d=|R_s|$. As in the proof of Proposition \ref{words}, we obtain
$$\sum_{i=1}^d\varepsilon_i([\rho_{i-1}]-[\rho_i])=0$$
as a formal sum, with $\varepsilon_i=\pm1$ being the values of $\eta$ on the variables in $R_s$. Modulo $2$ all the signs disappear, the sum telescopes, and we obtain $[\rho_0]=[\rho_d]$, and so $\gamma_s|H=1$.

(6) Thus we have $\gamma_s=1$ or $\gamma_s=\eta$. In the latter case we have $q_s(v)=-q_{s-1}(v)$, and so $a_s=a_{s-1}>0$, contradiction. We conclude that we have $\gamma_s=1$, and this holds for any $\gamma$ with $f_\gamma\neq0$, and with maximal index $s$.

(7) We go back now to (3), with $L,\tau$ arbitrary. For $i>s$ the numbers $a_0,\ldots,a_{s-1}$ do not change when passing from $\gamma$ to $\gamma^{(i)}$. For $i<s$ and $\tau(v)=1$, none of the numbers $a_j$ changes. Thus, if $f_{\gamma^{(i)}}\neq0$, then $\gamma^{(i)}$ has maximal index $s$ too, and by (6) its $s$-th component must be $1$. But this component is $\gamma_s\tau=\tau\neq1$, contradiction. Finally, for $i<s$ and $\tau(v)\neq1$ the sum of the numbers $(-1)^jq_j(v)$ changes by
$$(\tau(v)-1)\sum_{j=i}^{s-1}(-1)^jq_j(v)$$
which is nonzero, because by multiplying the sum by $\zeta$ we obtain a number having real part $a_i+\ldots+a_{s-1}>0$. Thus we have $f_{\gamma^{(i)}}=0$ in all cases, and we obtain $\partial_{g,l}^{R_s}f_\gamma=0$.

(8) This formula holds for any nontrivial $\tau$ which is trivial on $L$, and it holds as well for $\tau=1$, because $\gamma_s=1$. Thus, as a function of the variables in $R_s$, the function $f_\gamma$ satisfies all the equations defining the space $D_d$ for $K$, and so $E_{R_s}f_\gamma=f_\gamma\neq0$. But this contradicts $E_{R_s}f_\gamma=0$, and we are done.
\end{proof}

As a consequence, by using Theorem \ref{points}, we can now fully understand the switched Walsh torus at $N=16$, whose associated chain is binary:

\begin{theorem}\label{sixteen}
The row and column quantum groups of the switched Walsh torus at $N=16$ are the quantum automorphism group of the rooted binary tree with $16$ leaves, acting on the leaves. The moments of the main character, and their growth rate, are given by
$$c_k=\frac{1}{k}\,[y^{k-1}]\,\frac{(1+2y)^{4k}}{(1+y)^{3k}}\quad,\quad\rho=\frac{256}{27}$$
and the same holds for the individual matrix from Theorem \ref{points}, at $m=4$.
\end{theorem}

\begin{proof}
By Theorem \ref{points} and Theorem \ref{binary} our quantum groups are equal to the quantum group $U$ of the binary chain of depth $4$. Thus the result follows from Theorem \ref{moments} and Proposition \ref{endpoint}, and from the comments made after this latter result, regarding the binary tree.
\end{proof}

The first moments are $1,5,31,213,1556,11843,92842,744277$. The program \texttt{binary.py} computes them up to $k=12$, and also checks the main step in the above proof, for up to $8$ runs. Observe that we only need a binary chain of depth $4$, in any finite abelian group of order $16$. For instance the full family over $\mathbb Z_{16}$, with the chain formed by all the subgroups, produces the same quantum group.

\section{Moments up to degree 6}

We prove here Theorem D, by comparing the spaces $F_k\subset D_k$ for an arbitrary chain, up to $k=6$. We use the paths in $\widehat K$ and the letters in $X/K$ from the previous section. We have seen there that at $k=6$ the letters $ABABAB$ and the path $1,a,b,1,a,b,1$ produce an element of $D_6-F_6$, and the same happens when interchanging the roles of the letters and of the points. In general, given $1\leq j<b$, consider $3$ consecutive subgroups of our chain:
$$H=K_{j-1}\ ,\ K=K_j\ ,\ J=K_{j+1}\quad,\quad u=|K/H|\ ,\ v=|J/K|$$

We use letters in $J/K$, and characters $a,b\in\widehat K$ which are trivial on $H$. We have $2$ types of closed paths, as follows, with $A=0$, and with the letters and the points which are denoted differently being distinct:

\begin{center}
\begin{tabular}{|c|c|c|c|}
\hline
type&letters&path&number of choices\\
\hline
I&$ABABAB$&$1,a,b,1,a,b,1$&$(v-1)(u-1)(u-2)$\\
\hline
II&$ABCABC$&$1,a,1,a,1,a,1$&$(v-1)(v-2)(u-1)$\\
\hline
\end{tabular}
\end{center}

It is convenient to draw these paths on the bipartite graph having as vertices the points and the letters, by going from $p_{i-1}$ to the letter $C_i$, and then to $p_i$. In both cases we obtain a closed walk of length $12$ on the complete bipartite graph $K_{2,3}$, using each of the $6$ edges twice, once in each direction. Here are the pictures, with the order in which the $3$ vertices at the bottom are visited being $1,a,b,1,a,b$ at left, and $A,B,C,A,B,C$ at right:

\begin{center}
\begin{tikzpicture}[scale=1.05]
\foreach \x/\p/\q/\r/\s/\t in {0/A/B/1/a/b,6/1/a/A/B/C}{
\foreach \u in {0.7,2.3}{\foreach \v in {0,1.5,3}{\draw[thick,gray] (\x+\u,1.6)--(\x+\v,0);}}
\foreach \u/\n in {0.7/\p,2.3/\q}{\fill[white] (\x+\u,1.6) circle(0.24);\draw[thick,linkred] (\x+\u,1.6) circle(0.24);\node at (\x+\u,1.6) {$\n$};}
\foreach \v/\n in {0/\r,1.5/\s,3/\t}{\fill[white] (\x+\v,0) circle(0.24);\draw[thick,citeblue] (\x+\v,0) circle(0.24);\node at (\x+\v,0) {$\n$};}}
\node at (1.5,-0.7) {type I};
\node at (7.5,-0.7) {type II};
\end{tikzpicture}
\end{center}

These paths produce functions in $D_6$ which are not in $F_6$, as follows:

\begin{proposition}\label{extra}
Associated to any path as above, with letters $C_1,\ldots,C_6$ and points $p_0,\ldots,p_6$, is the function $f:X^6\to\mathbb C$ given by
$$f(x)=\prod_{i=1}^6(p_{i-1}p_i^{-1})(x_i)$$
if $x_i-x_1\in C_i$ for any $i$, and $f(x)=0$ otherwise, where we have extended the points $p_i\in\widehat K$ to characters of $X$. All these functions, over all the indices $1\leq j<b$, belong to $D_6$, and are linearly independent modulo $F_6$.
\end{proposition}

\begin{proof}
We use the same extension for equal points, so that the product of the $6$ characters is trivial. Thus $f$ is invariant under the joint translations. Let us check that we have $\partial_{g,l}f=0$, with $l\in L$, and with $g$ being the characteristic function of a coset of $L$, for all the subgroups $L\neq X$ in the chain:

(1) For $L\subset H$ the characters $p_i$ are trivial on $L$, so $f$ does not change when translating some of its variables by $l$, and we have $\partial_{g,l}f=0$.

(2) For $L=K$ we use Proposition \ref{words}. In type I the starting points for the letter $A$ are $1,b,a$, the ending points are $a,1,b$, and the situation is similar for the letter $B$. In type II, each letter has starting points $1,a$, and ending points $a,1$. Thus the multisets coincide.

(3) For $L\supset J$, a nonzero term $f(x^{i,l})$ can only appear when all the variables $x_1,\ldots,x_6$ are in the same coset of $L$. In this case $g$ takes the same value on all of them, and the sum defining $\partial_{g,l}f$ telescopes, and vanishes.

Regarding now the last assertion, let us look at the Fourier terms over $K$. The word associated to our function in Proposition \ref{words} (2) has nontrivial letters, with neighboring letters in different copies, so it is reduced, and nontrivial. Thus, the corresponding Fourier coefficient vanishes on $F_6$. On the other hand, different functions as above have different Fourier terms, and for different indices $j$ they have disjoint supports, because $x_2-x_1\in J-K$.
\end{proof}

We can now state and prove our main result here, as follows:

\begin{theorem}\label{six}
For the quantum groups $G\subset U$ associated to a chain of subgroups, with quotients of orders $r_1,\ldots,r_b$, we have $c_k(G)=c_k(U)$ for $k\leq5$, and
$$c_6(G)-c_6(U)=\sum_{j=1}^{b-1}(r_j-1)(r_{j+1}-1)(r_j+r_{j+1}-4)$$
which vanishes precisely when $b=1$, or when the chain is binary. In these cases we have $G=U$.
\end{theorem}

\begin{proof}
Each term of the sum vanishes precisely when $r_j=r_{j+1}=2$, which gives the assertion about the vanishing. In this case we have $G=U$, by Theorem \ref{binary} in the binary case, and because at $b=1$ both quantum groups are equal to $X$. Now observe that the numbers of paths of types I and II add up to $(u-1)(v-1)(u+v-4)$. Thus by Proposition \ref{extra} we have $\geq$ in our formula, and it remains to prove that $F_k=D_k$ for $k\leq5$, and that $D_6$ is spanned by $F_6$, and by the functions in Proposition \ref{extra}. We do this by recurrence on $b$, and then on $k$.

Let $K=K_{b-1}$ and $H=K_{b-2}$, and let $f\in D_k$ be supported on a given word $C_1\ldots C_k$, with letters in $X/K$, up to the joint translations. If the word is constant, $f$ comes from the chain in $K$, and we are done by recurrence, the functions from Proposition \ref{extra} for $K$ producing those for $X$, with $j\leq b-2$. Otherwise, as in the proof of Theorem \ref{binary}, we can assume that we have $E_Rf=0$ for any run $R$, because Proposition \ref{runs} applies, with $|R|$ and $k-|R|$ being at most $5$. We decompose $f=\sum_\gamma f_\gamma$ as there, according to the characters of the runs $R_1,\ldots,R_n$, and we use the corresponding points $q_i=(\gamma_1\ldots\gamma_i)^{-1}$. If $f_\gamma\neq0$, by summing over the runs we obtain as in Proposition \ref{words}, for any letter $C$:
$$\{q_{i-1}|R_i\ {\rm has\ letter}\ C\}=\{q_i|R_i\ {\rm has\ letter}\ C\}$$

(1) We first show that each letter appears in at least $2$ runs. Indeed, if a letter $C$ appears in only one run $R$, then for functions $g$ supported on $C$ only this run contributes to $\partial_{g,l}f=0$. Thus, as a function of the variables in $R$, our function $f$ satisfies all the equations of the space $D_{|R|}$ for $K$, and so $E_Rf=f$, and $f=0$. Observe also that when $R_i$ consists of a single variable, $E_{R_i}$ is the average over this variable, and so $\gamma_i\neq1$ when $f_\gamma\neq0$.

(2) Assume that there are at most $5$ runs. By (1) there are $2$ letters, which alternate, so we have $4$ runs, with letters $A,B,A,B$. The above condition for the letter $A$ is $\{q_0,q_2\}=\{q_1,q_3\}$, and this gives $\gamma_1=\gamma_3=1$ or $\gamma_2=\gamma_4=1$. By cyclicity we can assume that we are in the first case. By (1) the runs $R_1,R_3$ have at least $2$ variables each, and since $k\leq6$, these runs have exactly $2$ variables, and $R_2,R_4$ have one variable each, so that $\gamma_2,\gamma_4\neq1$. Consider now the equations for $l\in L\subset H$, with $g$ equal to a nontrivial character $\tau$ of $K$, trivial on $L$, on the coset $A$, and to $0$ elsewhere. We look at the component where $\gamma_1=1$ is replaced by $\tau$. The run $R_1$ contributes with $f_\gamma$, and the run $R_3$ contributes with the component having characters $\tau,\gamma_2,\tau^{-1},\gamma_4$. But these are all nontrivial, so by the above condition this component is $0$. We conclude that $\partial^{R_1}_{g,l}f_\gamma=0$, and since $\gamma_1=1$, this holds as well for $\tau=1$. Thus $E_{R_1}f_\gamma=f_\gamma$, and so $f_\gamma=0$, contradiction.

(3) We are left with the case where $k=6$, and where we have $6$ runs, each consisting of one variable, with $\gamma_i\neq1$ for any $i$. Consider the closed walk of length $12$ on the bipartite graph having as vertices the points $q_i$ and the letters $C_i$, given by:
$$q_0\to C_1\to q_1\to C_2\to\ldots\to C_6\to q_6=q_0$$

By the above condition, each edge is used the same number of times in both directions. Also, the walk never goes back immediately on the same edge, because $q_{i-1}\neq q_i$ and $C_i\neq C_{i+1}$. Thus our graph has at most $6$ edges, and each vertex has at least $2$ neighbors. If each vertex had exactly $2$ neighbors, the graph would be a cycle, and the walk would turn around it always in the same direction, contradiction. Thus the graph has more edges than vertices, so it has at most $5$ vertices. Since it is bipartite, it must be the graph $K_{2,3}$, with each edge being used once in each direction.

(4) The visits on the side having $2$ vertices alternate. On the side having $3$ vertices, each vertex is visited twice, once in each direction, so the $2$ visits have different parities. Since these visits are not consecutive, their distance on the circle is $3$, and so the order of the visits is $1,2,3,1,2,3$. We conclude that we have a path as in type I or II, with the sole question being whether the points $q_i$ are trivial on $H$. In order to prove this, let $l\in H$, and let $g$ be equal to a nontrivial character $\tau$ of $K/H$ on one of the letters, and to $0$ elsewhere. The contributions to the component where $\gamma_i$ is replaced by $\gamma_i\tau$ come from $\gamma$, and from the components where $\gamma_i$ is replaced by $\gamma_i\tau$, and $\gamma_{i'}$ by $\gamma_{i'}\tau^{-1}$, with $C_{i'}=C_i$. This multiplies by $\tau^{\pm1}$ the points on one of the $2$ arcs between $i$ and $i'$, and we have $2$ cases:

-- In type I, the arc has $2$ or $4$ points, and the points $q_0,\ldots,q_5$ are periodic, with period $3$. This periodicity is destroyed by the operation, because the $2$ sets of positions $\{i,i+3\}$ which meet the arc, but are not contained in it, get multiplied by $\tau^{\pm1}$ at one position only.

-- In type II the arc has $3$ points, the points $q_0,\ldots,q_5$ are periodic, with period $2$, and this periodicity is destroyed as well, because the arc contains $2$ of the $3$ positions having one parity, and $1$ of the $3$ positions having the other parity.

But the word is the same, so the new component cannot be of the same type, and it must vanish. Thus $\partial_{g,l}^{R_i}f_\gamma=0$, which reads $\gamma_i(l)=1$, for any $l\in H$. We conclude that all the characters $\gamma_i$, and so all the points $q_i$, are trivial on $H$. Thus $f_\gamma$ is, up to a scalar, one of the functions in Proposition \ref{extra}, with $j=b-1$, and this finishes the proof.
\end{proof}

By Theorem \ref{points}, we can apply this to the $2$ Walsh tori. The chains have quotients of orders $(m,m)$ and $(m/2,2,2,m/2)$, so the differences $c_6(G)-c_6(U)$ are as follows:
$$2(m-1)^2(m-2)\quad,\quad2\left(\frac{m}{2}-1\right)\left(\frac{m}{2}-2\right)$$

In particular the switched quantum group is different from $U$ as soon as $m\geq8$. Here are the first values, by using the formula in Theorem \ref{moments} for the numbers $c_6(U)$:

\begin{center}
\begin{tabular}{|c|c|c|c|c|c|c|}
\hline
&\multicolumn{3}{c|}{ordinary}&\multicolumn{3}{c|}{switched}\\
\hline
$N$&$c_6(U)$&$c_6(G)$&difference&$c_6(U)$&$c_6(G)$&difference\\
\hline
16&48838&48874&36&11843&11843&0\\
\hline
64&2654646&2655234&588&264087&264099&12\\
\hline
256&108971926&108978226&6300&6389663&6389747&84\\
\hline
\end{tabular}
\end{center}

The program \texttt{chains.py} computes the difference between $D_k$ and the condition in Proposition \ref{words} (2) for small chains with $2$ quotients, for $k\leq6$, by enumerating the closed paths. Also, the program \texttt{triples.py} computes $c_3=58$ and $c_3=31$ for the $2$ Walsh tori at $N=16$, directly from the matrices.

Summarizing, at the level of the moments $c_2,c_3,c_4,c_5$ the quantum group $G$ cannot be distinguished from the iterated free wreath product $U$, and only sees the numbers $r_1,\ldots,r_b$, up to permutations. We will see in the next section that the quantum group itself remembers much more.

\section{Classification, coamenability}

We discuss now the first part of Theorem C, and then the coamenability question, with the proof of Theorem A. We denote by $G_{\mathcal K}$ and $U_{\mathcal K}$ the quantum groups $G\subset U$ associated to a chain $\mathcal K$, given by $0=K_0<K_1<\ldots<K_b=X$. Let us start with an example. For the group $\mathbb Z_4$ with the subgroup $K_1=\{0,2\}$, we can write the elements as $x=2a+b$, and the characters as $\lambda=c+2d$, with $a,b,c,d\in\{0,1\}$, and the Fourier matrix is given by:
$$i^{x\lambda}=(-1)^{ac}(-1)^{bd}i^{bc}$$

Here $b$ gives the coset of $x$, and $c$ gives the restriction of $\lambda$ to $K_1$, so the factor $i^{bc}$ can be absorbed into the parameters $z_{bc}$. Thus, up to a relabeling of the rows and columns, the full family is the same as the one for $\mathbb Z_2^2$, with its first factor as subgroup. In general, we have:

\begin{proposition}\label{split}
Up to permutations of the rows and columns, the full family associated to a chain with quotients $A_1,\ldots,A_b$ is the same as the full family associated to the group $A_1\times\ldots\times A_b$, with the chain formed by the subgroups $A_1\times\ldots\times A_j$.
\end{proposition}

\begin{proof}
Choose a representative $s_j(a)\in K_j$ for each element $a\in A_j$, and an extension $t_j(\rho)\in\widehat X$ of each character $\rho\in\widehat A_j$, regarded as a character of $K_j$. Then the elements of $X$ can be uniquely written as $x=\sum_js_j(a_j)$ with $a_j\in A_j$, and the elements of $\widehat X$ can be uniquely written as $\lambda=\prod_jt_j(\rho_j)$, with $\rho_j\in\widehat A_j$, and since $t_i(\rho_i)$ is trivial on $K_{i-1}$, we have:
$$\lambda(x)=\prod_j\rho_j(a_j)\cdot\prod_{i<j}t_i(\rho_i)(s_j(a_j))$$

The coset $x+K_i$ is given by $a_{i+1},\ldots,a_b$, and the restriction $\lambda|K_i$ is given by $\rho_1,\ldots,\rho_i$. Thus the factors with $i<j$ can be absorbed into the parameters of the $i$-th layer, and we obtain the family associated to $A_1\times\ldots\times A_b$.
\end{proof}

Thus $G_{\mathcal K}$ depends only on the groups $A_1,\ldots,A_b$, in this order, and so does $U_{\mathcal K}$, because in the above coordinates the color of a pair of distinct points is given by the last coordinate where they differ, and by the difference there. Our purpose now will be to show that, conversely, the quantum groups determine the quotients. We first discuss the case where the points are fixed:

\begin{proposition}\label{inclusions}
Given $2$ chains $\mathcal K,\mathcal L$ of subgroups of $X$, we have $G_{\mathcal K}\subset G_{\mathcal L}$ precisely when $\mathcal K\subset\mathcal L$. Also, if $\mathcal K\cup\mathcal L$ is a chain, then $\langle G_{\mathcal K},G_{\mathcal L}\rangle=G_{\mathcal K\cup\mathcal L}$.
\end{proposition}

\begin{proof}
If $\mathcal K\subset\mathcal L$, the full family of $\mathcal K$ is contained in the one of $\mathcal L$, and so $G_{\mathcal K}\subset G_{\mathcal L}$. Conversely, assume that $G_{\mathcal K}\subset G_{\mathcal L}$. Then the fixed points of $G_{\mathcal L}$ at $k=2$, which by Theorem \ref{six} are the functions of the color for $\mathcal L$, are functions of the color for $\mathcal K$. Assume that some $K\in\mathcal K$ is not in $\mathcal L$, let $L$ be the biggest element of $\mathcal L$ contained in $K$, and let $L'$ be the next element of $\mathcal L$. Choose $c\in K-L$ and $x\in L'-K$. Then $x$ and $x+c$ are the same modulo $K$, and are not in $K$, so the pairs $(x,0)$ and $(x+c,0)$ have the same color for $\mathcal K$. But they have different colors for $\mathcal L$, because $c\notin L$, contradiction.

For the second assertion, by Proposition \ref{tannaka} the fixed points of the quantum group on the left are the common fixed points of $G_{\mathcal K},G_{\mathcal L}$. By Theorem \ref{layers} these are the functions which are invariant under the joint translations, and which satisfy the equations $\partial_{g,l}f=0$ for all the subgroups in $\mathcal K\cup\mathcal L$, and we are done.
\end{proof}

In order to deal with the abstract quantum groups, we use their classical versions. Recall that the classical version of $G\subset S_N^+$ is the group $G_{class}=G\cap S_N$, whose elements are the characters of $C(G)$. This group depends only on $G$, as abstract quantum group, and it consists of the permutations fixing all the functions in the spaces $Fix(u^{\otimes k})$. In our case, consider the following group of permutations of $A_1\times\ldots\times A_b$, where $f_j$ are arbitrary functions with values in $A_j$:
$$W(A_1,\ldots,A_b)=\left\{(x_j)\to(x_j+f_j(x_{j+1},\ldots,x_b))\right\}$$

In other words, this is the iterated wreath product of $A_1,\ldots,A_b$. For instance at $b=2$ the permutations are $(x,y)\to(x+f(y),y+c)$. By representing the pairs $(x,y)$ as a rectangular array, with $x$ being the position on the row $y$, we translate each row independently, and then we translate the set of rows. Here is an example, with $A_1=\mathbb Z_3$, $A_2=\mathbb Z_2$, where $f(0)=1,f(1)=2$ and $c=1$:

\begin{center}
\begin{tikzpicture}[scale=0.75]
\foreach \i in {0,1,2}{
\draw[fill=linkred!30] (\i,1) rectangle (\i+1,2);\node at (\i+0.5,1.5) {$\i$};
\pgfmathtruncatemacro{\k}{\i+3}
\draw[fill=citeblue!20] (\i,0) rectangle (\i+1,1);\node at (\i+0.5,0.5) {$\k$};}
\node at (4,1) {$\to$};
\foreach \i/\k in {0/4,1/5,2/3}{\draw[fill=citeblue!20] (5+\i,1) rectangle (6+\i,2);\node at (5.5+\i,1.5) {$\k$};}
\foreach \i/\k in {0/2,1/0,2/1}{\draw[fill=linkred!30] (5+\i,0) rectangle (6+\i,1);\node at (5.5+\i,0.5) {$\k$};}
\end{tikzpicture}
\end{center}

We have the following result:

\begin{proposition}\label{classical}
Any quantum group $G_{\mathcal K}\subset Q\subset U_{\mathcal K}$ has as classical version the group $W(A_1,\ldots,A_b)$, whose order is $\prod_j|A_j|^{[X:K_j]}$.
\end{proposition}

\begin{proof}
We use the coordinates from Proposition \ref{split}, and its proof.

(1) The classical version of $U_{\mathcal K}$ consists of the permutations preserving the colors. Since the color of a pair of points is given by the last coordinate where they differ, and by the difference there, any element of $W(A_1,\ldots,A_b)$ preserves the colors. Conversely, a permutation $\sigma$ preserving the colors preserves the relation $x_{j+1}=y_{j+1},\ldots,x_b=y_b$, for any $j$, and then the difference $x_j-y_j$, for the points satisfying this relation. Thus, on the $j$-th coordinate, $\sigma$ acts as a translation by an element depending on $x_{j+1},\ldots,x_b$, as claimed. The formula for the order is clear, because $f_j$ is a function on a set having $[X:K_j]$ elements.

(2) It remains to show that $W(A_1,\ldots,A_b)$ fixes the functions $f\in D_k$. This group is generated by the permutations $\sigma$ which translate a given coset $C$ of some subgroup $K_j$ by an element of $K_j$, and which leave fixed the other points. For $K_j=X$ this is the invariance under the joint translations. For $j<b$, by Proposition \ref{words}, the points $p_i$ associated to a Fourier term of $f$ satisfy $\{p_{i-1}|C_i=C\}=\{p_i|C_i=C\}$. By multiplying, we obtain:
$$\prod_{C_i=C}\alpha_i=\prod_{C_i=C}p_{i-1}p_i^{-1}=1$$

But this shows that the Fourier term is invariant when translating by the same element of $K_j$ all the variables which belong to $C$, and so that $f$ is fixed by $\sigma$, as desired.
\end{proof}

As an example, the lists $(\mathbb Z_2,\mathbb Z_3)$ and $(\mathbb Z_3,\mathbb Z_2)$ have the same moments $c_k(U)$, by Theorem \ref{moments}, and by the way the same moments $c_k(G)$ up to $k=6$, but the classical versions have orders $2^3\cdot3=24$ and $3^2\cdot2=18$, so the quantum groups are different. In general, we use the following result:

\begin{proposition}\label{groups}
Let $W=W(A_1,\ldots,A_b)$, with $A_1,\ldots,A_b$ being nontrivial finite abelian groups. For any abelian normal subgroup $M\subset W$ having maximal order we have
$$Z(W)\simeq A_1\quad,\quad W/M\simeq W(A_2,\ldots,A_b)$$
and so the abstract group $W$ determines the groups $A_1,\ldots,A_b$, in this order.
\end{proposition}

\begin{proof}
Set $A=A_1$, $Y=A_2\times\ldots\times A_b$ and $W'=W(A_2,\ldots,A_b)$, so that $W=A^Y\rtimes W'$, with $A^Y$ being the group of functions $Y\to A$, acting by translations on the first coordinate.

(1) A central element of $W$ commutes with the elements of $A^Y$, so it acts trivially on $Y$. Thus it is an element of $A^Y$, which must be invariant under $W'$. Since $W'$ acts transitively on $Y$, this element is a constant function, and we obtain $Z(W)\simeq A$.

(2) Let $P\subset W'$ be the image of $M$, and let $O_1,\ldots,O_n$ be its orbits on $Y$. Since $M$ is abelian, the functions in $M\cap A^Y$ are constant on these orbits, and the image of $P$ in the permutations of $O_i$, which is a transitive abelian group, has order $|O_i|$. On the other hand $A^Y$ itself is abelian and normal, so by maximality of $|M|$ we have:
$$|A|^{|Y|}\leq|M|=|M\cap A^Y|\cdot|P|\leq\prod_i|A|\cdot|O_i|\leq\prod_i|A|^{|O_i|}=|A|^{|Y|}$$

Here we have used $n\leq|A|^{n-1}$, with equality when $n=1$ or $n=|A|=2$. Thus all these inequalities are equalities. If $P$ is trivial then $M=A^Y$, and we are done.

(3) Assume now that $P$ is not trivial. Since $P$ is normal in $W'$, which is transitive, the orbits have the same number of elements, so we have $|A|=2$, and $|O_i|=2$ for any $i$. Also, by the equality case, $P$ contains the transposition of each $O_i$. But $W'$ permutes the fibers of $Y\to A_3\times\ldots\times A_b$, and a transposition cannot move such a fiber, because this would move at least $4$ points. Thus $O_i$ is contained in a fiber, and since $W'$ acts by translations on the fibers which are preserved, all the points of the fiber are moved by the transposition. We conclude that $|A_2|=2$, and that the orbits $O_i$ are the fibers.

(4) With $Z=A_3\times\ldots\times A_b$ and $W''=W(A_3,\ldots,A_b)$ we have therefore $W=(\mathbb Z_2^2\rtimes\mathbb Z_2)^Z\rtimes W''$, and $M$ is a subgroup of order $4^{|Z|}$ of the first factor. The components of $M$ in the copies of the nonabelian group $\mathbb Z_2^2\rtimes\mathbb Z_2$ are abelian, so they have order at most $4$. Thus $M$ is the product of its components, which have index $2$, and so $W/M\simeq\mathbb Z_2^Z\rtimes W''=W'$, as desired.
\end{proof}

By combining the above results we obtain the first part of Theorem C, as follows:

\begin{theorem}\label{classify}
For chains $\mathcal K,\mathcal L$, on possibly different finite abelian groups, with successive quotients $A_1,\ldots,A_b$ and $B_1,\ldots,B_d$, the following are equivalent:
\begin{enumerate}
\item $G_{\mathcal K}\simeq G_{\mathcal L}$, as abstract quantum groups.

\item $U_{\mathcal K}\simeq U_{\mathcal L}$, as abstract quantum groups.

\item $b=d$, and $A_j\simeq B_j$ for any $j$.
\end{enumerate}
In this case the actions are the same, up to a relabeling of the points. Also, the row and column quantum groups of the full family of $\mathcal K$ are isomorphic precisely when $A_j\simeq A_{b+1-j}$ for any $j$.
\end{theorem}

\begin{proof}
Assuming (1) or (2), the classical versions are isomorphic, and by Proposition \ref{classical} and Proposition \ref{groups} we obtain (3). Conversely, assuming (3), we obtain (1) and (2), and the fact that the actions are the same, from Proposition \ref{split}. Finally, the transpose of the full family is the full family associated to the chain of the subgroups $K_j^\perp$, whose quotients are $\widehat A_b,\ldots,\widehat A_1$, and since $\widehat A_j\simeq A_j$, this gives the last assertion.
\end{proof}

For the $2$ Walsh tori, with quotients of orders $(m,m)$ and $(m/2,2,2,m/2)$, the classical versions have orders $m^{m+1}$ and $(m/2)^{2m+1}2^{3m/2}$, and centers of orders $m$ and $m/2$. Thus their quantum groups are not isomorphic, as abstract quantum groups. At $m=4$ these orders are $1024$ and $32768$. The program \texttt{classical.py} verifies the formulae for the orders and the centers, on small examples.

It remains to compare the quantum groups $G_{\mathcal K}$ and $U_{\mathcal L}$, which can have the same classical version. For this purpose, we need the following general fact:

\begin{proposition}\label{hopfian}
Let $G$ be the quantum group of a family of Hadamard matrices, or the quantum group $U$ of a chain. If a closed quantum subgroup $Q\subset G$ is isomorphic to $G$, as abstract quantum group, then $Q=G$.
\end{proposition}

\begin{proof}
Let $\mathcal A=\mathcal O(G)$. By composing the quotient map $\mathcal O(G)\to\mathcal O(Q)$ with an isomorphism $\mathcal O(Q)\simeq\mathcal O(G)$ we obtain a surjective morphism of $*$-algebras $\varphi:\mathcal A\to\mathcal A$, and we must prove that $\varphi$ is injective.

(1) We first show that the finite dimensional $*$-representations of $\mathcal A$ separate its points, a property called residual finite dimensionality, see \cite{chir}. In the Hadamard matrix case, consider the representations given by the matrices in the family, and the counit, and complete this set by adding the tensor products $(\pi\otimes\pi')\Delta$, and the representations $(\pi S)^t$. The common kernel of all these representations is a Hopf $*$-ideal, so by definition of $G$ as a Hopf image \cite{hopf}, this kernel is $0$. For the quantum group $U$ we know from Proposition \ref{wreath} that $C(U_b)$ is a direct sum of free products of copies of $C(U_{b-1})$, and by the theorem of Exel and Loring \cite{exel}, our property is stable under free products, so we can use a recurrence on $b$.

(2) Assume now that $\varphi(a)=0$ with $a\neq0$, and choose a representation $\pi:\mathcal A\to M_n(\mathbb C)$ with $\pi(a)\neq0$. Consider the set $V_j$ of the $*$-representations $\mathcal A\to M_n(\mathbb C)$ which vanish on $\ker(\varphi^j)$. Since $\mathcal A$ is finitely generated, these sets are real algebraic varieties, and they decrease with $j$, so we have $V_j=V_{j+1}$ for some $j$. By surjectivity we can write $a=\varphi^j(a')$. Then $\pi\varphi^j\in V_j$, and $a'\in\ker(\varphi^{j+1})$, but $\pi\varphi^j(a')=\pi(a)\neq0$, so $\pi\varphi^j\notin V_{j+1}$, contradiction.
\end{proof}

By using the above result, we obtain:

\begin{theorem}
For chains $\mathcal K,\mathcal L$ with successive quotients $A_1,\ldots,A_b$ and $B_1,\ldots,B_d$, we have $G_{\mathcal K}\simeq U_{\mathcal L}$, as abstract quantum groups, precisely when $b=d$ and $A_j\simeq B_j$ for any $j$, and when either $b=1$, or all these groups have order $2$.
\end{theorem}

\begin{proof}
Assuming $G_{\mathcal K}\simeq U_{\mathcal L}$, the classical versions are isomorphic, and so $b=d$ and $A_j\simeq B_j$ for any $j$. Thus $U_{\mathcal L}\simeq U_{\mathcal K}$, and by Proposition \ref{hopfian} the inclusion $G_{\mathcal K}\subset U_{\mathcal K}$ must be an equality, so Theorem \ref{six} gives the result. The converse is clear, again from Theorem \ref{six}.
\end{proof}

As an illustration, the switched Walsh torus at $m=4$ produces an iterated free wreath product, and at $m=8$, where the quotients have orders $(4,2,2,4)$, this is no longer the case, even when allowing arbitrary isomorphisms of quantum groups.

Let us discuss now the coamenability of the quantum group $G$ of the full family associated to a chain of depth $b$, in a group of order $N$. We know from Proposition \ref{kesten} that the question is that of deciding whether the number $\rho=\lim_{k\to\infty}c_k^{1/k}$ equals $N$ or not. At $b=1$ we have $G=X$, which is a finite group, and so $\rho=N$. At $b=2$ we have the following result, going back to \cite{bbfour,blowup}:

\begin{proposition}\label{twosteps}
For a chain of depth $b\leq2$ we have $\rho=N$, and so $G$ is coamenable.
\end{proposition}

\begin{proof}
Assume $b=2$, and let $K=K_1$, so that $N=|\widehat K|\cdot|X/K|$. According to Proposition \ref{words}, the number $c_k=\dim D_k$ counts the pairs formed by a closed path $1=p_0,p_1,\ldots,p_k=1$ in $\widehat K$, and by a word $C_1\ldots C_k$ with letters in $X/K$, up to translations by $X/K$, such that
$$\sum_{i=1}^k[C_i]\otimes([p_{i-1}]-[p_i])=0$$
as a formal sum. We can produce such pairs as follows. Consider the $N^l$ sequences $(C_1,p_1,\ldots,C_l,p_l)$, starting from $p_0=1$. The corresponding formal sum has $N$ coefficients, belonging to $\{-l,\ldots,l\}$, so it can take at most $(2l+1)^N$ values. Also, this formal sum determines the endpoint $p_l$. Now if $2$ sequences have the same formal sum, by following the first one, and then the second one backwards, we obtain a closed path of length $k=2l$, whose formal sum is $0$. Thus, by using the Cauchy-Schwarz inequality, we obtain
$$c_{2l}\geq\frac{1}{|X/K|}\cdot\frac{N^{2l}}{(2l+1)^N}$$
and by taking the $2l$-th root, with $l\to\infty$, we obtain $\rho\geq N$, as desired.
\end{proof}

Observe the difference with the quantum group $U$, which by Proposition \ref{endpoint} is not coamenable at $b=2$, unless $r_1=r_2=2$. In order to discuss the case $b\geq3$, we use a comparison with smaller groups. By Proposition \ref{split} we can assume that we have $X=A_1\times\ldots\times A_b$, with $K_j=A_1\times\ldots\times A_j$. We have:

\begin{proposition}\label{restrict}
Let $G$ be the quantum group of the chain with quotients $A_1,\ldots,A_b$.
\begin{enumerate}
\item If $G'$ is the quantum group of the chain obtained by removing some of the subgroups $K_j$, then $c_k(G)\leq c_k(G')$ for any $k$, and so $\rho(G)\leq\rho(G')$.

\item Let $B_j\subset A_j$ be subgroups, set $B=B_1\times\ldots\times B_b$, and let $G'$ be the quantum group of the chain in $B$ formed by the subgroups $B_1\times\ldots\times B_j$, without repetitions. Then
$$c_k(G)\leq[X:B]^{k-1}c_k(G')\quad,\quad\frac{\rho(G)}{|X|}\leq\frac{\rho(G')}{|B|}$$
for any $k\in\mathbb N$.
\end{enumerate}
\end{proposition}

\begin{proof}
Here (1) is clear, because when removing subgroups we have fewer equations for the spaces $D_k$. For (2), choose for each $j$ a system of representatives $T_j\subset A_j$ for the quotient $A_j/B_j$, containing $0$, and let $T=T_1\times\ldots\times T_b$. For $f\in D_k$ and $t\in T^k$ consider the function $f_t:B^k\to\mathbb C$ given by
$$f_t(y)=f(t_1+y_1,\ldots,t_k+y_k)$$

We claim that this function belongs to the space $D_k$ for $B$. Indeed, it is invariant under the joint translations by $B$. Also, let $l\in B_1\times\ldots\times B_j$, and let $g$ be a function on $B$ which depends only on the coordinates $j+1,\ldots,b$. We extend $g$ to $X$, by $g(t+y)=g(y)$ for $t\in T$, $y\in B$. This extension depends only on the coordinates $j+1,\ldots,b$ too, and the equation $\partial_{g,l}f=0$, evaluated at the points $t_i+y_i$, gives $\partial_{g,l}f_t=0$, as claimed.

Now by using the joint translations by $X$, the function $f$ is determined by the functions $f_t$ with $t_1=0$. There are $[X:B]^{k-1}$ such functions, and this gives the estimate for $c_k(G)$. By taking the $k$-th root, with $k\to\infty$, we obtain the second estimate.
\end{proof}

By using subgroups of order $2$, we obtain a first result in the case $b\geq3$:

\begin{theorem}\label{even}
Assume that $s\geq3$ of the groups $A_1,\ldots,A_b$ have even order. Then
$$\frac{\rho}{N}\leq\frac{s^s}{2^s(s-1)^{s-1}}\leq\frac{27}{32}$$
and so $G$ is not coamenable. This holds for the column quantum group as well.
\end{theorem}

\begin{proof}
We use Proposition \ref{restrict} (2), with $B_j$ being a subgroup of order $2$, when $|A_j|$ is even, for $s$ indices $j$, and with $B_j=0$ otherwise. We obtain a binary chain of depth $s$, in the group $B$ of order $2^s$, and by Theorem \ref{binary} and Proposition \ref{endpoint} we have $\rho(G')=s^s/(s-1)^{s-1}$. This gives the first estimate, and the second one comes from the fact that these numbers decrease with $s$, the value at $s=3$ being $27/32$. Finally, the column quantum group corresponds to a chain with quotients $\widehat A_b,\ldots,\widehat A_1$, so the same estimate holds.
\end{proof}

In particular, for the $2$-groups, the quantum group $G$ is coamenable precisely when $b\leq2$. We can apply this to the Walsh tori, and we obtain:

\begin{theorem}\label{switchgap}
For the Walsh tori of order $N=m^2$, with $m=2^r\geq4$, the row and column quantum groups are coamenable in the ordinary case, and are not coamenable in the switched case, where
$$\rho\leq\frac{16}{27}\,m^2$$
with equality at $m=4$. Moreover, for any $\varepsilon>0$ there are symmetric Hadamard matrices $H,H'=RHR^t$, with $R\in O_N$, such that $||H-H'||<\varepsilon$, having the same row and column quantum groups as the $2$ tori.
\end{theorem}

\begin{proof}
By Theorem \ref{points} our quantum groups are those of the chains with quotients of orders $(m,m)$ and $(m/2,2,2,m/2)$. Thus the first assertion follows from Proposition \ref{twosteps}, and from Theorem \ref{even} with $s=4$, where the bound is $4^4/(2^4\cdot3^3)=16/27$. At $m=4$ the second chain is binary, and we have equality.

For the second assertion, let $z\in\mathbb T$ be a transcendental number, and consider the matrices $H=H_z$ and $H'=H'_z$ having as parameters $z_{00}=z^3$, $z_{0s}=z_{s0}=z$ and $z_{ij}=1$ otherwise. By Theorem \ref{points} these matrices have the same quantum groups as the $2$ tori, and by Theorem \ref{commute} we have
$$H'=RHR^t\quad,\quad||H-H'||=\frac{m|z-1|}{\sqrt2}$$
which converges to $0$ when $z\to1$, as desired.
\end{proof}

This proves Theorem A. In this construction the matrices $H,H'$ have the same eigenvalues, with the same multiplicities, but the laws of the main characters of their quantum groups are quite different. Here is a picture of the interval $[0,16]$ where these laws live, at $m=4$, with the interval where only the first one can have mass being in red:

\begin{center}
\begin{tikzpicture}[scale=0.72]
\draw[thick] (0,0)--(16,0);
\draw[line width=3pt,linkred] (9.48,0)--(16,0);
\draw[line width=3pt,citeblue!60] (0,0)--(9.48,0);
\foreach \x/\t in {0/0,4/4,8/8,12/12}{\draw[thick] (\x,-0.15)--(\x,0.15);\node at (\x,-0.55) {$\t$};}
\draw[very thick,citeblue] (9.48,-0.3)--(9.48,0.3);
\draw[very thick,linkred] (16,-0.3)--(16,0.3);
\node at (9.48,0.75) {$\rho'=256/27$};
\node at (15.6,0.75) {$\rho=16$};
\node at (16,-0.55) {$16$};
\end{tikzpicture}
\end{center}

We do not know the exact value of $\rho$ for the switched torus, when $m\geq8$. More generally, we have the following question, regarding the families of commuting Hadamard matrices having maximal dimension, whose supports at $N=16$ are classified in \cite{comm6}, with $13$ cases:

\begin{question}
What are the possible values of $c_2$ and $\rho$, for the commuting affine families of Hadamard matrices of order $m^2$, having maximal dimension $m(m+1)/2$? Which of the $13$ cases at $m=4$ contain families whose quantum group is coamenable?
\end{question}

The point here is that the supports specify the positions of the parameters, but leave some freedom for the constants which multiply them, and the profile graph can depend on these constants. In what follows we go back to the chains of subgroups, and we discuss the case $b\geq3$, with quotients of arbitrary orders.

\section{The hidden free product}

We prove here that for the chains of depth $b\geq3$ the quantum group $G$ is not coamenable, by finding inside $G$ the dual of a free product of infinite groups. This free product, and the resulting non-coamenability, come from a report of Anthropic Claude on a preliminary version of this paper. We consider a chain with $3$ quotients $A,B,C$, whose orders are denoted as follows:
$$X=A\times B\times C\quad,\quad|A|=a\ ,\ |B|=p\ ,\ |C|=d\quad,\quad N=apd$$

Thus the subgroups are $0<A<A\times B<X$. We first write down the equations of $D_k$ in this case. We write the points of $X^k$ as $(x,y,z)$, with $x\in A^k$, $y\in B^k$, $z\in C^k$, and we use Fourier analysis over $A$, as in Section 4. Given $f\in D_k$, for any $z\in C^k$ and any closed path $\alpha_0,\alpha_1,\ldots,\alpha_k\in\widehat A$, with $\alpha_0=\alpha_k=1$, we have a function $F:B^k\to\mathbb C$, the decomposition being as follows:
$$f(x,y,z)=\sum_\alpha F_{\alpha,z}(y)\prod_{i=1}^k(\alpha_{i-1}\alpha_i^{-1})(x_i)$$

By using the joint translations by $C$ we can assume $z_1=0$. For $h\in B$ we denote as usual by $y^{i,h}$ the sequence obtained from $y$ by adding $h$ to the components $y_{i+1},\ldots,y_k$. We have:

\begin{proposition}\label{equations}
For a chain with $3$ quotients $A,B,C$, the space $D_k$ is the direct sum, over the $(ad)^{k-1}$ choices of $\alpha,z$, of the spaces of functions $F:B^k\to\mathbb C$ which are invariant under the joint translations, and which satisfy the following equations, for any $c\in C$, any $y\in B^k$, and any $h\in B$,
$$F(y)\sum_{z_i=c}[y_i]\otimes([\alpha_{i-1}]-[\alpha_i])=0$$
and
$$\sum_i(\delta_{z_{i+1},c}-\delta_{z_i,c})F(y^{i,h})[\alpha_i]=0$$
with the indices $i$ being taken cyclically, and with the sums being formal sums.
\end{proposition}

\begin{proof}
For the subgroup $A$, whose cosets are indexed by the pairs $(y,z)$, this is Proposition \ref{words} (1), which gives the first equation. For the subgroup $A\times B$, let us translate the last $k-i$ variables by an element $(l,h)$ of this subgroup. This multiplies the Fourier term by $\alpha_i(l)$, and replaces $F(y)$ by $F(y^{i,h})$. Thus the equation $\partial_{g,(l,h)}f=0$, with $g$ being the characteristic function of the coset indexed by $c\in C$, reads:
$$\sum_{z_i=c}\left[\alpha_{i-1}(l)F(y^{i-1,h})-\alpha_i(l)F(y^{i,h})\right]=0$$

By linear independence of the characters of $A$ we can replace here $\alpha_i(l)$ by $[\alpha_i]$, and by grouping the terms having the same index $i$ we obtain the second equation. Observe that the terms $i=0$ and $i=k$ coincide, because $F$ is invariant under the joint translations.
\end{proof}

At $p=2$ these equations are solved by the program \texttt{spectrum.py}, by exact elimination. For instance for $(a,p,d)=(3,2,3)$ the first moments are $1,6,44,356,3056$. We will see now that the first equation has a group-theoretical meaning. Consider the group of pairs $(v,\sigma)$, with $v$ belonging to the free abelian group $\mathbb Z[B\times\widehat A]$, and with $\sigma\in\widehat A$, having the following multiplication, with $\widehat A$ acting by translations on the second factor:
$$(v,\sigma)(w,\tau)=(v+\sigma^{-1}w,\sigma\tau)$$

\begin{definition}
We denote by $\Lambda$ the group generated by the elements
$$g^y_\sigma=\left([y]\otimes([1]-[\sigma^{-1}]),\sigma\right)$$
with $y\in B$ and $\sigma\in\widehat A$. We denote by $\Theta$ the free product of $d$ copies of $\Lambda$, indexed by the elements $z\in C$, with the generators being denoted $g^{yz}_\sigma$.
\end{definition}

For any $y\in B$ we have $g^y_\sigma g^y_\tau=g^y_{\sigma\tau}$, so we have a copy of $\widehat A$ inside $\Lambda$. In general, given a closed path $\alpha$ as above, with steps $\sigma_i=\alpha_{i-1}\alpha_i^{-1}$, we have the following formula, which is obtained by multiplying the elements one by one:
$$g^{y_1}_{\sigma_1}\ldots g^{y_k}_{\sigma_k}=\left(\sum_i[y_i]\otimes([\alpha_{i-1}]-[\alpha_i]),1\right)$$

Thus, when $C$ is trivial, the first equation in Proposition \ref{equations} states that we can have $F(y)\neq0$ only when this word is trivial. In general, the first equation states that for any $c\in C$ the letters with $z_i=c$ must compensate each other, without looking at their order, and this is weaker than the triviality of the word in the free product. As an example, for $(a,p,d)=(2,3,2)$, consider the word having all the elements $\sigma_i$ nontrivial, and:
$$z=(0,0,1,1,0,0,1,1)\quad,\quad y=(0,1,0,1,1,0,1,0)$$

With $v_0,v_1$ being the products $g^{0z}_\sigma g^{1z}_\sigma$ for $z=0,1$, this word is $v_0v_1v_0^{-1}v_1^{-1}$. This is nontrivial in $\Theta$, being a commutator between $2$ copies of $\Lambda$, but the first equation is satisfied. Our main result here shows that the second equation takes care of this problem:

\begin{theorem}\label{free}
Assume that $p=|B|$ is a prime number, and let $F$ be a solution of the equations in Proposition \ref{equations}. If $F(y)\neq0$ then we have
$$g^{y_1z_1}_{\sigma_1}\ldots g^{y_kz_k}_{\sigma_k}=1$$
inside the free product $\Theta$, where $\sigma_i=\alpha_{i-1}\alpha_i^{-1}$. In other words, we have $\widehat\Theta\subset G$.
\end{theorem}

\begin{proof}
Let us first explain the last assertion. Consider the following elements of $C^*(\Theta)$, all the other entries of $u$ being by definition $0$:
$$u_{(x,y,z),(x+l,y,z)}=\frac{1}{a}\sum_{\sigma\in\widehat A}\overline{\sigma(l)}g^{yz}_\sigma$$

These elements generate $C^*(\Theta)$, and as in the proof of Proposition \ref{words}, they form a magic unitary, whose action multiplies the Fourier terms of $f$ by the words in the statement. Thus, the first assertion shows that the functions in $D_k$ are fixed by $\widehat\Theta$, and Proposition \ref{tannaka} gives $\widehat\Theta\subset G$.

In order to prove the first assertion, we fix a solution $F$, and a point $y$. We will group the letters into runs, on which $z$ is constant. We consider more generally the following data:

-- A cyclic sequence of $n$ runs, the $i$-th one having a letter $c_i\in C$, going from the point $\beta_{i-1}\in\widehat A$ to the point $\beta_i\in\widehat A$, with $\beta_0=\beta_n$, and having a vector $v_i\in\mathbb Z[B\times\widehat A]$ such that the pair $(\beta_{i-1}^{-1}v_i,\beta_{i-1}\beta_i^{-1})$ belongs to $\Lambda$. By looking at the generators of $\Lambda$, this implies $\sum_{y\in B}v_i(y,\cdot)=[\beta_{i-1}]-[\beta_i]$.

-- A function $\varphi:B^n\to\mathbb C$, invariant under the joint translations, satisfying the following $2$ equations for any $c\in C$, $h\in B$, with $\tau_h$ being the translation by $h$ on the factor $B$, and with $\varepsilon_c(i)=\delta_{c_{i+1},c}-\delta_{c_i,c}$:
$$\varphi(s)\sum_{c_i=c}\tau_{s_i}v_i=0$$
and
$$\sum_i\varepsilon_c(i)\varphi(s^{i,h})[\beta_i]=0$$

Associated to $s\in B^n$ is the product $w(s)$ of the elements of the free product given by the runs, which are the pairs $(\beta_{i-1}^{-1}\tau_{s_i}v_i,\beta_{i-1}\beta_i^{-1})$, in the copy of $\Lambda$ indexed by $c_i$. When taking $n=k$, with $c_i=z_i$, $\beta_i=\alpha_i$, $v_i=[0]\otimes([\alpha_{i-1}]-[\alpha_i])$ and $\varphi=F$, the equations are those in Proposition \ref{equations}, and $w(y)$ is the word in the statement. We will prove that $\varphi(s)\neq0$ implies $w(s)=1$, by recurrence on the number $m$ of indices $i$ satisfying $v_i\neq0$, called active runs.

(1) If $v_i=0$ then $\beta_{i-1}=\beta_i$, the $i$-th run contributes with $1$ to the product $w(s)$, and the variable $s_i$ does not appear in the first equation. Since the translations of this variable commute with the second equation, we can decompose $\varphi$ according to the characters of $B$, with respect to $s_i$. Thus, we can assume that $\varphi$ has a fixed character, with respect to each inactive variable. If $m=0$ we have $w(s)=1$, and if $m=1$ then the first equation gives $\varphi=0$, so we can assume $m\geq2$.

(2) The Fourier terms of $\varphi$ are given by sequences $\gamma=(\gamma_1,\ldots,\gamma_n)$ of characters of $B$, with $\gamma_1\ldots\gamma_n=1$, and we set $q_i=(\gamma_1\ldots\gamma_i)^{-1}$. The translation $s\to s^{i,h}$ multiplies such a term by $q_i(h)$. By the second equation, for any Fourier term with nonzero coefficient, and any $c\in C$, we have:
$$\sum_i\varepsilon_c(i)q_i(h)[\beta_i]=0\quad,\quad\forall h\in B$$

(3) The boundaries $i$ which are between $2$ consecutive active runs form a segment. There are $m$ segments. On each of them $\beta_i$ is constant, and we have $q_i=q\rho_i$, where $q$ is the value at the first boundary, and where the characters $\rho_i$ come from the inactive runs, and so are the same for all the Fourier terms. We associate to each segment the following elements:
$$E_c=\sum_{i\in{\rm segment}}\varepsilon_c(i)[\rho_i]\in\mathbb Z[\widehat B]$$

The sum of the coefficients of $E_c$ telescopes, and equals $\delta_{c'',c}-\delta_{c',c}$, where $c',c''$ are the letters of the $2$ active runs at the ends of the segment. In particular this sum is $0$ or $\pm1$.

(4) Assume first that for some segment we have $E_c=0$ for any $c$. Then the $2$ active runs at the ends have the same letter, by the above. Also, this segment does not contribute to the second equation. Let us fix the differences between the variables $s_i$ of these $2$ runs, and of the inactive runs in between, and glue all these runs into a single one, having as vector the sum of the corresponding vectors $\tau_{s_i}v_i$, up to a translation, which corresponds to the product in $\Lambda$. The restriction of $\varphi$ satisfies the $2$ equations, for this new sequence of runs, and the product $w(s)$ is the same, up to conjugation, because the $2$ active runs are in the same copy, and the other ones contribute with $1$. Since the number of active runs has decreased, we are done by recurrence.

(5) Assume now that for each segment there is an index $c$ with $E_c\neq0$. We will prove that in this case we have $\varphi=0$. Fix $h\neq0$ in $B$. Since $p$ is prime, the numbers $\rho(h)$ with $\rho\in\widehat B$ are the $p$-th roots of unity, and an integer combination of them can only vanish when all the coefficients are equal, in which case the sum of the coefficients is a multiple of $p$. By (3) we conclude that $E_c\neq0$ implies $E_c(h)\neq0$.

(6) We number the active runs $1,\ldots,m$, and the segments $0,1,\ldots,m-1$, with the $r$-th active run being between the segments $r-1$ and $r$, taken modulo $m$, and with the last boundary of the segment $0$ being $i=0$, where $q_0=1$. Choose numbers $t_c\in\mathbb R$, and associate to each Fourier term of $\varphi$ the following numbers:
$$S_r=\sum_{i\in{\rm segment}\,r}\sum_ct_c\varepsilon_c(i)q_i(h)\quad,\quad r=0,1,\ldots,m-1$$

By (5) we can choose $t_c$ such that these numbers are all nonzero, for all the Fourier terms. The number $S_0$ is the same for all the terms, and by the formula in (2) we have $S_0+\ldots+S_{m-1}=0$. Now choose $\zeta\in\mathbb T$ such that $Re(\zeta S_0)>0$, and such that the numbers $Re(\zeta S_r)$ are all nonzero.

(7) Assume by contradiction $\varphi\neq0$. For any Fourier term there is $1\leq l\leq m-1$ such that $Re(\zeta S_r)>0$ for $r<l$, and $Re(\zeta S_l)<0$, because the sum of these numbers is $0$. We choose a term $\gamma$ with $l$ maximal. Since the numbers $\tau(h)$ with $\tau\in\widehat B$ are all the $p$-th roots of unity, which sum up to $0$, we can choose $\tau$ such that:
$$Re\left(\zeta S_l\overline{\tau(h)}\right)>0$$

In particular, we have $\tau(h)\neq1$. Let us look at the first equation for the letter $c$ of the $l$-th active run, evaluated at $\tau$ on the factor $B$, and at the Fourier term obtained from $\gamma$ by multiplying by $\tau$ the character of this run. With $v_{(r)}$ being the vector of the $r$-th active run, we obtain
$$\sum_r\varphi_{\gamma^{(r)}}\sum_{y\in B}\tau(y)v_{(r)}(y,\cdot)=0$$
with the first sum being over the active runs having the letter $c$, where $\gamma^{(r)}$ is obtained from $\gamma$ by multiplying the character of the $l$-th active run by $\tau$, and the one of the $r$-th active run by $\tau^{-1}$.

(8) For $r>l$, passing to $\gamma^{(r)}$ does not change $S_0,\ldots,S_{l-1}$, and multiplies $S_l,\ldots,S_{r-1}$ by $\overline{\tau(h)}$. Thus $Re(\zeta S_l)$ becomes positive, and by maximality of $l$ we have $\varphi_{\gamma^{(r)}}=0$. For $r<l$ the numbers $S_r,\ldots,S_{l-1}$ get multiplied by $\tau(h)$, so the total sum $S_0+\ldots+S_{m-1}$ becomes $(\tau(h)-1)(S_r+\ldots+S_{l-1})$. This is nonzero, because $Re(\zeta(S_r+\ldots+S_{l-1}))>0$, and so $\varphi_{\gamma^{(r)}}=0$ again.

(9) Thus only the term $r=l$ remains, with $\varphi_\gamma\neq0$, and we obtain $\sum_y\tau(y)v_{(l)}(y,\cdot)=0$. Since $\tau\neq1$, and $p$ is prime, the integers $v_{(l)}(y,\cdot)$ do not depend on $y$, as in (5). Thus the sum $\sum_yv_{(l)}(y,\cdot)$ is a multiple of $p$. But this sum is of the form $[\beta]-[\beta']$, so it must be $0$, and we obtain $v_{(l)}=0$, which contradicts the fact that the run is active. This finishes the proof.
\end{proof}

Here is a picture of the situation in (7) and (8), with the active runs being the points on the circle, and with the segments being the arcs. At left we have the signs of the numbers $Re(\zeta S_r)$ for the chosen term $\gamma$, with $l=3$, and at right we have, in red, the segments which are modified when passing to $\gamma^{(r)}$, for $r=5$. The segment $3$ becomes positive, and this contradicts the maximality of $l$:

\begin{center}
\begin{tikzpicture}[scale=1.05]
\foreach \x in {0,5}{\draw[thick,gray] (\x,0) circle (1.2);}
\draw[very thick,linkred] ({5+1.2*cos(-30)},{1.2*sin(-30)}) arc (-30:-150:1.2);
\foreach \x in {0,5}{\foreach \r in {1,...,6}{
\fill[citeblue] ({\x+1.2*cos(150-60*\r)},{1.2*sin(150-60*\r)}) circle (0.09);
\node at ({\x+1.52*cos(150-60*\r)},{1.52*sin(150-60*\r)}) {\small $\r$};}}
\foreach \r/\t in {0/+,1/+,2/+,3/-,4/+,5/-}{\node at ({0.88*cos(120-60*\r)},{0.88*sin(120-60*\r)}) {$\t$};}
\foreach \r/\t in {0/+,1/+,2/+,3/+,4/?,5/-}{\node at ({5+0.88*cos(120-60*\r)},{0.88*sin(120-60*\r)}) {$\t$};}
\end{tikzpicture}
\end{center}

We can now decide when our quantum groups are coamenable, as follows:

\begin{theorem}\label{depth}
The quantum group $G$ of the full family associated to a chain of depth $b$ is coamenable precisely when $b\leq2$.
\end{theorem}

\begin{proof}
At $b\leq2$ this is Proposition \ref{twosteps}. At $b\geq3$, by using Proposition \ref{restrict} we can assume that the chain has $3$ quotients $A,B,C$, with $|B|$ prime. The group $\Lambda$ is infinite, because for $\sigma\neq1$ and $y\neq y'$ the element $g^y_\sigma(g^{y'}_\sigma)^{-1}$ is of the form $(v,1)$ with $v\neq0$, and so has infinite order. Thus $\Theta$ is a free product of $d\geq2$ infinite groups, so it is not amenable. Since $\widehat\Theta\subset G$ by Theorem \ref{free}, the quantum group $G$ is not coamenable, by Proposition \ref{kesten}.
\end{proof}

The above proof gives as well an estimate for $\rho/N$, which can be computed by using the free product $\Theta$. The optimal estimate needs however one more idea, which is explained in the next section.

\section{The sharp spectral bound}

We prove now the estimate $\rho/N\leq27/32$ for the chains of depth $b\geq3$. As before, we can assume that we have $3$ quotients $A,B,C$, of orders $a,p,d$, with $p$ prime. The main idea is that the free product $\Theta$ restricts not only the support of the solutions $F$ of the equations in Proposition \ref{equations}, but also the support of their Fourier transforms. Indeed, we have:

\begin{proposition}\label{reversal}
By Fourier transform over $B$, the equations in Proposition \ref{equations} for $A,B,C$, with data $\alpha,z$, become the same equations for the chain with quotients $\widehat C,\widehat B,\widehat A$. To be more precise, if we write
$$F(y)=\sum_qH(q)\prod_{i=1}^k(q_{i-1}q_i^{-1})(y_i)\quad,\quad q_0=q_k=1$$
with $q_i\in\widehat B$, and we extend $H$ by joint translations, then $H$ satisfies the equations with path $z_1,\ldots,z_k,z_1$ in $C$, and with letters $\alpha_1,\ldots,\alpha_k\in\widehat A$.
\end{proposition}

\begin{proof}
This is something quite routine, the computation being as follows:

(1) The translation $y\to y^{i,h}$ multiplies the Fourier term indexed by $q$ by $q_i(h)$. Thus, by looking at the coefficient of $[\alpha]$, with $\alpha\in\widehat A$, the second equation for $F$ becomes
$$H(q)\sum_{\alpha_i=\alpha}[q_i]\otimes([z_{i+1}]-[z_i])=0$$
which is, up to a sign, the first equation for the new data.

(2) Let us evaluate now the first equation for $F$ at $\tau\in\widehat B$, on the factor $B$. We obtain:
$$\sum_i\tau(y_i)F(y)[z_i]\otimes([\alpha_{i-1}]-[\alpha_i])=0$$

Let $\gamma_i=q_{i-1}q_i^{-1}$, and let us look at the coefficient of the Fourier term where $\gamma_1$ is replaced by $\gamma_1\tau$. The $i$-th term contributes with the coefficient of $F$ where $\gamma_1$ is replaced by $\gamma_1\tau$, and $\gamma_i$ by $\gamma_i\tau^{-1}$, and up to a joint translation, this amounts to multiplying $q_i,\ldots,q_k$ by $\tau$. We obtain the formula
$$\sum_iH(q^{i-1,\tau})[z_i]\otimes([\alpha_{i-1}]-[\alpha_i])=0$$
which is, up to a sign, and by grouping the terms having the same letter, the second equation for the new data. Since the Fourier transform is invertible, this gives the result.
\end{proof}

We fix now $\alpha,z$, and we denote by $M\in[0,1]$ the proportion of elements $y\in B^k$ such that the word in Theorem \ref{free} is trivial, and by $M'$ the similar proportion, for the data in Proposition \ref{reversal}. We regard $M,M'$ as random variables, with $\alpha_1,\ldots,\alpha_{k-1}$ and $z_2,\ldots,z_k$ being uniform and independent, and with $\alpha_0=\alpha_k=1$ and $z_1=0$. We denote by $E$ the expectation. Consider also the following operators, in the group algebras of $\Theta$ and of $\Theta\times\Theta$, acting on $l^2(\Theta)$ and on $l^2(\Theta\times\Theta)$:
$$Y_1=\frac{1}{apd}\sum_{\sigma yz}g^{yz}_\sigma\quad,\quad Y_2=\frac{1}{ap^2d}\sum_{\sigma yy'z}g^{yz}_\sigma\otimes g^{y'z}_\sigma$$

Since for any $y,y',z$ the averages over $\sigma\in\widehat A$ are projections, both these operators are positive, and of norm $\leq1$. We have the following result:

\begin{proposition}\label{supports}
The moments of $G$ satisfy the following estimate,
$$\frac{c_k}{N^{k-1}}\leq E(MM')$$
and we have $\rho/N\leq||Y_1||$. When $a=d=2$ we have as well $\rho/N\leq||Y_2||$.
\end{proposition}

\begin{proof}
This follows from the above results, as follows:

(1) Let $L=p^{k-1}$ be the dimension of the space of functions on $B^k$ which are invariant under the joint translations. By Theorem \ref{free} the solutions $F$ are supported on a set of $LM$ classes of elements of $B^k$, and by Proposition \ref{reversal} their Fourier transforms are supported on a set of $LM'$ classes. Let $P,P'$ be the corresponding projections, with $P'$ being conjugated by the Fourier transform, whose matrix has all the entries of modulus $1/\sqrt L$. The space of solutions is contained in the images of $P,P'$, so its dimension is at most:
$$Tr(PP'P)=\frac{1}{L}\cdot LM\cdot LM'=LMM'$$

By summing over the $(ad)^{k-1}$ choices of $\alpha,z$ we obtain $c_k\leq(ad)^{k-1}L\cdot E(MM')$, as claimed.

(2) Let $\tau$ be the trace of the group algebra, given by the coefficient of $1$. Then $\tau(Y_1^k)$ is the probability for a word $g^{y_1z_1}_{\sigma_1}\ldots g^{y_kz_k}_{\sigma_k}$ to be trivial, with $\sigma_i,y_i,z_i$ being uniform and independent. The triviality implies $\sigma_1\ldots\sigma_k=1$, which has probability $1/a$, and once this condition is satisfied, the points $\alpha_i=(\sigma_1\ldots\sigma_i)^{-1}$ with $i<k$ are uniform and independent. Also, by symmetry we can assume $z_1=0$. We conclude that we have:
$$E(M)=a\,\tau(Y_1^k)\quad,\quad E(M^2)=a\,\tau(Y_2^k)$$

Here the second formula is obtained in the same way, by using $2$ independent choices of $y$. Since the trace is faithful, the $k$-th roots of these numbers converge to $||Y_1||$ and $||Y_2||$.

(3) We have $E(MM')\leq E(M)$, and by using (1) and (2) we obtain $\rho/N\leq||Y_1||$. Assume now $a=d=2$. Then $\alpha,z$ have the same distribution, and since $\widehat B\simeq B$, the variables $M,M'$ have the same distribution. Thus $E(MM')\leq E(M^2)$, by Cauchy-Schwarz, and we obtain $\rho/N\leq||Y_2||$.
\end{proof}

As an example, for $(a,p,d)=(2,3,2)$ and $k=4$, the program \texttt{endpoint.py} gives $N^3E(M)=443$ and $N^3E(MM')=197$, and we have $c_4=197$. Thus the second support is really needed. This is the case at the level of $\rho$ as well. Indeed, for $(a,p,d)=(2,2,2)$ the group $\Lambda$ is generated by $2$ involutions, whose product has infinite order, so we have $\Theta=\mathbb Z_2^{*4}$, and by the Kesten theorem the norm of the sum of the $4$ generators is $2\sqrt3$. Thus, we obtain
$$||Y_1||=\frac{1}{2}+\frac{2\sqrt3}{8}=\frac{2+\sqrt3}{4}=0.933\ldots$$
while the correct value, coming from Theorem \ref{even}, is $27/32=0.843\ldots$

We have now to estimate the norms of $Y_1,Y_2$. For this purpose, we will use the following model for the group $\Lambda$, coming from random phases:

\begin{proposition}\label{phases}
Consider independent uniform random variables $\xi_y(\omega)\in\mathbb T$, with $y\in B$ and $\omega\in\widehat A$, set $D_y=diag(\xi_y(\omega))_\omega$, and let $S_\sigma$ be the translation by $\sigma\in\widehat A$ on $l^2(\widehat A)$. Then
$$g^y_\sigma\to D_yS_\sigma D_y^*\in M_a(L^\infty)$$
defines a representation of $\Lambda$, such that the expectation of the normalized trace of the matrices is the trace of the group algebra. In this model, $\frac{1}{a}\sum_\sigma g^y_\sigma$ is the projection onto the vector $\xi_y$.
\end{proposition}

\begin{proof}
Consider a product $g^{y_1}_{\sigma_1}\ldots g^{y_k}_{\sigma_k}$, with $\alpha_i=(\sigma_1\ldots\sigma_i)^{-1}$. If $\alpha_k\neq1$ the diagonal entries of the corresponding matrix are $0$, and if $\alpha_k=1$ this matrix is diagonal, with entries:
$$\prod_{i=1}^k\xi_{y_i}(\omega\alpha_{i-1})\overline{\xi_{y_i}(\omega\alpha_i)}$$

This product depends only on the element $\sum_i[y_i]\otimes([\alpha_{i-1}]-[\alpha_i])$. If this element is $0$, which means that the word is trivial in $\Lambda$, the product is $1$, and otherwise its expectation is $0$. This gives the assertions about the representation, and the trace. For the last assertion, $\frac{1}{a}\sum_\sigma S_\sigma$ is the projection onto the constant functions, and by conjugating by $D_y$ we obtain the projection onto $\xi_y$.
\end{proof}

Thus everything reduces to the sums of independent random phases, and we have here:

\begin{proposition}\label{sums}
Let $R_j=|\xi_1+\ldots+\xi_j|/j$, with $\xi_1,\ldots,\xi_j\in\mathbb T$ being uniform and independent, let $t=53/50$, and set
$$\theta_j=E\left(\frac{t}{t^2-R_j^2}\right)$$
where $E$ is the expectation. Then for any $j\geq3$ we have $\theta_j\leq\theta_3<7/4$.
\end{proposition}

\begin{proof}
The average of $j$ points is the average, over the triples of points, of the averages of these triples. Since the function $z\to t/(t^2-|z|^2)$ is convex on the unit disk, the Jensen inequality gives $\theta_j\leq\theta_3$. For $j=3$, only the products having the same phases contribute to the moments, and we have:
$$m_l=E(R_3^{2l})=\frac{1}{9^l}\sum_{r+s+u=l}\left(\frac{l!}{r!s!u!}\right)^2$$

Since $R_3\leq1$ these numbers decrease with $l$, and we obtain
$$\theta_3=\sum_{l\geq0}\frac{m_l}{t^{2l+1}}\leq\sum_{l=0}^9\frac{m_l}{t^{2l+1}}+\frac{m_{10}}{t^{21}(1-t^{-2})}<\frac{871}{500}<\frac{7}{4}$$
with the sum of rational numbers being computed by \texttt{endpoint.py}, in exact arithmetic.
\end{proof}

We can now estimate the norm of $Y_1$, which will solve the problem when one of the groups $A,C$ has order at least $3$:

\begin{proposition}\label{large}
Assume that $p$ is prime, and that $\max(a,d)\geq3$. Then
$$\frac{\rho}{N}\leq\frac{69113}{82100}<\frac{27}{32}$$
for the chains having quotients of orders $a,p,d$.
\end{proposition}

\begin{proof}
By Proposition \ref{reversal} the chains with orders $(a,p,d)$ and $(d,p,a)$ have the same moments, so we can assume $a\geq3$. We use the estimate $\rho/N\leq||Y_1||$.

(1) Let $e_{yz}=\frac{1}{a}\sum_\sigma g^{yz}_\sigma$, so that $Y_1$ is the average of the projections $e_{yz}$, over $y\in B$ and $z\in C$. By averaging first over the pairs $z\neq z'$, and then over the pairs $y\neq y'$, we see that $Y_1$ is an average of operators of the following type:
$$\frac{X+X'}{2}\quad,\quad X=\frac{e_{yz}+e_{y'z}}{2}\quad,\quad X'=\frac{e_{yz'}+e_{y'z'}}{2}$$

Thus, it is enough to estimate the norm of these latter operators. Here $X,X'$ are copies of the same operator, belonging to $2$ different factors of the free product.

(2) In the model from Proposition \ref{phases}, $X$ is the average of the projections onto $2$ vectors, having $R_a$ as absolute value of the normalized scalar product. Thus the eigenvalues of $X$ are $(1\pm R_a)/2$, and $a-2$ times $0$. With $w=(1+t)/2=103/100$ we obtain, by using Proposition \ref{sums}:
$$\Gamma=\tau\left(\frac{1}{w-X}\right)=\frac{a-2}{aw}+\frac{4\theta_a}{a}\leq\frac{1}{w}+\frac{1}{a}\left(7-\frac{2}{w}\right)\leq\frac{1}{3w}+\frac{7}{3}$$

(3) Let $Q$ be the projection of $l^2(\Theta)$ onto the span of the reduced words which do not start with a letter in the factor containing $X$. A nontrivial element of this factor maps these words to words starting with such a letter, so we have $QTQ=\tau(T)Q$ for any $T$ in the algebra of this factor. With $T=(w-X)^{-1}$ we obtain $Q(w-X)^{-1}Q=\Gamma Q$. Thus the operator $Z=(w-X)^{-1/2}Q$ satisfies $||Z||^2=\Gamma$, and so $ZZ^*\leq\Gamma$, which gives:
$$w-X\geq\frac{Q}{\Gamma}$$

We have a similar estimate for $X'$, with a projection $Q'$, and since any word does not start with a letter from at least one of the $2$ factors, we have $Q+Q'\geq1$. By summing we obtain $2w-X-X'\geq1/\Gamma$, and so:
$$\left|\left|\frac{X+X'}{2}\right|\right|\leq w-\frac{1}{2\Gamma}\leq\frac{69113}{82100}$$

But this gives the estimate in the statement.
\end{proof}

We are left with the case where $a=d=2$. Here we use the operator $Y_2$, as follows:

\begin{proposition}\label{small}
Assume that $p$ is an odd prime. Then we have
$$\frac{\rho}{N}\leq\frac{205941}{245000}<\frac{27}{32}$$
for the chains having quotients of orders $2,p,2$.
\end{proposition}

\begin{proof}
Let $\sigma$ be the nontrivial element of $\widehat A$, and set $X_z=\frac{1}{p}\sum_yg^{yz}_\sigma$, for $z\in C=\{0,1\}$. By separating in the formula of $Y_2$ the $2$ elements of $\widehat A$ we obtain:
$$Y_2=\frac{1}{2}+\frac{X_0\otimes X_0+X_1\otimes X_1}{4}$$

(1) We first look at one copy of $\Lambda$, with $X=\frac{1}{p}\sum_yg^y_\sigma$. In the model from Proposition \ref{phases} this is a $2\times2$ matrix with zero diagonal, and off-diagonal entries $\kappa,\bar\kappa$, with $|\kappa|$ having the same law as $R_p$. Thus the eigenvalues are $\pm R_p$, and we obtain $\tau((t-X)^{-1})=\theta_p$. Consider now the following function on $\Lambda$, with $\delta_1$ being the Dirac mass at the unit:
$$f=\frac{1}{\theta_p}(t-X)^{-1}\delta_1$$

We have $f(1)=1$. Also $f>0$, because by expanding into a series we obtain positive coefficients, and the elements $g^y_\sigma$ generate $\Lambda$. Since $(t-X)f=\delta_1/\theta_p$, we obtain:
$$\frac{Xf(v)}{f(v)}=\begin{cases}t&{\rm if}\ v\neq1\\ t'&{\rm if}\ v=1\end{cases}\quad,\quad t'=t-\frac{1}{\theta_p}\leq t-\frac{4}{7}$$

(2) We extend $f$ to the free product $\Theta=\Lambda*\Lambda$, by setting $f(v_1\ldots v_n)=f(v_1)\ldots f(v_n)$ for the reduced words, and $f(1)=1$. If a word starts with a letter of the copy indexed by $z$, the generators of this copy only change this first letter, and by (1) we have $X_zf/f=t$ at this word. Otherwise, the generators of this copy add a new letter at the beginning, and we have $X_zf/f=t'$. Thus, at any point of $\Theta$ we have:
$$\left(\frac{X_0f}{f},\frac{X_1f}{f}\right)\in\left\{(t,t'),(t',t),(t',t')\right\}$$

(3) Consider now the function $f\otimes f$ on $\Theta\times\Theta$. By (2) the values of the following function are scalar products of $2$ vectors as above, up to a scaling and a translation, and so:
$$\frac{Y_2(f\otimes f)}{f\otimes f}\leq\frac{1}{2}+\frac{t^2+t'^2}{4}\leq\frac{205941}{245000}$$

Since $Y_2$ is a self-adjoint operator having a matrix with positive entries, and $f\otimes f>0$, the Schur test shows that $||Y_2||$ satisfies the same estimate, and Proposition \ref{supports} gives the result.
\end{proof}

We can now prove our main result, which is Theorem B, as follows:

\begin{theorem}\label{sharp}
Let $G$ be the quantum group of the full family associated to a chain of depth $b$, in a group of order $N$. We have $\rho=N$ when $b\leq2$, and
$$\rho\leq\frac{27}{32}\,N$$
when $b\geq3$, with equality for the binary chain of depth $3$. The same holds for the column quantum group.
\end{theorem}

\begin{proof}
For $b\leq2$ this is Proposition \ref{twosteps}. For $b\geq3$, by using Proposition \ref{restrict} we can first remove subgroups from the chain, so as to have $3$ quotients $A,B,C$, and then replace $B$ by a subgroup of prime order. If $\max(|A|,|C|)\geq3$ we can use Proposition \ref{large}. If $|A|=|C|=2$ and $|B|$ is odd we can use Proposition \ref{small}. Finally, if $|A|=|B|=|C|=2$ we have $\rho=27/4$ and $N=8$, by Theorem \ref{binary} and Proposition \ref{endpoint}, so we have equality. The last assertion is clear, because the column quantum group comes from a chain of the same type, having the same depth.
\end{proof}

Here is a picture of the various estimates for $\rho/N$ that we have found, with the first $2$ ones, which are very close to each other, coming from Proposition \ref{small} and Proposition \ref{large}, with the optimal value $27/32$, attained for the binary chain of depth $3$, and with the value $(2+\sqrt3)/4$ obtained for this latter chain when using only one of the $2$ supports:

\begin{center}
\begin{tikzpicture}[scale=1]
\draw[thick] (0,0)--(12,0);
\foreach \x/\t in {0/0.83,3/0.86,6/0.89,9/0.92,12/0.95}{\draw[thick] (\x,-0.1)--(\x,0.1);\node at (\x,-0.4) {$\t$};}
\fill[citeblue] (1.058,0) circle (0.08);\fill[citeblue] (1.181,0) circle (0.08);
\draw[very thick,linkred] (1.375,-0.25)--(1.375,0.35);\node[linkred] at (1.6,0.65) {$27/32$};
\draw[very thick,urlgreen] (10.301,-0.25)--(10.301,0.35);\node[urlgreen] at (10.3,0.65) {$(2+\sqrt3)/4$};
\end{tikzpicture}
\end{center}

For $b\geq4$ the inequality in the above theorem is strict, because by removing subgroups we can assume that $A$ has order at least $4$. Also, at $b=3$ the inequality is strict when $|A|\geq3$, or $|C|\geq3$, or when $|B|$ is not a power of $2$. This leads to the following question:

\begin{question}
For the chains with $3$ quotients of orders $2,2^j,2$, with $j\geq2$, do we have $\rho=27N/32$?
\end{question}

As a consequence of Theorem \ref{sharp}, we obtain Hadamard matrices which are as close as we want to the Fourier matrices, whose quantum groups are not coamenable:

\begin{theorem}
Let $X$ be a finite abelian group, whose order $N$ has at least $3$ prime factors, counted with multiplicities. For any $\varepsilon>0$ there is a Hadamard matrix $H$ satisfying
$$0<||H-F_X||<\varepsilon$$
such that both the row and column quantum groups of $H$ satisfy $\rho\leq27N/32$.
\end{theorem}

\begin{proof}
By assumption $X$ has a chain of subgroups $0<K_1<K_2<X$, and we can use the matrix $H_{x\lambda}=\lambda(x)z^{n(x,\lambda)}$ from Theorem \ref{points} (1), with $z$ being a transcendental number, close to $1$. This matrix is different from $F_X$, because its entry at $x=0,\lambda=1$ is $z^2$.
\end{proof}

As an example, consider the group $\mathbb Z_{12}$ with the subgroups of order $2$ and $6$. The quotients have orders $2,3,2$, and we obtain matrices of order $12$, having as entries the entries of $F_{12}$ multiplied by $1,z,z^2$, whose quantum groups satisfy $\rho<27\cdot12/32=10.125$. The program \texttt{endpoint.py} verifies Theorem \ref{free} and Proposition \ref{reversal}, for this chain and for $6$ other ones, in small degrees.

\section{Grids of roots of unity}

In the remainder of this paper we discuss the matrices having as parameters roots of unity of a given order. We denote by $\mu_q\subset\mathbb T$ the group of $q$-th roots of unity. When the parameters of a family are independent, and we restrict them to $\mu_q$, we obtain a finite family, called grid of level $q$. We denote by $G_q$ its quantum group, and by $G_\infty$ the quantum group of the initial family. Thus we have
$$G_q\subset G_\infty\quad,\quad q|n\implies G_q\subset G_n$$
and the quantum group $G_1$ is the one of the matrix having all the parameters equal to $1$. In order to compare these quantum groups, we use the following formula, coming from an averaging argument, where $tr$ is the normalized trace of the $N\times N$ matrices:

\begin{proposition}\label{average}
Given a family $(H_z)$, and a probability measure having full support on the space of parameters, the space $Fix(u^{\otimes k})$ is the eigenspace for the eigenvalue $1$ of the matrix
$$(T_k)_{i_1\ldots i_k,j_1\ldots j_k}=\int tr\left(P_{i_1j_1}(z)\ldots P_{i_kj_k}(z)\right)dz$$
with $P_{ij}(z)$ being the projections associated to the matrix $H_z$.
\end{proposition}

\begin{proof}
Let $V_z$ be the matrix having as entries the products $P_{i_1j_1}(z)\ldots P_{i_kj_k}(z)$, which is unitary. The functions $f\in Fix(u^{\otimes k})$ are those satisfying $V_zf=f$, for any $z$, and we have
$$\int||V_zf-f||^2dz=2||f||^2-2Re\langle T_kf,f\rangle$$
with the norm on the left being computed by using $tr$. If $T_kf=f$ then the integral vanishes, so by continuity $V_zf=f$ for any $z$. The converse is clear, by applying $tr$, and then by integrating.
\end{proof}

As a consequence, in any given degree we do not need the whole family:

\begin{theorem}\label{sampling}
Assume that each entry of $H_z$ is a number in $\mathbb T$ multiplied by one of the parameters $z_1,\ldots,z_d\in\mathbb T$. Then the fixed points of $u^{\otimes l}$ with $l\leq k$ are the same as those for the family obtained by restricting the parameters to:
\begin{enumerate}
\item The grid of level $q$, for any $q>2k$.

\item The circle $z_j=t^{(2k+1)^{j-1}}$, with $t\in\mathbb T$.
\end{enumerate}
\end{theorem}

\begin{proof}
The entries of $P_{ij}(z)$ are of the form $\frac{1}{N}H_{ir}\bar H_{jr}\bar H_{is}H_{js}$, so they are Laurent monomials in $z_1,\ldots,z_d$, with exponents in $\{-2,\ldots,2\}$. Thus the entries of the matrices in Proposition \ref{average}, before integrating, are Laurent polynomials with exponents in $\{-2k,\ldots,2k\}$, and by integrating over the torus we keep the constant terms.

(1) When averaging over the grid of level $q$ we keep the monomials whose exponents are all multiples of $q$, and for $q>2k$ only the constant terms remain.

(2) On the circle, the monomial with exponents $(e_1,\ldots,e_d)$ becomes a power of $t$, with exponent $\sum_je_j(2k+1)^{j-1}$. If this number is $0$, by looking at it modulo $2k+1$ we obtain $e_1=0$, then $e_2=0$, and so on. Thus, again, only the constant terms remain.
\end{proof}

For instance at $k=2$ we can use the grid of level $5$, for any number of parameters. This is not optimal, because we have seen in Section 2 that level $2$ is enough for the ordinary Walsh torus, and level $3$ for the switched one. On the other hand, for these $2$ tori no finite level is enough, when $k$ grows. Indeed, we have the following result, showing that any level gives a different quantum group:

\begin{theorem}\label{levels}
For the ordinary and switched Walsh tori we have
$$G_q\subset G_n\iff q|n$$
and $G_q\neq G_\infty$ for any $q$. More precisely, for any $n$ there is a function of $2n$ variables which is fixed by $G_n$, and which is not fixed by $G_q$ with $q\nmid n$, nor by $G_\infty$.
\end{theorem}

\begin{proof}
It is enough to prove the last assertion. We use the notations from Section 2, with $X=V\times V$. As explained in the proof of Theorem \ref{points}, up to signs, the entry of our matrices on the row $x=(i,a)$ and on the column $v=(j,b)$ is the character $[x,v]=w(a,j)w(b,i)$, multiplied by a parameter. Consider the following subgroup $K\subset X$ and element $c\in X$, in the $2$ cases:

\begin{center}
\begin{tabular}{|c|c|c|c|}
\hline
&$K$&$c$&$K^\perp$\\
\hline
ordinary&$\{0\}\times V$&$(\delta,0)$ with $\delta\neq0$&$\{0\}\times V$\\
\hline
switched&$\{0\}\times h^\perp$&$(0,e)$ with $w(e,h)=-1$&$\{0,h\}\times V$\\
\hline
\end{tabular}
\end{center}

Here $K^\perp$ is the set of columns $v$ such that $[x,v]=1$ for any $x\in K$. In both cases the parameters on the row $x$ depend only on the coset $x+K$, so the $x$-th row is of the form $[x,\cdot]\,t_{x+K}$, with $t_{x+K}\in\mathbb T^N$. Also, the elements of $c+K$ have the same color, for the chains in Proposition \ref{chains}.

(1) Choose a character $\beta$ of $X$ which is not trivial on $K$. Our function is as follows:
$$f(x_1,\ldots,x_{2n})=\begin{cases}
\beta(x_1)\ldots\beta(x_{2n})&{\rm if}\ x_{i+1}-x_i\in c+K\ {\rm for\ any}\ i<2n\\
0&{\rm otherwise}
\end{cases}$$

Thus $f$ is supported on the sequences which alternate between a coset $A$ of $K$ and the coset $A+c$. In order to check if $f$ is fixed, we compute the following matrices:
$$M_f(x)=\sum_yf(y)P_{x_1y_1}\ldots P_{x_{2n}y_{2n}}$$

Since the products of projections vanish unless the consecutive pairs of components of $x,y$ have the same colors, we have $M_f(x)=0$ when $x$ is not alternating as above, and we can assume that $x$ alternates between $A,A+c$. In this case, only the sequences $y$ which alternate between cosets of type $C,C+c$ contribute.

(2) Let us fix the coset $C$. We denote by $e_z$ the projection onto the vector $[z,\cdot]$, with $z\in X$, and we consider the following matrices, with the second one being diagonal:
$$S=\sum_{z\in A+C}\beta(z)e_z\quad,\quad D=diag\left(\frac{t_A}{t_C}\right)\quad,\quad D'=diag\left(\frac{t_{A+c}}{t_{C+c}}\right)$$

Since $P_{xy}$ is the projection onto the vector $[x+y,\cdot]\,t_{x+K}/t_{y+K}$, by summing over $y=x+z$ we obtain
$$\sum_{y\in C}\beta(y)P_{xy}=\beta(x)DSD^*\ ,\ x\in A\quad,\quad\sum_{y\in C+c}\beta(y)P_{xy}=\beta(x)D'SD'^*\ ,\ x\in A+c$$
and so the contribution of $C$ to $M_f(x)$ is the following matrix, with $E=D^*D'$:
$$f(x)(DSD^*D'SD'^*)^n=f(x)D(SESE^*)^nD^*$$

(3) We claim that $E$ is constant on the cosets of $K^\perp$. Indeed, in the ordinary case the parameters depend only on the column block. In the switched case, $A$ and $A+c$ are in the same row block, and their parameters differ only on the row block $0$, and on the column blocks $s,t$, where their ratio is the same, and this gives the claim. We denote by $E_\kappa$ the value on a coset $\kappa$ of $K^\perp$.

On the other hand, the entry of $S$ at the position $(v,v')$ is, up to a scalar, $\sum_{z\in K}\beta(z)[z,v+v']$, which vanishes unless $[\cdot,v+v']=\beta$ on $K$. Since $\beta$ is not trivial on $K$, this means that $S$ maps the functions supported on a coset $\kappa$ to functions supported on another coset $\kappa'$, and $\kappa'$ to $\kappa$. Also, $S^2=\sum_{z\in A+C}e_z$ preserves the functions supported on each coset. Thus we have:
$$(SESE^*)^n=S^2\,diag\left(\left(\frac{E_{\kappa'}}{E_\kappa}\right)^n\right)_\kappa$$

Since we have $DS^2D^*=\sum_{y\in C}P_{x_1y}$, and these projections sum up to $1$, when summing over $C$, we conclude that $f$ is fixed precisely when all the numbers $(E_{\kappa'}/E_\kappa)^n$ are equal to $1$, for any choice of the parameters, and any $A,C$.

(4) If the parameters are $n$-th roots of unity this condition is satisfied, and so $f$ is fixed by $G_n$. It remains to find parameters $z_{ij}\in\mu_q$, with $q\nmid n$, where the condition fails. In the ordinary case we take $A$ in the row block $0$, and $C$ in a row block $i\notin\{0,\delta\}$, and we take $z_{00}$ to be a primitive $q$-th root of unity, and all the other parameters to be $1$. Then $E$ is $z_{00}^{-1}$ on the column block $0$, and $1$ elsewhere. In the switched case we take $A=\{0\}\times h^\perp$, and $C$ in a row block $i\neq0$, and we take $z_{0s}$ to be a primitive $q$-th root of unity, and all the other parameters to be $1$. Then $E$ is $z_{0s}^{-1}$ on the column blocks $s,t$, which form a coset of $K^\perp$, and $1$ elsewhere. In both cases, one of the numbers $(E_{\kappa'}/E_\kappa)^n$ is a power of a primitive $q$-th root of unity, with exponent $\pm n$, and so is different from $1$. For $G_\infty$ the proof is the same, by using numbers which are not roots of unity.
\end{proof}

By Proposition \ref{hopfian} the quantum groups $G_q$ and $G_n$ with $q|n$, $q\neq n$ are not isomorphic either, as abstract quantum groups, and the same holds for $G_q$ and $G_\infty$. In the ordinary case all these quantum groups are coamenable, being subgroups of $G_\infty$, and we will see that $G_q$ is in fact finite, for $q<\infty$. In the switched case, the situation is less clear:

\begin{question}
For the switched Walsh torus, consider the numbers $\rho_q$ associated to the quantum groups $G_q$. Do we have $\rho_q\to\rho$ for $q\to\infty$? Which of the quantum groups $G_q$ are finite?
\end{question}

By Theorem \ref{sampling} each moment $c_k(G_q)$ is equal to $c_k(G_\infty)$ for $q$ big enough, but these moments only increase when passing from $G_\infty$ to $G_q$, so we can only say that $\rho_q\geq\rho$. If infinitely many quantum groups $G_q$ were coamenable, we would have $\rho_q=m^2$ for these values of $q$, and the answer to the first question would be negative.

\section{Walks and rectangular grids}

We discuss now in detail the case of $2$ quotients. Let $A,B$ be finite abelian groups, of orders $M,L\geq2$, written additively, and consider the matrices from Theorem E, namely:
$$H_{ia,jb}=a(j)b(i)z_{ij}\quad,\quad i\in A\ ,\ a\in\widehat B\ ,\ j\in B\ ,\ b\in\widehat A$$

These are the matrices of the full family associated to $X=A\times\widehat B$, with the subgroup $K=\widehat B$. When $A=B=\mathbb Z_2^r$ and when the table $z$ is symmetric, we obtain up to signs the ordinary Walsh torus. We denote by $G_q$ the quantum group obtained by restricting the parameters $z_{ij}$ to the $q$-th roots of unity, and by $G_\infty$ the quantum group for $z_{ij}\in\mathbb T$.

According to Section 4, the fixed points of $G_\infty$ come from the closed paths in $\widehat K=B$, with steps labeled by the elements of $X/K=A$. For $G_q$ we have a similar result, by counting modulo $q$:

\begin{definition}
A walk of length $k$ is a path $b_0,b_1,\ldots,b_k\in B$ with $b_0=0$, together with letters $i_1,\ldots,i_k\in A$ for its steps. We associate to such a walk the integer matrix
$$R=\sum_{l=1}^ke_{i_l}\otimes(e_{b_{l-1}}-e_{b_l})\in M_{M\times L}(\mathbb Z)$$
with rows indexed by $A$ and columns indexed by $B$, and we say that the walk is closed when $b_k=0$.
\end{definition}

In other words, a step from $b$ to $b'$ with letter $i$ adds $1$ at the position $(i,b)$, and subtracts $1$ at the position $(i,b')$. Thus the rows of $R$ sum up to $0$, and for a closed walk, so do the columns. As an example, here are $2$ closed walks of length $4$ in $B=\{0,1\}$, with letters in $A=\{0,1,2\}$, where the arrows are the steps, with the letters written on them:

\begin{center}
\begin{tikzpicture}[scale=1.1]
\foreach \x/\a/\b/\c/\d in {0/0/1/0/1,6.6/0/2/1/2}{
\foreach \i in {0,1,2,3,4}{\pgfmathtruncatemacro{\p}{mod(\i,2)}
\draw[thick,citeblue] (\x+0.95*\i,0) circle(0.21);\node at (\x+0.95*\i,0) {$\p$};}
\foreach \i/\n in {0/\a,1/\b,2/\c,3/\d}{\draw[->,thick,linkred] (\x+0.95*\i+0.25,0)--(\x+0.95*\i+0.7,0);\node at (\x+0.95*\i+0.47,0.33) {$\n$};}}
\node at (1.9,-1.35) {$R=\begin{pmatrix}2&-2\\-2&2\\0&0\end{pmatrix}$};
\node at (8.5,-1.35) {$R=\begin{pmatrix}1&-1\\1&-1\\-2&2\end{pmatrix}$};
\end{tikzpicture}
\end{center}

The first matrix has all its rows equal modulo $2$, and the second one has all its rows equal modulo $3$. The relevance of this condition comes from the following result:

\begin{proposition}\label{walks}
The dimension of the space $Fix(u^{\otimes k})$ for $G_q$ is the number of closed walks of length $k$ such that all the rows of $R$ are equal modulo $q$, up to the translations of the letters by elements of $A$. For $G_\infty$, the condition is $R=0$. In both cases, we can use only $2$ matrices of the family, namely the one with $z=1$, and the one with $z_{00}$ equal to a primitive $q$-th root of unity, respectively to a number which is not a root of unity, and with $z_{ij}=1$ otherwise.
\end{proposition}

\begin{proof}
The quotient of the rows $(i,a)$ and $(i-c,a')$ is the function $(j,b)\to b(c)\cdot(a-a')(j)z_{ij}/z_{i-c,j}$, so we have the following formula, where $E_c$ is the projection onto the function $b\to b(c)$ on $\widehat A$, where $e_a$ is the projection onto the function $a\in\widehat B$ on $B$, and where $D_{i,c}=diag(z_{ij}/z_{i-c,j})_j$:
$$P_{ia,(i-c)a'}=E_c\otimes D_{i,c}e_{a-a'}D_{i,c}^*$$

(1) Given a function $f(i,a)=f(i_1a_1,\ldots,i_ka_k)$, let us expand it with respect to the variables $a_l\in\widehat B$, as $f(i,a)=\sum_tF(i,t)\prod_la_l(-t_l)$, with $t\in B^k$. We have
$$\sum_{a'\in\widehat B}a'(-t)e_{a-a'}=a(-t)\tau_t\quad,\quad(\tau_t\varphi)(j)=\varphi(j+t)$$
because $\varphi=a$ is an eigenvector of $\tau_t$, with eigenvalue $a(t)$. Thus, in the equations for the fixed points, the products of projections are replaced by products of operators $D_{i,c}\tau_tD_{i,c}^*$. With $b_l=t_1+\ldots+t_l$, and with $R$ being the matrix of the corresponding walk, we have:
$$D_{i_1,c}\tau_{t_1}D_{i_1,c}^*\ldots D_{i_k,c}\tau_{t_k}D_{i_k,c}^*\,\varphi(j)=\Phi_c(R)_j\,\varphi(j+b_k)\quad,\quad\Phi_c(R)_j=\prod_{ib}\left(\frac{z_{i,j+b}}{z_{i-c,j+b}}\right)^{R_{ib}}$$

We conclude that $f$ is fixed precisely when for any $i,t,c$, any $j\in B$, and any function $\varphi$ we have the following equality, with $i-c=(i_1-c,\ldots,i_k-c)$:
$$F(i-c,t)\Phi_c(R)_j\,\varphi(j+b_k)=F(i,t)\varphi(j)$$

(2) At $c=0$ we have $\Phi_c(R)=1$, and we obtain $b_k=0$ when $F(i,t)\neq0$, so only the closed walks contribute. For $z=1$ we obtain $F(i-c,t)=F(i,t)$, for any $c$. Now if we take $z_{00}=\zeta$ and $z_{ij}=1$ otherwise we have $\Phi_c(R)_j=\zeta^{R_{0,-j}-R_{c,-j}}$, and so when $F(i,t)\neq0$ the rows of $R$ must be equal modulo $q$, or simply equal if $\zeta$ is not a root of unity. In this latter case, since the columns of $R$ sum up to $0$, we have $R=0$.

(3) Conversely, by regrouping the parameters we have the following formula:
$$\Phi_c(R)_j=\prod_{ib}z_{i,j+b}^{R_{ib}-R_{i+c,b}}$$

Thus $\Phi_c(R)=1$ when $R=0$, and also when the rows of $R$ are equal modulo $q$, if the parameters are $q$-th roots of unity. We conclude that the fixed points are given by the functions $F$ supported on the walks in the statement, and invariant under the translations of the letters.
\end{proof}

Since the $2$ matrices in the statement have symmetric tables of parameters when $A=B$, the above result shows that for $A=B=\mathbb Z_2^r$ the quantum groups are the same as for the symmetric tables. Thus, all the results below apply to the ordinary Walsh torus, and to its grids.

We can now compute the first moment where $G_q$ differs from $G_\infty$, as follows:

\begin{theorem}\label{first}
The first number $k$ such that $c_k(G_q)>c_k(G_\infty)$ is
$$k=\begin{cases}
2q&{\rm if}\ M\nmid q\\
2q(M-1)/M&{\rm if}\ M|q
\end{cases}$$
and for the column quantum groups we have the same formula, with $L$ in the place of $M$.
\end{theorem}

\begin{proof}
We are looking for the shortest closed walk with $R\neq0$, whose rows are equal modulo $q$. Since each step contributes with at most $2$ to the sum of the absolute values, we have:
$$2k\geq\sum_{ib}|R_{ib}|$$

(1) Assume first that all the entries of $R$ are multiples of $q$. Since the rows and columns sum up to $0$, there are at least $2$ nonzero columns, each having entries $\geq q$ and $\leq-q$, and so $k\geq2q$. Conversely, by going $q$ times from $0$ to some $b\neq0$ with the letter $i$, and back with the letter $i'\neq i$, we obtain a closed walk of length $2q$, having this property.

(2) Assume now that the common value modulo $q$ of the rows is a vector $v\neq0$. The entries of $v$ sum up to $0$, so at least $2$ of them are nonzero, and since the columns of $R$ sum up to $0$, we have $Mv=0$. Thus with $g=(M,q)$ we have $g\geq2$, and each nonzero entry of $v$ has a representative $r$ satisfying:
$$\frac{q}{g}\leq r\leq q-\frac{q}{g}$$

In the corresponding column of $R$, assume that $n$ entries are positive. These entries are at least $r$, and the $M-n$ negative ones are at most $r-q$. Since the sum is $0$, the sum of the positive entries, which is the same as the sum of the absolute values of the negative ones, is at least:
$$\max\left\{nr,(M-n)(q-r)\right\}\geq\frac{Mr(q-r)}{q}\geq\frac{Mq(g-1)}{g^2}$$

Here the first inequality comes from the fact that the $2$ quantities, as functions of $n$, are equal at $n=M(q-r)/q$. By using $2$ such columns, we obtain $k\geq2Mq(g-1)/g^2$. If $g<M$ then $M\geq2g$, and since $2(g-1)\geq g$, this is at least $2q$. If $g=M$, which means $M|q$, we obtain $k\geq2q(M-1)/M$.

(3) Conversely, assume $M|q$, and let $s=q/M$. By going from $0$ to some $b\neq0$ by using each letter $i\neq i_0$ exactly $s$ times, and by going back each time with the letter $i_0$, we obtain a closed walk of length $2s(M-1)$. The corresponding matrix $R$ has only $2$ nonzero columns, which are opposite, and with entries $s,\ldots,s,-(M-1)s$, so its rows are equal modulo $q$. Finally, the last assertion is clear, because transposing our matrices interchanges $A,B$.
\end{proof}

By looking at the equality case in the above proof, we obtain as well the difference of the moments:

\begin{proposition}\label{gap}
With $k$ being as above, we have
$$c_k(G_q)-c_k(G_\infty)=(L-1)\cdot\begin{cases}
1&{\rm if}\ M=2,\,2|q\\
2\cdot((M-1)s)!/(s!)^{M-1}&{\rm if}\ M\geq3,\,q=Ms\\
3+\frac{3}{2}\binom{q}{q/2}^2&{\rm if}\ M=4,\,q=2(4)\\
M-1&{\rm otherwise}
\end{cases}$$
for any $M,L\geq2$ and any $q\geq1$.
\end{proposition}

\begin{proof}
In the equality case $R$ has exactly $2$ nonzero columns, and there is no cancellation, so the walk goes back and forth between $0$ and some $b\neq0$, for which there are $L-1$ choices. We have to count the sequences of letters, up to translations, which amounts to dividing by $M$.

(1) The walks in (1) of the previous proof are given by $2$ different letters, so we have $M(M-1)$ of them, and we obtain the number $M-1$. These walks are the shortest ones when $M\nmid q$.

(2) If $q=Ms$ then we must have equality everywhere in the above estimates, so the column at $0$ consists of $M-1$ entries $s$ and one entry $-(M-1)s$, or the opposite. We have $M$ choices for the exceptional letter, $2$ choices for the sign, and $((M-1)s)!/(s!)^{M-1}$ choices for the order of the other letters. At $M=2$ changing the sign amounts to changing the exceptional letter, so we have $2$ sequences instead of $4$. By dividing by $M$, we obtain the first $2$ numbers.

(3) When $M\nmid q$ we can have equality $k=2q$ in the second part of the above proof only for $M=2g$ and $2(g-1)=g$, so for $M=4,g=2$. Here the column at $0$ has $2$ entries $q/2$, and $2$ entries $-q/2$. We have $6$ choices for the positions, and $\binom{q}{q/2}^2$ choices for the order of the letters, and by dividing by $4$ we obtain the extra term in the statement.
\end{proof}

As an example, for the ordinary Walsh torus at $N=16$, where $M=L=4$, we obtain the following values, which are verified by the program \texttt{sampling.py} up to $q=4$, by enumerating the walks:

\begin{center}
\begin{tabular}{|c|c|c|c|c|c|c|}
\hline
$q$&1&2&3&4&5&6\\
\hline
$k$&2&4&6&6&10&12\\
\hline
$c_k(G_q)-c_k(G_\infty)$&9&27&9&36&9&1809\\
\hline
\end{tabular}
\end{center}

Let us end this section with a related result, regarding the ordinary Walsh torus, and the Hadamard matrices with noncommutative entries studied in \cite{comm7}. We have seen in Section 5 that at $N=16$ we have $c_6(G)=c_6(U)+36$, and it is known from \cite{comm7} that this difference disappears when replacing the parameters $z_{ij}$ by suitable unitary matrices. To be more precise, given a symmetric table of unitaries $Q_{ij}\in U_2$, with $i,j\in V=\mathbb Z_2^r$, consider the following projections, acting on $\mathbb C^V\otimes\mathbb C^V\otimes\mathbb C^2$, with $E_c$ and $e_a$ being the projections onto the Walsh vectors $w_c$ and $w_a$:
$$P_{ia,(i+c)a'}=E_c\otimes D_{i,c}(e_{a+a'}\otimes1)D_{i,c}^*\quad,\quad D_{i,c}=diag(Q_{ij}Q_{i+c,j}^*)_j$$

These projections form a magic unitary, which for $Q_{ij}=z_{ij}1$ is the one of the ordinary Walsh torus. Let $\mathcal Q$ be the set of tables where all the matrices $Q_{ij}$ are diagonal, except for $Q_{00}$, which is diagonal in the basis of $\mathbb C^2$ given by the Walsh matrix $W_2$, and with $Q_{0j}$ being scalar for $j\neq0$. We have:

\begin{proposition}\label{operator}
Let $G^\circ$ be the quantum group associated to all the tables in $\mathcal Q$. Then
$$G\subset G^\circ\subset U$$
where $G$ is the quantum group of the ordinary Walsh torus, and $U$ is the quantum group preserving its colors. However, we have $G^\circ\neq U$, with $c_{28}(G^\circ)>c_{28}(U)$.
\end{proposition}

\begin{proof}
The first inclusion is clear, because $\mathcal Q$ contains the scalar tables. For the second one, a product $P_{ia,(i+c)a'}P_{lb,(l+c')b'}$ can only be nonzero for $c=c'$, and when $i=l$ we must have in addition $a+a'=b+b'$. But this shows that the colors are preserved.

For the last assertion, the computation in the proof of Proposition \ref{walks} applies, with the numbers $\Phi_c(R)_j$ being replaced by the following products of matrices, for a closed walk $b_0,\ldots,b_k$ with letters $i_1,\ldots,i_k$, and with $D_i(x)=Q_{ix}Q_{i+c,x}^*$:
$$\prod_{l=1}^kD_{i_l}(j+b_{l-1})D_{i_l}(j+b_l)^*$$

Thus, a closed walk produces a function which is fixed by $G^\circ$ when these products are all equal to $1$. Now choose $4$ distinct points $x=0,y,x',y'\in V$ and $4$ distinct letters $i_1,i_2,i_3,i_4\in V$. Let $S$ be the walk having $6$ steps between $x$ and $y$, starting at $x$, with letters $i_1,i_2,i_3,i_1,i_2,i_3$, let $S'$ be the similar walk between $x'$ and $y'$, starting at $x'$, and let $T$ be the step from $x$ to $x'$ with letter $i_4$. Consider the following closed walk, of length $6+8+6+8=28$, with the inverses being the walks done backwards:
$$S\cdot TS'T^{-1}\cdot S^{-1}\cdot TS'^{-1}T^{-1}$$

When translating the points by $j$, at least one of the pairs $\{x,y\},\{x',y'\}$ does not contain $0$. On this pair all the matrices $D_i(x)$ are diagonal, so they commute, and since each letter is used once in each direction, the product of matrices for $S$, or for $S'$, is $1$. But our walk is a commutator between $S$ and $TS'T^{-1}$, so its product of matrices is $1$ too. On the other hand, the word associated to this walk in Proposition \ref{words} is reduced, because all the steps are nontrivial, and the consecutive letters are distinct. Thus the corresponding function is not fixed by $U$, and this gives the result.
\end{proof}

This cancellation is verified as well by \texttt{spectrum.py}, at $N=16$. We do not know what is the first moment where $G^\circ$ and $U$ differ.

\section{The finite quantum groups}

We compute now the quantum groups $G_q$ from the previous section, and then we discuss their generation by few matrices. We know from there that the fixed points are given by the closed walks whose matrix $R$ has all its rows equal modulo $q$. This suggests introducing the following group, where by convention $\mathbb Z_\infty=\mathbb Z$:

\begin{definition}
Let $\mathcal M$ be the group of $M\times L$ matrices over $\mathbb Z_q$ whose rows sum up to $0$, modulo the matrices having all the rows equal. We denote by $\Gamma_q\subset\mathcal M\rtimes B$ the group generated by the elements
$$g_{it}=(e_i\otimes(e_0-e_t),t)\quad,\quad i\in A,t\in B$$
with the group $B$ acting on $\mathcal M$ by translating the columns, $(\tau_bR)_{ib'}=R_{i,b'-b}$.
\end{definition}

The multiplication in the semidirect product being $(R,b)(S,b')=(R+\tau_bS,b+b')$, given a walk with letters $i_1,\ldots,i_k$ and with steps $t_l=b_l-b_{l-1}$, the corresponding product is
$$g_{i_1t_1}\ldots g_{i_kt_k}=(R,b_k)$$
with $R$ being the matrix of the walk. Thus, a walk is as in Proposition \ref{walks} precisely when the corresponding product is trivial in $\Gamma_q$. We first compute the order of this group:

\begin{proposition}\label{gamma}
We have $\Gamma_q=\Gamma_q^0\rtimes B$, with $\Gamma_q^0$ being the group of matrices over $\mathbb Z_q$ having the rows and columns summing up to $0$, modulo those having all the rows equal. Moreover, we have
$$|\Gamma_q^0|=\frac{q^{(M-1)(L-1)}}{(M,q)^{L-1}}$$
for $q<\infty$, and $\Gamma_\infty^0\simeq\mathbb Z^{(M-1)(L-1)}$.
\end{proposition}

\begin{proof}
Let $\Gamma_q^0$ be the kernel of the projection $\Gamma_q\to B$, which is split by $t\to g_{0t}$. This kernel is formed by the matrices of the closed walks, whose rows and columns sum up to $0$. Conversely, the closed walk $0\to t\to0$ with letters $i,i'$ has as matrix the rectangle $(e_i-e_{i'})\otimes(e_0-e_t)$, and any matrix whose rows and columns sum up to $0$ is a combination of such rectangles, because it is determined by its $(M-1)(L-1)$ entries outside the first row and the first column. Thus the group of these matrices has $q^{(M-1)(L-1)}$ elements. Those having all the rows equal to a vector $v$ correspond to the conditions $\sum_bv_b=0$ and $Mv=0$, so there are $(M,q)^{L-1}$ of them. This gives the result for $q<\infty$, and for $q=\infty$ the proof is similar, with $Mv=0$ giving $v=0$.
\end{proof}

Now observe that the group $A$ acts on $\Gamma_q$ by translating the letters. We denote by $\alpha_c$ the corresponding automorphisms, given by $\alpha_c(g_{it})=g_{i-c,t}$. We have the following result, where $\delta_c\in C(A)$ are the Dirac masses, which proves Theorem E:

\begin{theorem}\label{finite}
We have $C(G_q)=C(A)\otimes C^*(\Gamma_q)$, with comultiplication
$$\Delta(\delta_c\otimes g)=\sum_{c'+c''=c}(\delta_{c'}\otimes g)\otimes(\delta_{c''}\otimes\alpha_{c'}(g))$$
and with magic unitary as follows, with $a,a'\in\widehat B$:
$$u_{ia,(i-c)a'}=\delta_c\otimes\frac{1}{L}\sum_{t\in B}\overline{(a-a')(t)}\,g_{it}$$
In particular, the order of the quantum group $G_q$ is $ML\cdot q^{(M-1)(L-1)}/(M,q)^{L-1}$, for $q<\infty$.
\end{theorem}

\begin{proof}
The idea is to verify that the above formulae define a quantum permutation group, and then that this quantum group has the correct fixed points.

(1) Since $t\to g_{it}$ is a representation of $B$, for $i,c$ fixed the above elements $u_{ia,(i-c)a'}$ depend only on $a-a'$, and are projections, summing up to $\delta_c\otimes1$. Thus $u$ is a magic unitary. Its entries generate the algebra, by Fourier inversion. The comultiplication is coassociative, because $\alpha_{c'}\alpha_{c''}=\alpha_{c'+c''}$, and with $c''=c-c'$ we have:
$$\sum_{c'a''}u_{ia,(i-c')a''}\otimes u_{(i-c')a'',(i-c)a'}=\sum_{c'}\frac{1}{L}\sum_t\overline{(a-a')(t)}(\delta_{c'}\otimes g_{it})\otimes(\delta_{c''}\otimes g_{i-c',t})$$

Indeed, this follows from the formula $\sum_{a''}a''(t-t')=L\delta_{tt'}$. But the expression on the right is $\Delta(u_{ia,(i-c)a'})$. Thus we have a quantum permutation group, which is a smash coproduct, as in \cite{smash}.

(2) For any table of parameters $z$, we have a representation of our algebra, mapping $\delta_c\otimes g_{it}\to E_c\otimes D_{i,c}\tau_tD_{i,c}^*$, with the notations from the proof of Proposition \ref{walks}. Indeed, the formula of $\Phi_c(R)$ there shows that the products of these operators depend only on the class of $R$, and on the endpoint of the walk. This representation maps $u_{ij}\to P_{ij}$, and so $G_q$ is a quantum subgroup of our quantum group.

(3) Let us compute the fixed points for our quantum group. With $f$ being expanded as in the proof of Proposition \ref{walks}, the equations are as follows, for any $i,t,c$:
$$F(i-c,t)\,\delta_c\otimes g_{i_1t_1}\ldots g_{i_kt_k}=F(i,t)\,\delta_c\otimes1$$

At $c=0$ we obtain $g_{i_1t_1}\ldots g_{i_kt_k}=1$ when $F(i,t)\neq0$, and then $F(i-c,t)=F(i,t)$ for any $c$. By Proposition \ref{walks} these are the fixed points of $G_q$, so the $2$ quantum groups are equal, by Proposition \ref{tannaka}. Finally, the formula for the order follows from Proposition \ref{gamma}.
\end{proof}

The program \texttt{grids.py} verifies the above formula for the order, by enumerating the elements of $\Gamma_q$ for $28$ small grids. For $M=L=2$ the orders are $4q/(2,q)$. For the ordinary Walsh torus at $N=16$ we have $16q^9/(4,q)^3$, and here are the first quantum groups, with the inclusions between them:

\begin{center}
\begin{tikzpicture}[scale=1]
\foreach \n/\x/\y/\o in {1/0/0/16,2/3/1/1024,3/3/-1/314928,4/6/2/65536,6/6/0/20155392,12/9.5/1/1289945088}{
\node[draw=linkred,thick,inner sep=4pt] (g\n) at (\x,\y) {$G_{\n}$};
\node[below=1pt] at (g\n.south) {\small $\o$};}
\node[draw=citeblue,thick,inner sep=4pt] (gi) at (12.5,1) {$G_\infty$};
\foreach \a/\b in {1/2,1/3,2/4,2/6,3/6,4/12,6/12,12/i}{\draw[->] (g\a)--(g\b);}
\end{tikzpicture}
\end{center}

As an application of Theorem \ref{finite}, we can compute the classical versions of these quantum groups, in the Walsh case. For $q=\infty$ these are given by Proposition \ref{classical}, and we have:

\begin{proposition}\label{parity}
For the ordinary Walsh torus of order $m^2$, with $m=2^r\geq4$, the classical version of $G_q$ consists of the permutations $(i,a)\to(i+c,a+f(i))$ of $V\times V$, with $c\in V$, and with:
\begin{center}
\begin{tabular}{|c|c|c|}
\hline
level&condition on $f:V\to V$&order\\
\hline
$q$ odd&$f$ constant&$m^2$\\
\hline
$q$ even, $2m\nmid q$&$\sum_if(i)=0$&$m^m$\\
\hline
$2m|q$&none&$m^{m+1}$\\
\hline
\end{tabular}
\end{center}
In particular, the classical version is abelian precisely when $q$ is odd.
\end{proposition}

\begin{proof}
A character of $C(G_q)=C(A)\otimes C^*(\Gamma_q)$ is given by an element $c\in A$ and by a character of $\Gamma_q$, which maps $g_{it}\to w(f(i),t)$, for a certain function $f:V\to V$. By Fourier inversion, this corresponds to the permutation in the statement. Thus, we must find the functions $f$ such that $g_{it}\to w(f(i),t)$ defines a character of $\Gamma_q$. By telescoping, the image of the product associated to a closed walk is, with $R$ being the matrix of the walk:
$$\prod_{ib}w(f(i),b)^{R_{ib}}$$

Thus, this quantity must be $1$ when all the rows of $R$ are equal modulo $q$.

(1) Assume that $q$ is odd. With $R=q(e_i-e_{i'})\otimes(e_0-e_t)$ we obtain $w(f(i)+f(i'),t)=1$ for any $t$, and so $f$ must be constant. Conversely, if $f$ is constant the above quantity is $1$, because the columns of $R$ sum up to $0$.

(2) Assume that $q$ is even, and let $v$ be the common value of the rows of $R$, modulo $q$. Since the signs depend only on $R$ modulo $2$, the above quantity is
$$\prod_bw\left(\sum_if(i),b\right)^{v_b}=w\left(\sum_if(i),\sum_bv_bb\right)$$
and the vectors $v$ which can appear are those satisfying $\sum_bv_b=0$ and $mv=0$, modulo $q$. The entries of such a vector are multiples of $q/(m,q)$. If $2m|q$ this latter number is even, and the condition is satisfied, for any $f$. Otherwise $q/(m,q)$ is odd, because $m$ is a power of $2$, and with $v=\frac{q}{(m,q)}(e_0-e_t)$ we obtain $\sum_bv_bb=t$, which is arbitrary, and so the condition is $\sum_if(i)=0$.
\end{proof}

At $m=4$ the orders in the statement are $16,256,1024$. We can now distinguish all these quantum groups, by using the theorem of Nichols and Zoeller \cite{freehopf}, which states that the order of a finite quantum group is divisible by the orders of its quantum subgroups:

\begin{theorem}
Assume $M\geq3$, and let $q,n\in\mathbb N$. Then $G_q$ is isomorphic to a quantum subgroup of $G_n$, as abstract quantum group, precisely when $q|n$. Also, for the ordinary Walsh torus, the quantum group $G_q$ determines both the order $m^2$ of the matrices, and the level $q$.
\end{theorem}

\begin{proof}
We already know that we have $G_q\subset G_n$ when $q|n$. Conversely, for a prime number $p$, denote by $v_p$ the exponent of $p$ in the decomposition of an integer. With $e=v_p(q)$, we have:
$$v_p(|G_q|)=v_p(ML)+(L-1)\left[(M-1)e-\min(e,v_p(M))\right]$$

Since $M\geq3$, this quantity is strictly increasing with $e$. Now if $G_q$ is isomorphic to a quantum subgroup of $G_n$, then $|G_q|$ divides $|G_n|$, so $v_p(q)\leq v_p(n)$ for any $p$, and we obtain $q|n$.

For the second assertion, by the same argument the order $|G_q|$ determines $q$, once $m$ is known, so it is enough to find $m$, and we use here Proposition \ref{parity}. If the classical version is abelian, its order is $m^2$. Otherwise, let us show that its center has order $m$. The elements of the center must commute with the permutations $(i,a)\to(i+d,a)$, so they are of the form $(i,a)\to(i+c,a+b)$, with $b,c$ fixed. They must commute as well with the permutations where $f$ takes the same nonzero value at $2$ points, and vanishes elsewhere. Thus any set having $2$ elements is invariant under the translation by $c$, and since $m\geq4$ we must have $c=0$. Conversely, the permutations $(i,a)\to(i,a+b)$ are in the center, and this gives the result.
\end{proof}

At $M=2$ the order $|G_q|$ depends only on the number $q/(2,q)$, and so does $G_q$ itself, because $2$ opposite rows are equal modulo $q$ precisely when their entries are multiples of $q/(2,q)$. Regarding the switched Walsh torus, since the $2$ matrices in Proposition \ref{walks} belong to this torus too, its quantum groups contain the quantum groups $G_q$ computed above. The comparison of the switched quantum groups for levels $q,n$ not dividing each other, as abstract quantum groups, remains open.

We know from Proposition \ref{walks} that $2$ matrices are enough for generating the quantum group $G_q$. We discuss now, with the same notations, the quantum groups generated by an arbitrary set of matrices, and notably by a single matrix.

Let us first explain what happens for one matrix. Consider the matrix with $z_{00}=\zeta$, and with $z_{ij}=1$ otherwise. According to the proof of Proposition \ref{walks}, for a closed walk with matrix $R$ the equations for the fixed points are as follows, for any $c\in A$ and any $j\in B$:
$$F(i-c,t)\,\zeta^{R_{0,-j}-R_{c,-j}}=F(i,t)$$

Thus for having a solution the exponents do not need to vanish. They just need to be independent of $j$. When adding the matrix with $z=1$, we obtain $F(i-c,t)=F(i,t)$, and the exponents must vanish. In general, this suggests the following definition, where $\Phi_c(R)$ is as in the proof of Proposition \ref{walks}, for a table $z$, with $R\in\Gamma_q^0$ being the matrix of a closed walk:

\begin{definition}
Given a nonempty set $Z$ of tables $z=(z_{ij})$, with $z_{ij}\in\mu_q$, we denote by $G_Z\subset G_q$ the quantum group of the corresponding matrices, and we let
$$\Gamma_Z=\left\{R\in\Gamma_q^0\,\Big|\,\Phi_c(R)_j=\rho_c(R),\forall c\in A,j\in B,z\in Z\right\}$$
with $\rho_c(R)\in\mathbb T$ being independent of $j$ and $z$.
\end{definition}

By writing the parameters as powers of a fixed primitive $q$-th root of unity, the group $\Gamma_Z$ is given by linear equations modulo $q$, so it is easy to compute, in each particular case. We have:

\begin{theorem}\label{generate}
The algebra $C(G_Z)$ is the quotient of $C(G_q)=C(A)\otimes C^*(\Gamma_q)$ by the relations
$$\delta_c\otimes R=\rho_c(R)\,\delta_c\otimes1\quad,\quad R\in\Gamma_Z,\,c\in A$$
and we have $|G_Z|=|G_q|/|\Gamma_Z|$. In particular, $Z$ generates $G_q$ precisely when $\Gamma_Z=\{0\}$.
\end{theorem}

\begin{proof}
We first study the group $\Gamma_Z$, and the functions $\rho_c$, then we compute the quotient, and finally we show that the quotient is the correct one.

(1) Since $\Phi_c$ is multiplicative, $\Gamma_Z$ is a subgroup of $\Gamma_q^0$, and $\rho_c$ are characters of it. When translating the columns of $R$ we only change $j$, so $\Gamma_Z$ is normal in $\Gamma_q=\Gamma_q^0\rtimes B$, and the characters $\rho_c$ are invariant under conjugation. Also, we have the following formula, which is clear from the definition of $\Phi_c$, by passing from the row $i$ to the row $i-c-c'$ via the row $i-c$:
$$\Phi_{c+c'}(R)=\Phi_c(R)\Phi_{c'}(\alpha_c(R))$$

Thus $\Gamma_Z$ is invariant under the automorphisms $\alpha_c$, and $\rho_{c+c'}(R)=\rho_c(R)\rho_{c'}(\alpha_c(R))$. It follows that the relations in the statement are compatible with the comultiplication, and so that the quotient is the algebra of a quantum subgroup $G'\subset G_q$. This subgroup contains $G_Z$, because the relations are satisfied by the matrices in $Z$.

(2) For $c$ fixed, the quotient of the algebra $C^*(\Gamma_q)$ by the relations $R=\rho_c(R)1$ has as basis a system of representatives for $\Gamma_q/\Gamma_Z$, because $\rho_c$ is invariant under conjugation. Thus this quotient has dimension $|\Gamma_q|/|\Gamma_Z|$, and by summing over $c$ we obtain $|G'|=|G_q|/|\Gamma_Z|$.

(3) It remains to show that $G'=G_Z$. Let $f$ be fixed by $G_Z$, with Fourier coefficients $F(i,t)$. By the proof of Proposition \ref{walks}, only the closed walks contribute, and the equations are
$$F(i-c,t)\Phi_c(R)_j=F(i,t)$$
for any $c,j$, and for any table $z\in Z$. If $F(i,t)\neq0$ then the numbers $\Phi_c(R)_j$ do not depend on $j,z$, and so we have $R\in\Gamma_Z$, and $F(i-c,t)\rho_c(R)=F(i,t)$. But this shows that $f$ is fixed by $G'$, and by Proposition \ref{tannaka} we obtain $G'\subset G_Z$, as desired.
\end{proof}

We can now compute the biggest quantum group produced by a single matrix:

\begin{theorem}\label{single}
The biggest order of the quantum group of a single matrix, with $z_{ij}\in\mu_q$, is
$$\max_z|G_{\{z\}}|=\frac{|G_q|}{(q,L)^{M-2}(q',L)}\quad,\quad q'=\frac{q}{(q,M)}$$
and is attained when $z_{00}$ is a primitive $q$-th root of unity, and $z_{ij}=1$ otherwise.
\end{theorem}

\begin{proof}
We use the previous theorem, by estimating the groups $\Gamma_Z$ with $Z=\{z\}$.

(1) Let $\Gamma\subset\Gamma_q^0$ be the subgroup formed by the matrices such that all the differences $R_{ib}-R_{i'b}$ are independent of $b$. For such a matrix, the exponents in the formula of $\Phi_c(R)$ obtained in the proof of Proposition \ref{walks} do not depend on $b$, and so $\Phi_c(R)_j$ does not depend on $j$. Thus we have $\Gamma\subset\Gamma_{\{z\}}$, for any $z$. For the matrix in the statement we have $\Phi_c(R)_j=\zeta^{R_{0,-j}-R_{c,-j}}$, with $\zeta$ being primitive, so we have equality. It remains to compute $|\Gamma|$.

(2) Let $I_q$ be the group of vectors in $\mathbb Z_q^L$ whose entries sum up to $0$. The class of a matrix $R$ with rows $R_1,\ldots,R_M$ is given by the differences $v_i=R_i-R_M\in I_q$, with $i<M$. Since the columns of $R$ sum up to $0$, we have
$$v_1+\ldots+v_{M-1}=-MR_M$$
and this sum can be an arbitrary element of $MI_q$. Thus, by using $v_1,\ldots,v_{M-2}$ and the above sum as parameters, we obtain an isomorphism, the second one being given by $v\to Mv$ on $I_{q'}$:
$$\Gamma_q^0\simeq I_q^{M-2}\times MI_q\simeq I_q^{M-2}\times I_{q'}$$

(3) The elements of $\Gamma$ correspond to the vectors which are constant, in each component. But the constant vectors in $I_q$ are given by the numbers $x\in\mathbb Z_q$ satisfying $Lx=0$, so there are $(q,L)$ of them, and similarly there are $(q',L)$ constant vectors in $I_{q'}$. This gives the result.
\end{proof}

At $M=L=2$ the biggest order is $4q/(4,q)$, in agreement with the computation in \cite{smash} for the deformed Fourier matrices of order $4$. Here are the first values, in this case:

\begin{center}
\begin{tabular}{|c|c|c|c|c|c|c|c|c|}
\hline
$q$&1&2&3&4&5&6&7&8\\
\hline
$|G_q|$&4&4&12&8&20&12&28&16\\
\hline
one matrix&4&4&12&4&20&12&28&8\\
\hline
\end{tabular}
\end{center}

This is verified as well by \texttt{grids.py}, for $28$ grids. Here is when a single matrix is enough:

\begin{proposition}
The minimal number of matrices generating $G_q$ is as follows:
\begin{enumerate}
\item For $M\geq3$ this number is $1$ when $(L,q)=1$, and $2$ otherwise.

\item For $M=2$ this number is $1$ when $(L,q/(2,q))=1$, and $2$ otherwise.

\item For $q=\infty$ this number is $1$.
\end{enumerate}
For the grids of the ordinary Walsh torus this number is $1$ for $q$ odd, and $2$ for $q$ even.
\end{proposition}

\begin{proof}
By Proposition \ref{walks}, $2$ matrices are always enough. By Theorem \ref{single} one matrix is enough precisely when $(q,L)^{M-2}(q',L)=1$, and since $q'$ divides $q$, this gives (1) and (2). For $q=\infty$ we use the matrix having $z_{00}$ as only nontrivial parameter, not a root of unity. As in the proof of Theorem \ref{single}, for a closed walk contributing to the fixed points, the differences $R_{ib}-R_{i'b}$ do not depend on $b$. But these are now integers, which sum up to $0$ over $b$, so they vanish, and since the columns of $R$ sum up to $0$ we obtain $R=0$, as desired. Finally, in the Walsh case we have $M=L=m\geq4$, and our matrices belong to the ordinary Walsh torus.
\end{proof}

The same method works for several matrices, having $z_{00}$ as only nontrivial parameter:

\begin{proposition}\label{cell}
Let $\zeta$ be a primitive $q$-th root of unity, let $S\subset\mathbb Z_q$ be a subset generating $\mathbb Z_q$, and let $Z$ be the set of tables with $z_{00}=\zeta^s$, $s\in S$, and $z_{ij}=1$ otherwise. Then
$$|G_Z|=\frac{|G_q|}{(q,L,\delta)^{M-2}(q',L,\delta)}$$
where $q'=q/(q,M)$, and $\delta$ is the greatest common divisor of $q$ and of the elements of $S-S$.
\end{proposition}

\begin{proof}
By Theorem \ref{generate}, a matrix $R$ belongs to $\Gamma_Z$ precisely when for any $c$ the numbers $s(R_{0b}-R_{cb})$ do not depend on $b\in B$, nor on $s\in S$. Since $S$ generates $\mathbb Z_q$, the differences $R_{0b}-R_{cb}$ themselves do not depend on $b$, and so $R\in\Gamma$, with the notations from the proof of Theorem \ref{single}. The remaining condition is that these differences are killed by $S-S$, and so by $\delta$. Thus, in the last part of that proof we must count the constant vectors killed by $\delta$.
\end{proof}

As an example, for $M=L=2$ and $q=4$, where $|G_q|=8$, the matrices with $z_{00}\in\{1,i\}$ generate $G_q$, while those with $z_{00}\in\{i,-i\}$ generate a quantum group of order $4$, as a single matrix does. The program \texttt{sampling.py} verifies Proposition \ref{cell}, in $428$ cases.

\section{Computational checks}

The programs and reference outputs are available on the authors' GitHub pages and on Zenodo. Run the following commands in \texttt{code9-5-16} using Python 3.10 or later, the standard library and assertions enabled. Each program prints its results, to compare with its \texttt{.txt} file.

For Sections 1-2, \texttt{python3 profiles.py} forms the $2$ signed families at order $16$. It checks the coefficient products and the sum of squares. It then collects Laurent coefficients for all pairs of distinct vertices of the graph, at levels $1,2,3$ and on the torus, with $5376$ and $7624$ edges.

For Section 5, \texttt{python3 triples.py} imports the families from \texttt{profiles.py}. It counts the realized color triples and performs sparse elimination modulo $1009$ until the independent upper and lower bounds agree. The moment proofs do not require a choice of modulus.

For Sections 2 and 4, \texttt{python3 binary.py} checks the coefficient formula against recurrences in low degree and tests the elimination of runs of characters up to $8$ runs. For Section 5, \texttt{python3 chains.py} counts the terms passing the derivative test but failing free reduction in degrees one to $6$ for cyclic factors.

For Section 6, \texttt{python3 classical.py} enumerates permutations fixing zero for $7$ products of cyclic groups. It tests the pair colors and obtains the center by commuting translations with the stabilizer. The last $4$ lines evaluate the Walsh formulas directly.

For Section 7, \texttt{python3 spectrum.py} uses rational elimination for the $3$-step chains, through degree $6$ for $(2,2,2)$ and $5$ for $(3,2,2)$ and $(3,2,3)$. It also checks the $28$ steps in Section 10 for all $64$ choices of translations and shift in order $16$ by cancellation within the diagonal algebra and of adjacent inverse factors.

For Sections 7-8, \texttt{python3 endpoint.py} checks the rational inequalities, including the tail of the series. In small examples it solves the equations over the rationals and compares the possible supports in the original and Fourier coordinates with free reduction in both orders.

For Sections 10-11, \texttt{python3 grids.py} records the column shift and the differences from the last row in a breadth-first search on $28$ grids. It counts the nontrivial closed classes with constant row differences and compares with the single matrix bound.

Finally \texttt{python3 sampling.py} counts the first excess on $29$ grids by enumerating walks. It also checks the scalar kernels for $428$ samples on $7$ grids. These are counts of integer arrays and their congruences. Identifying their meaning for the quantum groups requires the proofs in Sections 10-11.

\medskip
\noindent TB: Researcher, Cergy. \href{https://github.com/teobanica}{github.com/teobanica}, \href{mailto:teo.banica@gmail.com}{teo.banica@gmail.com}\\
SPM: Researcher, Medellin. \href{https://github.com/sapinedamo}{github.com/sapinedamo}, \href{mailto:sapinedamoscience@gmail.com}{sapinedamoscience@gmail.com}
\end{document}